\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.03in,headheight=15pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,newpxtext,newpxmath}
\DeclareMathAlphabet{\mathsf}{OT1}{cmss}{m}{n}
\SetMathAlphabet{\mathsf}{bold}{OT1}{cmss}{bx}{n}
\usepackage{microtype,booktabs,enumitem,titlesec,needspace,tikz}
\usepackage{algorithm,algpseudocode}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage[pagebackref,bookmarksnumbered=true]{hyperref}
\definecolor{navy}{HTML}{203D58}
\definecolor{teal}{HTML}{006E69}
\definecolor{ochre}{HTML}{A64724}
\definecolor{slate}{HTML}{4A6071}
\newtheoremstyle{note11}{5pt}{4pt}{\normalfont}{}{\bfseries\color{navy}}{.}{.55em}{}
\theoremstyle{note11}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{claim}[theorem]{Claim}
\newcommand{\pstep}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newenvironment{restated}[2]
 {\par\medskip\noindent{\bfseries\color{navy}#1~\ref*{#2} (restated).}\enspace\ignorespaces}
 {\par\medskip}
\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\algrenewcommand\algorithmicensure{\textbf{Output:}}
\newcommand{\BPTIME}{\mathrm{BPTIME}}
\newcommand{\ZPTIME}{\mathrm{ZPTIME}}
\newcommand{\DSPACE}{\mathrm{DSPACE}}
\newcommand{\E}{\mathbb E}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\bits}{\{0,1\}}
\newcommand{\net}{\mathcal W}

\newcommand{\eps}{\varepsilon}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\mass}{\mathsf P}
\newcommand{\energy}{\mathsf E}
\newcommand{\width}{\mathsf W}
\newcommand{\momt}{\mathsf V}
\newcommand{\meanq}{\mathsf M}

\newcommand{\NTIME}{\mathrm{NTIME}}
\newcommand{\PPTIME}{\mathrm{PPTIME}}
\newcommand{\DTIME}{\mathrm{DTIME}}
\newcommand{\ellT}{\ell_T}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=teal,urlcolor=teal,
 pdfauthor={Mahdi Cheraghchi and Jingyi Lyu},pdftitle={Deterministic Space Simulations of Nondeterministic and Randomized Multitape Computation}}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or {\small (p.~#2)}\else {\small (pp.~#2)}\fi}
\setlist{leftmargin=1.7em,topsep=4pt,itemsep=3pt,parsep=1pt}
\titleformat{\section}{\Large\bfseries}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries}{\thesubsubsection}{.65em}{}
\titlespacing*{\subsubsection}{0pt}{1.8ex plus .4ex}{.7ex}
\titlespacing*{\section}{0pt}{3ex plus .6ex}{1.4ex}
\titlespacing*{\subsection}{0pt}{2.3ex plus .5ex}{.9ex}
\title{\vspace{-3.1em}\bfseries Deterministic Space Simulations of\\
 Nondeterministic and Randomized\\ Multitape Computation}
\author{Mahdi Cheraghchi\thanks{Emails \texttt{\{mahdich,jylyu\}@umich.edu}.}\qquad
Jingyi Lyu\footnotemark[1]\\[5pt]
\normalsize Department of EECS\\[-2pt]
\normalsize University of Michigan, Ann Arbor MI, USA}
\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}

We show that nondeterministic multitape machines running in time $T\ge n$
can be simulated in deterministic space $O(T/\log T)$.
This answers a question of Cruz and gives a deterministic simulation in
time $2^{O(T/\log T)}$. The same space bound holds for probabilistic
machines with unbounded or bounded error and for zero-error machines with
expected running time $O(T)$. The common ingredient is an algorithm that computes 
any requested bit of the number of accepting paths at a given time horizon.

The proof separates two uses of tensor identities. We first exploit the order
of the time segments of a multitape computation. The graph of tape-block
transfers remains sparse under every partition into consecutive intervals.
We use this property at several scales to reduce the total width of the wires
by a factor of order $\sqrt{\log T}$. 

We obtain the second factor of order $\sqrt{\log T}$ by contracting
the resulting networks. Fixed tensor comparisons, taken from
existing spectral theory, would already give space $O_\varepsilon(T/(\log T)^{1-\varepsilon})$ for each fixed
$\varepsilon>0$. A quantitative integer comparison allows the weights
to vary with the scale and gives the full logarithmic saving.

\vspace{4mm}

\emph{\textbf{Disclosure.} The main results of this paper were generated primarily by AI tools and
have not yet been fully verified by the human authors. Given the
significance of the results, we have chosen to share this preliminary
version with the community now. The human authors are working on formal verification of the results
and will revise the manuscript accordingly. See Section~\ref{sec:ai} for
details.}

\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}


\section{Introduction}\label{sec:intro}

A computation that lasts $T$ steps can write $T$ tape symbols. Must a
deterministic machine remember a comparable amount of information to
decide whether \emph{some} computation accepts? The distinction between a
single computation and a tree of computations matters here. Recomputing a
piece of a deterministic computation recovers its earlier contents. For a
nondeterministic machine, two locally valid reconstructions may use
incompatible choices. Storing a complete string of choices would already
cost the space we hope to save.

For deterministic machines, Hopcroft, Paul and Valiant~\cite{HPV}
proved a simulation in space $O(T/\log T)$. Williams~\cite{Wil} later
gave a simulation in space $O(\sqrt{T\log T})$. Neither argument extends
directly to nondeterministic machines, for the reason just given.
Sublinear simulations of nondeterministic time became possible with the
recent subexponential algorithms that count the satisfying assignments of
CNF formulas~\cite{OAIETH,Ant}. These algorithms compute exact counts, and
a count can be recomputed where a choice cannot. Building on them,
Cruz~\cite{CruzDraft} placed nondeterministic time $T$ in deterministic
space $O(T(\log\log T)^2/\sqrt{\log T})$. Ben Daniel~\cite{BD} removed the
factor $(\log\log T)^2$. His simulation computes any requested bit of the
number of accepting choice strings in space $O(T/\sqrt{\log T})$, and
therefore covers nondeterministic, strict-majority, bounded-error and
modular acceptance alike. Cruz~\cite[Theorem~1.1]{Cruz} also obtained
space $O(T/\sqrt{\log T})$ for nondeterministic time, and reports that
Sam McGuire found the same bound independently~\cite[Section~1.2]{Cruz}.
Cruz asked in Section~8 of that paper whether the logarithmic saving of
Hopcroft, Paul and Valiant holds for this model as well. We give an affirmative answer. As a
consequence, some language in linear space cannot be decided in
nondeterministic multitape time $o(n\log n)$
(Corollary~\ref{cor:linear}). Our proof computes an exact integer
one bit at a time, so it applies also when the number of accepting strings exceeds
half of all strings by just one.

\subsection{Main results}\label{sec:results}

Throughout the paper the source is a fixed multitape Turing machine with
a two-way read-only input and a constant number of work tapes. Each head
moves by at most one cell per step. Space is measured in work bits. For a
function $T\colon\mathbb N\to\mathbb N$ write $\ellT=\log_2(2+T(n))$.
No constructibility assumption on $T$ is needed anywhere.

\begin{theorem}[Nondeterministic time]\label{thm:ntime}
Let $T\colon\mathbb N\to\mathbb N$ satisfy $T(n)\ge n$ for every $n$. Then
\[
                \NTIME(T)\subseteq\DSPACE(T/\ellT).
\]
Consequently $\NTIME(T)\subseteq\DTIME(2^{O(T/\ellT)})$.
\end{theorem}

The running time of the source in Theorem~\ref{thm:ntime} is bounded on
every path. For probabilistic computations we use independent fair bits.
We write $\PPTIME$ for strict majority acceptance, $\BPTIME$ for two-sided
error at most $1/3$, and $\ZPTIME$ for zero error with a bound on the
expected running time on each input. The first two classes have
worst-case time bounds on all paths.

\begin{theorem}[Randomized time]\label{cor:lang}
Let $T\colon\mathbb N\to\mathbb N$ satisfy $T(n)\ge n$ for every $n$. Then
\[
   \PPTIME(T)\ \cup\ \BPTIME(T)\ \cup\ \ZPTIME(T)
                     \ \subseteq\ \DSPACE(T/\ellT).
\]
Consequently the same three classes are contained in $\DTIME(2^{O(T/\ellT)})$.
\end{theorem}

The statement about strict majority covers the bounded-error case. We
display both to emphasize the different uses of the time bound. For
strict majority we will detect that the computation has finished on
\emph{every} path. For zero error we may have unfinished paths at every
finite time.

Applying the two theorems to the time bound $\lceil T\ellT\rceil$ gives
linear space, and the space hierarchy theorem then gives a time lower
bound. Section~\ref{sec:deductions} contains the short proof.

\begin{corollary}[Linear space]\label{cor:linear}
Let $T\colon\mathbb N\to\mathbb N$ satisfy $T(n)\ge n$ for every $n$. Then
\[
   \NTIME(T\ellT)\ \cup\ \PPTIME(T\ellT)\ \cup\ \BPTIME(T\ellT)
     \ \cup\ \ZPTIME(T\ellT)\ \subseteq\ \DSPACE(T).
\]
Consequently there is a language in $\DSPACE(n)$ that does not belong
to $\NTIME(t)$, $\PPTIME(t)$, $\BPTIME(t)$ or $\ZPTIME(t)$ for any
function $t$ with $n\le t(n)=o(n\log n)$.
\end{corollary}

Here $\DSPACE(n)$ consists of context-sensitive languages. The previous
bounds $O(T/\sqrt{\log T})$ of~\cite{BD,Cruz} give the analogous
statements with $T\sqrt{\log T}$ in place of $T\ellT$, and hence the
lower bound only for $t(n)=o(n\sqrt{\log n})$.

\subsection{An exact counting theorem}\label{sec:exact}

All three results follow from a statement about exact counts at a fixed
horizon. Fix a machine $M$ that reads at most one fresh bit per step and a set $A$
of its control states. Supply a bit at every step, ignore unused bits, and
make halting configurations stationary.

For an input $x$ of length $n$ and an integer $H\ge\max(1,n)$, the
\emph{padded choice count} is
\[
 C_{M,A}(x,H)=
 \left|\left\{u\in\bits^H:\text{the state of $M(x;u)$ after $H$ steps belongs to $A$}\right\}\right|.
\]
We write $C_H(x)$ when $M,A$ are understood, and $L=\lceil\log_2(2+H)\rceil$.

\begin{theorem}[Exact counting at a cutoff]\label{thm:main}
Let $M$ be a multitape machine that reads at most one fresh bit per step
and let $A$ be a set of its control states. There are a deterministic
algorithm and a constant $c_{M,A}$, depending only on $M$ and $A$, with
the following property. Given $x$, an integer $H\ge\max(1,|x|)$ and an
integer $0\le i\le H$, the last two in binary, the algorithm returns
\[
                    \left\lfloor C_{M,A}(x,H)/2^i\right\rfloor\bmod 2
\]
using at most $c_{M,A}H/L$ work bits.
\end{theorem}

The top bit is needed when all $2^H$ strings reach $A$. The theorem also
allows sequential output of all the bits on a write-only tape. The count
itself can have $\Theta(H)$ bits, so the algorithm never requires the
output as a work register.

There are two useful ways to count choices. Suppose a machine accepts on
its first bit being $0$, and after a first bit of $1$ accepts precisely
when its second bit is $0$. Its two accepting leaves have labels $0$ and
$10$. At cutoff two the accepting strings are $00,01,10$, giving
probability $3/4$. Positivity agrees for the two counts. Their values
differ, and using the number of leaves for a probability comparison would
give the wrong normalization. Corollary~\ref{cor:paths} gives a
one-to-one encoding when the individual accepting leaves are wanted.

\subsection{Background and scope}\label{sec:background}

\paragraph{Deterministic time versus space.}
The simulation of Hopcroft, Paul and Valiant~\cite{HPV} received a new
proof by Adleman and Loui~\cite{AL81} and was extended to other models.
Paul and Reischuk~\cite{PR81} treated random-access machines with
logarithmic cost and multidimensional tapes, and Halpern, Loui, Meyer and
Weise~\cite{HLMW86} treated pointer machines. Williams~\cite{Wil} reduced
the simulation of multitape time $T$ to instances of Tree Evaluation and
applied the algorithm of Cook and Mertz~\cite{CM24}, which gives space
$O(\sqrt{T\log T})$. For one-tape machines, nondeterminism was handled
long ago. Paterson~\cite{Pat72} showed that a nondeterministic one-tape
machine running in time $T\ge n^2$ can be simulated by a deterministic
one-tape machine in space $T^{1/2}$. To our knowledge, no deterministic
simulation of nondeterministic multitape time $T$ in space $o(T)$ was
known before the counting algorithms discussed above. The gap between
Theorem~\ref{thm:ntime} and the bound of Williams cannot be closed under
the Weak Exponential Time Hypothesis, as we recall below.

\paragraph{Simulations in deterministic time.}
The deterministic time consequence of Theorem~\ref{thm:ntime} comes from
counting configurations of a halting simulator. Earlier deterministic
simulations of nondeterministic multitape time had an exponent linear in
$T$. Kalyanasundaram, Lipton, Regan and Shokrieh~\cite{KLRS} searched the
configuration graph in time roughly the square root of its size, using
the one-dimensional structure of the tapes. Strassle and
Subercaseaux~\cite{SS} derived deterministic simulations of
nondeterministic multitape time from the new satisfiability algorithms.
They obtained time $2^{O(T\log\log T/\sqrt{\log T})}$, and time
$2^{O(T/\sqrt{\log T})}$ from a stronger consequence of the same
technique. Schlesinger~\cite{Sch} combined the counting algorithm with
the blocking of Hopcroft, Paul and Valiant, and placed nondeterministic,
bounded-error and strict-majority time $T$ in deterministic time
$2^{O(T/\sqrt{\log T})}$ with space polynomial in $T$, for time-constructible $T$. The space
bounds of~\cite{BD,Cruz} give the same time dependence for the decision
problems they cover. Theorem~\ref{thm:ntime} improves this exponent by a
factor of order $\sqrt{\log T}$.
In the other direction, the known separations of deterministic from
nondeterministic multitape time~\cite{PPST83,San01}, recalled below,
show only that $\NTIME(t)\not\subseteq\DTIME(t)$ for slightly
superlinear $t$, such as $t(n)=n\sqrt{\log^* n}$. Between these lower
bounds and the exponential upper bound of Theorem~\ref{thm:ntime}, the
deterministic time needed to simulate nondeterministic time remains
wide open.
The improvement depends on the input model. For example, if a formula
with $m$ clauses takes $\Theta(m\log m)$ bits to write using binary
variable names, a computation that scans its whole encoding may already
use $T=\Theta(m\log m)$ steps. The resulting exponent $T/\log T$ is
then $\Theta(m)$. A subexponential running time in the number of clauses
does not follow from this substitution.

\paragraph{Randomized time.}
Ben Daniel~\cite[Theorem~1]{BD} gives a bitwise simulation in space
$O(T/\sqrt{\log T})$ for nondeterministic, strict-majority,
bounded-error, postselected and modular time, and treats several quantum
models. Cruz~\cite[Theorem~7.1]{Cruz} obtains the same space bound for
strict majority. Theorem~\ref{cor:lang} improves the bounds for
strict-majority and bounded-error time by a factor of order
$\sqrt{\log T}$. For bounded error, Santhanam~\cite[Theorem~21]{San} had
obtained space $O(T/\log T)$ for polynomially bounded $T$, assuming a
circuit lower bound for some language in polynomial space. His proof runs
the simulation of Hopcroft, Paul and Valiant once for each seed of a
pseudorandom generator. Theorem~\ref{cor:lang} needs no hypothesis and no
polynomial bound on $T$, and it also covers strict majority.

In deterministic time, the classical derandomization results are
conditional. Nisan and Wigderson~\cite{NW94} constructed pseudorandom
generators from hard functions, and Impagliazzo and
Wigderson~\cite{IW97} showed that $\mathrm{BPP}=\mathrm{P}$ if some
language in $\mathrm{E}=\DTIME(2^{O(n)})$ requires circuits of size
$2^{\Omega(n)}$. From the uniform hypothesis
$\mathrm{BPP}\ne\mathrm{EXP}$, Impagliazzo and Wigderson~\cite{IW01}
obtained subexponential simulations that are correct on most inputs for
infinitely many input lengths. These simulations are much faster than
ours, but they rest on unproven hypotheses. Without a hypothesis,
enumerating the random strings gives deterministic time $2^{O(T)}$.
Schlesinger~\cite{Sch} and McGuire~\cite{McG}, in notes of the same day,
used the new counting algorithms to reduce this to
$2^{O(T/\sqrt{\log T})}$ for time-constructible $T$; McGuire's note is
described in~\cite[Section~1.2]{Cruz}. Theorem~\ref{cor:lang} gives
deterministic time $2^{O(T/\log T)}$ for strict-majority, bounded-error
and zero-error time, with no constructibility assumption.

\paragraph{Limits of exact counting.}
Ben Daniel~\cite[Proposition~21]{BD} observes that the Weak Exponential
Time Hypothesis fails if, for some constant $\eps>0$, one can decide in
space $O(T^{1-\eps})$ whether a multitape machine with one binary choice
per step has an accepting choice string. The same holds for postselected
bounded-error time. Under that hypothesis Theorems~\ref{thm:ntime}
and~\ref{thm:main} can be improved by at most a factor $T^{o(1)}$. In
particular, nondeterministic time then has no analogue of the bound
$O(\sqrt{T\log T})$ that Williams proved for deterministic time. A
polynomial saving for bounded error has to use the promise.
Section~\ref{sec:questions} returns to this point.

\paragraph{Counting and tensor networks.}
The works above, and Cruz's applications to networks arising from
formulas~\cite[Section~7]{Cruz}, make it useful to separate two
questions. Given a network of local constraints, how much space is needed
to evaluate it? Before evaluating it, can we use the way the network was
produced to reduce the amount of information communicated by its edges?
The additional saving in this paper comes from the second question.
Section~\ref{sec:hierarchy} gives the property of the original network
used in the proof. Bounded degree alone does not imply it. This
distinction matters for satisfiability. Cruz~\cite[Section~8]{Cruz} notes
that evaluating the general networks of his framework in space
$O(s/\log s)$ would improve the known counting bound
$2^{O(m/\sqrt{\log m})}$ for 3-CNF formulas with $m$ clauses. Our first
saving uses the order in which a multitape computation produces its
network, so Theorem~\ref{thm:main} has no such consequence. The example
of input models above shows the same limitation from the side of
machines.

\paragraph{Structure of multitape computations.}
Graph-theoretic properties of multitape computations have a long history
in time versus space questions. Paul, Pippenger, Szemer\'edi and
Trotter~\cite{PPST83} used segregators of computation graphs to separate
deterministic from nondeterministic linear time. Santhanam~\cite{San01}
extended this separation to time $n\sqrt{\log^* n}$, and related the
question whether $\NTIME(t)=\mathrm{NSPACE}(t)$ to the
existence of sublinear separators for certain families of graphs.
Lemma~\ref{lem:order} is a property of the same flavor, but it concerns
the order of the block transfers: under every partition of the time
segments into consecutive intervals, the quotient graph stays sparse.

\paragraph{Tensor geometry.}
The asymptotic spectrum of tensors goes back to Strassen~\cite{Str}.
Christandl, Vrana and Zuiddam~\cite{CVZ} constructed the first family of
nontrivial universal spectral points over the complex numbers, the
quantum functionals.
The geometric input is the recent work of OpenAI and contributors~\cite{EG}
on its Euclidean structure. In particular the six sites and
the two ways to group them in Section~\ref{sec:layouts} come from
\cite[Section~12.1, Figure~6]{EG}. We need the two original wires to have
very different weights. We analyze how this asymmetry affects both the
cost of a single replacement and the distances traveled by successive
replacements. A second issue is uniformity. An asymptotic comparison for
each fixed set of weights gives a useful intermediate theorem, but the
weights required for Theorem~\ref{thm:main} change with $H$.
We develop the finite comparison from the integer crossing in the proof
of~\cite[Theorem~4.1]{EG}.

\subsection{Overview of the proof}\label{sec:overview}

We give an overview of the whole argument, so that it can be followed
before the detailed proofs. The proof of Theorem~\ref{thm:main} has two
parts of different character. The first part,
Proposition~\ref{prop:compress}, uses the order of a multitape
computation to write $C_H(x)$ modulo a prime as a sum of network values in
which every network has total wire width $O(H/\sqrt L)$. The second part,
Proposition~\ref{prop:grid}, contracts any network of total width $W$
with $O(W/\sqrt L)$ work bits, ignoring lower-order terms, and uses no
order at all. All identities are exact over the integers. The terms of a
sum can have either sign, so we complete each sum before testing any
property of the count. Throughout this overview we fix one prime modulus;
Section~\ref{sec:backend} recovers the requested bit by Chinese
remaindering.

\subsubsection{An ordered network and a hierarchy of intervals}
\label{sec:ov-network}

Cut the computation into about $\sqrt H$ segments and each tape into
blocks of about $\sqrt H$ cells. After the head positions and control
states at segment boundaries have been fixed, each segment has only
constantly many blocks to read and update. A wire carries the contents
of one block from a segment to the next segment that uses it. The value
of the network sums over consistent block contents. For any fixed choice
string, all the intermediate data are unique. The wires have total width
$O(H)$ (Section~\ref{sec:segments}).

We will need more than the number of wires. A head that moves away from a
block and returns to it has to cross the intervening blocks in reverse
order on the way back. Consequently the long wires on one side of a head
excursion are nested or disjoint. Figure~\ref{fig:excursion} shows an
example with seven segments whose start blocks are $1,2,3,4,3,2,1$.
Contract the segments to the three intervals $\{1,2\}$, $\{3,4,5\}$ and
$\{6,7\}$. The wires of block~$0$, from segment $1$ to $7$, and of
block~$1$, from $2$ to $6$, both join the first interval to the third, and
become one edge once parallel edges are identified. The wire of block~$2$,
from $3$ to $5$, becomes a loop. The wires between consecutive segments
join adjacent intervals. The quotient is a triangle, with $3=2g-3$ edges
for $g=3$ intervals. Lemma~\ref{lem:order} shows that every partition into
$g$ consecutive intervals gives $O(g)$ edges in this way, and
Lemma~\ref{lem:refinement} builds a nested family of partitions whose
quotient graphs simultaneously have bounded degree. Bounded degree of the
original network would not suffice: Section~\ref{sec:questions} gives a
bounded-degree network and an order in which the quotient by
$g$ intervals is a clique.

\subsubsection{Mass, energy and width}\label{sec:ov-energy}

Assign a positive mass $a_e$ to each wire of width $w_e$. Initially
$a_e=w_e$ on nonempty wires. For any collection of wires,
\[
 \left(\sum_e w_e\right)^2
             \le \underbrace{\left(\sum_e a_e\right)}_{\mass}
                \underbrace{\left(\sum_e w_e^2/a_e\right)}_{\energy}.
\]
To reduce the width by $\sqrt L$ it therefore suffices to keep the mass
$O(H)$ and reduce the energy to $O(H/L)$. A useful feature of energy is
that concatenating wires and adding their masses can only decrease it.
Masses are bookkeeping devices only. They never enter a table, so we are
free to choose them to suit the analysis.

\subsubsection{A replacement with two layouts}\label{sec:ov-local}

The basic step rewrites a pair of equality wires, called the demand, as a
sum of networks on six sites (Lemma~\ref{lem:local}). The two demand
wires $AB$ and $C\mathsf D$ get very different masses $hm$ and $sm$, where
$h=j^5$ and $s\approx1$ for a parameter $j$. Each summand of the
identity can be contracted in either of two layouts
(Section~\ref{sec:layouts}). Both layouts keep three links between the
locations of $A$, $B$ and $\mathsf D$, with the same masses
$(Nm/D)(h-pt,t,p)$ but different widths, where $p=j^{-2}$ and $t=1-p$.
The local comparison bounds only a weighted average: if $\energy^{(b)}$
is the retained energy in layout $b$, then
$t\energy^{(0)}+p\energy^{(1)}$ is at most $\beta<1$ times the demand
energy, up to an additive term.

We cannot decide in advance which layout is cheaper for a given summand.
We therefore expand all identities of a round, fix a list of summand
indices, and only then choose one layout for the entire list
(Lemma~\ref{lem:layout}). Choosing a layout separately at each wire would
be problematic, because a single old table can have many arguments and
its entries need not factor over them. One global choice is also what
makes the asymmetry useful: the cheaper layout is at least as good as the
weighted average, so we gain the factor $\beta$ without paying for the
more expensive layout.

\subsubsection{Moving entire tables}\label{sec:ov-tables}

A layout prescribes, for each replacement, where the table at $C$ is
evaluated: at the location of $A$ in layout $0$ and at the location of $B$
in layout $1$. A table takes part in many replacements, so these
prescriptions must agree. Section~\ref{sec:round} achieves this by a
random experiment followed by derandomization. Each vertex is marked
\emph{thick} with probability $a=\sqrt{h/N}$ and \emph{thin} otherwise.
Thick vertices stay in place and supply $AB$ demand. A thin vertex draws
one destination for all of its wires and requests $C\mathsf D$ demand.
The parameters are chosen so that the expected supply and request in every
bundle are in the exact ratio $h:s$ that Lemma~\ref{lem:local} needs.
Lemma~\ref{lem:assignment} chooses one outcome deterministically and
bounds the total mass left unmatched. This error is small because the
number of boxes is small compared with the number of wires.

\subsubsection{Lengths and freezing}\label{sec:ov-lengths}

A replacement can connect vertices that were two or three steps apart
in the preceding network. In particular, we cannot apply
Lemma~\ref{lem:order} to this new network. We instead measure the length
of each new connection by paths in the coarser quotients of the
\emph{original} network. Long connections are set aside, or \emph{frozen},
and remain as ordinary arguments until the final contraction. If the
length cap is $B$ and $u_e$ bounds the length of wire $e$, the total width
frozen in one round is at most
\[
   \frac{1}{B}
        \left(\sum_e w_e^2/a_e\right)^{1/2}
        \left(\sum_e a_e u_e^2\right)^{1/2}.
\]
This is why we control a second moment of the lengths
(Lemma~\ref{lem:moments}) even though our objective is a sum of widths.
The cap also bounds the number of possible destinations of a wire, by
$B\Delta^B$, and we cannot increase it arbitrarily without making the
tables too expensive to evaluate.

\subsubsection{The schedule}\label{sec:ov-schedule}

Let $p$ be the smaller of the two layout probabilities and let $h$
describe the mass imbalance of the two demand wires. To first order,
one round multiplies the energy by $1-p/h$ and the length scale by
$1+p/h$. Section~\ref{sec:schedule} groups the rounds into stages of
about $(\ln 2)h/p$ rounds, and decreases $j$ by one from stage to stage
until it reaches a large constant. A stage of parameter $j$ multiplies the
energy by at most $2^{-1}\exp(O(j^{-2}))$ and the length scale by at most
$2\exp(O(j^{-3}))$. The exponents come from the second-order terms: a
stage has $\Theta(h/p)$ rounds, and each round has relative errors
$O(p^2/h)$ and $O(h^{-2})$, which add up to $O(p)=O(j^{-2})$ and
$O(1/(ph))=O(j^{-3})$. This is the reason for the choice $p=j^{-2}$ and
$h=j^5$: both error series are summable as $j$ ranges over the stages, so
the multiplicative losses have a bounded product. With a fixed $j$ the
loss per stage would be a fixed factor, and over $\log L$ stages it would
cost a power of $L$ (Remark~\ref{prop:fixed}).

We run about $\log_2 L$ stages. Early stages use more rounds while the
wires are short, and the length caps grow more slowly than the root mean
square length. Proposition~\ref{prop:width} proves that both the final
active width and the \emph{sum} of all frozen widths are $O(H/\sqrt L)$.
The caps also determine the sizes of the intervals that must be grouped,
and the order of the stages keeps their product at most $2^{L/32}$.

\subsubsection{A uniform finite comparison}\label{sec:ov-finite}

For each fixed $j$, the comparison of Lemma~\ref{lem:local} follows from
the spectral theory of~\cite{EG}, but that argument leaves the size of the
tensors and the space to compute them uncontrolled as $j$ grows. In the
application $j=O(\log L)$, so we need these quantities to be at most
$2^{j^{O(1)}}=H^{o(1)}$. Sections~\ref{sec:price}--\ref{sec:realization}
give a direct proof. We put nonnegative prices on pairs of sites. Either
the prices satisfy an approximate squared-distance inequality that pays
for the desired replacement, or a specific tensor operation reduces the
price. Lemmas~\ref{lem:shift}, \ref{lem:joint} and~\ref{lem:finite} give an
explicit finite list of tests for this alternative.
Section~\ref{sec:realization} then follows the positive part of the
discrepancy between demand and supply as a price, combines the
reductions for different prices into one integer identity, removes the
auxiliary sites layer by layer, and encodes long sums of these identities
with few index bits.

\subsubsection{The second saving and bit recovery}\label{sec:ov-backend}

For total remaining width $W$, group the vertices and repeatedly arrange
the groups in a square. The two diagonal wires of a rectangle can be
decomposed so that each summand admits both a row implementation and a
column implementation. Choose the cheaper direction globally, then
contract along it. The number of vertices is square-rooted at each step,
and a suitably normalized squared width essentially halves. After about
$\log_2 L$ steps the space cost is $O(W/\sqrt L+H^{9/10})$, in addition to
the space for accessing the old tables and their descriptions. This part
uses no order on the vertices. We include a proof for unequal widths in
Appendix~\ref{sec:second}. Finally, modular counts yield any requested
bit by Chinese remaindering (Section~\ref{sec:backend}).

\subsection{Organization}\label{sec:organization}

Section~\ref{sec:prelim} derives the decision theorems,
Corollary~\ref{cor:linear} and exact accepting-path counts from
Theorem~\ref{thm:main}. Sections~\ref{sec:problem}--\ref{sec:schedule}
prove the counting theorem assuming the local comparison of
Lemma~\ref{lem:local}. Algorithm~\ref{alg:round} summarizes one round of
the compression. Sections~\ref{sec:price}--\ref{sec:realization} prove
the local comparison. Section~\ref{sec:questions} discusses the remaining
questions. Appendix~\ref{sec:second} proves the contraction bound used in
Section~\ref{sec:backend}. It requires just the crossing of
Lemma~\ref{lem:shift} from the geometric part of the paper.
Proposition~\ref{prop:sharp} in Appendix~\ref{sec:sharp} establishes an
optimal tradeoff within the two specified layouts. That appendix is
independent of the main proof. Appendix~\ref{sec:crossing-app}
reproduces, from a fixed version of~\cite{EG}, the proof of the integral
identity behind Lemma~\ref{lem:shift}.

\subsection{AI use disclosure}\label{sec:ai}
Through active interaction with human authors, ChatGPT (6.3 Astra) was used extensively to develop the arguments, draft the
manuscript and check the proofs. The checks included separate readings
of the counting reduction, the multiscale estimates and the finite
tensor comparison. 
Claude (Anthropic, Opus 5.5) was used to revise the discussion of related work, to check the references, to reproduce the proof in Appendix~\ref{sec:crossing-app}, and to refine the exposition.

The human authors have not yet fully checked or formally verified the correctness of this paper. 
We do not claim any understanding of its ideas beyond what the AI tools have presented either. 
Nevertheless, we take full responsibility for the validity of cited references. We are actively working on a
formal verification of the proofs and will revise the paper as we review and absorb the content.

\paragraph{Dependencies.}
The following external results are used, all from manuscripts that have not been refereed.
\begin{itemize}
  \item The integral crossing identity from the proof of~\cite[Theorem~4.1]{EG}, in the version fixed in Section~\ref{sec:price}.
  It enters the proof of Theorem~\ref{thm:main} through Lemma~\ref{lem:shift}, and its proof is reproduced in Appendix~\ref{sec:crossing-app}.
  \item The spectral theory of~\cite{EG}, used only in Section~\ref{sec:mass}, Remark~\ref{prop:fixed} and Appendix~\ref{sec:sharp}, none of which the main proof needs.
  \item The grid recursion of~\cite{Ant}, also used in~\cite{BD,Cruz}. Appendix~\ref{sec:second} gives a complete proof of the version we use, based on Lemma~\ref{lem:shift}.
\end{itemize}
The 3-SAT algorithm of~\cite{Ant} and the simulation of Cruz~\cite{Cruz} are accompanied by Lean formalizations, but no part of the present proof relies on them.


\section{Preliminaries and consequences of exact counting}\label{sec:prelim}

\subsection{Machines and notation}\label{sec:machines}

We use multitape machines with finite control, fixed finite tape
alphabets and one head per tape. The input is delimited by endmarkers.
The work tapes start blank. One-sided work tapes can be handled by a
fixed left boundary convention. A transition can depend on the state
and scanned symbols, write the scanned work cells and move each head
by $-1,0$ or $1$ subject to the boundary convention. The branching
degree of a nondeterministic machine is a constant. A path is specified
by its successive transition choices, even if two choices lead to the
same next configuration. A dead end outside an accepting state counts
as a rejection. For probabilities the bit used at a step is independent
of all earlier bits. Any fixed number of independent fair bits per
transition can be accommodated by a constant slowdown.

We take logarithms to base two and write $\ln$ for natural logarithms.
Constants in $O(\cdot)$ may depend on the source machine and the fixed
state set. Binary integers in the input have their usual encodings.
Working storage includes recursion records and all descriptions retained
for later calls. The algorithms are uniform and may recompute entries
arbitrarily often. Bounded values of $H$ can be handled by exhaustive
enumeration, so all estimates involving scales apply for sufficiently
large $H$.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.205\linewidth}p{.625\linewidth}r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$T,\ellT$ & Time bound of the source and $\log(2+T(n))$ & \ref{sec:results}\\
$H,L,C_H$ & Cutoff, $\lceil\log(2+H)\rceil$, and padded choice count & \ref{sec:exact}\\
$b,n_0$ & Segment length and number of segments & \ref{sec:segments}\\
$\mathcal I_i,F_i$ & Interval partition and quotient of the initial graph & \ref{sec:hierarchy}\\
$w_e,a_e$ & Integer width and rational mass of a wire & \ref{sec:mass}\\
$\mass,\energy,\width$ & Total mass, energy and width of active wires & \ref{sec:mass}\\
$j,p,h,\beta$ & Comparison parameter, smaller layout probability, large input mass factor and energy factor & \ref{sec:local}\\
$B_i,g$ & Length cap of round $i$ and number of intervals or boxes & \ref{sec:hierarchy}, \ref{sec:round}\\
$K,\lambda,J$ & Transition rule, incident mass measure on boxes, and bound on the support of a row of $K$ & \ref{sec:round}\\
$a,d_*$ & Probability of a thick mark and probability of an extra step & \ref{sec:assign}\\
$e_i,D_i,f_i$ & Matching error, mass at one old vertex, and number of active wires in round $i$ & \ref{sec:assign}, \ref{sec:uniform}\\
$B,\meanq,\momt$ & Length cap, squared conditional means integrated against $\lambda$, and integrated second moment & \ref{sec:moments}\\
$q,\nu_q,\Gamma_i$ & Stage, number of rounds in it, and cumulative length factor & \ref{sec:schedule}\\
$\gamma_i,\beta_i,\chi_i$ & Length and energy factors of round $i$, and additive moment error $9B_i^2e_i$ & \ref{sec:schedule}\\
$W$ & Final width including the wires set aside in earlier rounds & \ref{sec:backend}\\
$d(x,y)$ & Nonnegative price of one bit between two sites & \ref{sec:price}\\
$\zeta,\rho,\bar\beta_i$ & Required saving, mesh of demand directions, and slack levels; see Table~\ref{tab:parameters} & \ref{sec:price}--\ref{sec:realization}\\
\bottomrule
\end{tabular}
\caption{Notation for the main argument. Table~\ref{tab:parameters} lists the parameters of Sections~\ref{sec:geometry} and~\ref{sec:realization}. Local notation in the appendices is introduced separately; in particular $g$ denotes the side of a grid in Appendix~\ref{sec:second}, and $L_{IJ}$ in Appendix~\ref{sec:crossing-app} is unrelated to $L$.}
\label{tab:notation}
\end{table}

\subsection{Decision from a bit algorithm}\label{sec:deductions}

We prove Theorems~\ref{thm:ntime} and~\ref{cor:lang} and
Corollary~\ref{cor:linear} assuming Theorem~\ref{thm:main}. All three
proofs use two tests on a count, each made by repeated calls to the bit
algorithm. Scanning the $H+1$ bits tests the count for zero. Scanning
from the top bit compares it with $2^{H-1}$. In both cases only the
index and a comparison flag survive from one call to the next, so a test
costs the space of a single call plus $O(L)$ bits.

\begin{proof}[Proof of Theorem~\ref{thm:ntime}]
\pstep{Reduction to binary choices}
Encode each nondeterministic transition by a fixed number of binary
choices, rejecting invalid codes. This increases time by a constant
factor and preserves the existence of an accepting path. Unused binary
choices can be ignored. Make accepting and rejecting states stationary.

\pstep{Finding a cutoff at which every path has halted}
Begin with $H=\max(1,n)$ and count strings ending in a nonhalting state.
If this count is positive, double $H$ and repeat. Every unfinished path
at step $H$ determines at least one such string, since every used
choice can be supplied and every unused bit can be chosen arbitrarily.
Conversely any such string gives an unfinished path. The test therefore
stops exactly at the first cutoff in this sequence at which every path
has halted. At that point the machine accepts the input if and only if
the count for the accepting states is positive.

\pstep{Space}
The largest cutoff used is $O(T(n))$. Both tests and all successive
cutoffs reuse storage. Since the function $H/\log(2+H)$ is increasing
and a constant change in $H$ changes it by at most a constant factor,
Theorem~\ref{thm:main} gives space $O(T/\ellT)$.

\pstep{Time}
Put $s=T/\ellT$. On a fixed input a deterministic
machine using $O(s)$ work cells has at most $2^{O(s+\log n)}$ configurations,
including all head positions. A halting deterministic computation cannot
repeat a configuration. As $T\ge n$ we have $\log n=O(s)$, which proves
the claimed time bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:lang}]
\pstep{Strict majority and bounded error}
Use exactly the same unfinished-state test as in the proof of
Theorem~\ref{thm:ntime}. At the final cutoff, $C_H(x)/2^H$ for the
accepting states is the acceptance probability, because unused and
trailing bits have been summed over. Compare $C_H(x)$ with $2^{H-1}$,
rejecting a tie. This also decides bounded-error computations.

\pstep{Zero error}
At each cutoff count paths already halted with each
of the two answers, using the same padding convention. Return an answer
as soon as its count is positive. If neither is, double $H$.
The answer is correct, since no incorrect answer has positive
probability. If $\tau$ is the halting time, Markov's inequality gives
$\Pr[\tau>H]\le1/2$ as soon as $H\ge2\E[\tau]$ and $H>0$, so some
path has halted by then. The largest cutoff is again $O(T(n))$.

\pstep{Space}
Each comparison has the same space bound as in the nondeterministic
simulation.

\pstep{Time}
Each of these simulators halts on every input, since the cutoff stops
growing at $O(T(n))$. The configuration count in the proof of
Theorem~\ref{thm:ntime} therefore gives time $2^{O(T/\ellT)}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:linear}]
\pstep{Inclusion}
Put $T'=\lceil T\ellT\rceil$, so $T'(n)\ge T(n)\ge n$. Since
$\ell_{T'}\ge\ellT$, Theorems~\ref{thm:ntime} and~\ref{cor:lang} place
each of the four classes for $T'$ in
$\DSPACE(T'/\ell_{T'})\subseteq\DSPACE(T)$.

\pstep{Lower bound}
The space hierarchy theorem gives a language
$\mathcal L\in\DSPACE(n)$ that no deterministic machine decides in
space $o(n)$. Suppose $\mathcal L$ were in one of the four classes for
some $t$ with $n\le t(n)=o(n\log n)$. Theorems~\ref{thm:ntime}
and~\ref{cor:lang} would place $\mathcal L$ in $\DSPACE(t/\ell_t)$.
As $\ell_t\ge\log_2 n$, we have $t/\ell_t\le t/\log_2 n=o(n)$, a
contradiction.
\end{proof}

\subsection{Counting accepting paths without padding}\label{sec:leaves}

Theorem~\ref{thm:main} can be applied to a different fixed machine when
the objects of interest are the individual leaves of a computation tree.
We give the encoding explicitly, since making the original halting
states stationary would introduce unwanted multiplicities.

\begin{corollary}[Exact accepting-path counts]\label{cor:paths}
Let $N$ be a nondeterministic multitape machine, and for
$t\ge\max(1,|x|)$ let $a_N(x,t)$ count the accepting paths of $N$ on $x$
that halt within $t$ steps. There is a constant $c_N$, depending only on
$N$, such that the following hold.
\begin{enumerate}
  \item Given $x$, $t$ and $i$, the $i$th bit of $a_N(x,t)$ can be
  computed in at most $c_N\,t/\log(2+t)$ work bits.
  \item If $N$ runs in worst-case time $O(T)$ with $T(n)\ge n$, the
  complete accepting-path count can be output sequentially in space
  $O(T/\ellT)$ without supplying a time bound to the simulator.
\end{enumerate}
\end{corollary}

\begin{proof}
\pstep{A verifying machine}
Choose a constant $k\ge1$ so that every legal transition at a given
state and tuple of symbols has a distinct $k$-bit code. For a
deterministic transition use the all-zero code. In $k$ microsteps the
new machine reads a code, retaining the scanned symbols and prefix in
finite control, and performs the transition on the last microstep.
An invalid code sets a permanent failure flag. Once the simulated
machine halts, the new machine continues to read codes and requires
every subsequent code to be zero. A nonzero code sets the same failure
flag. In particular the verifier itself continues to test padding even
after the simulated machine has accepted.

\pstep{The count at cutoff $kt$}
At cutoff $kt$ select the states with a completed code, no failure
and a simulated accepting halt. Each accepting leaf by time $t$ has
exactly one valid extension to $kt$ bits and the prefix before padding
recovers the leaf. Thus $C_{kt}(x)=a_N(x,t)$. The top possible bit
index is $kt$, and higher bits are zero. Theorem~\ref{thm:main}, applied
to the verifying machine with $H=kt$, proves the first item.

\pstep{Unknown running time}
For an unspecified worst-case
bound apply the unfinished-state test to valid codes at successively
doubled values of $t$. Once none remain, scan the bits of the accepting
count, suppressing leading zeros as desired. Output a single zero if the
count vanishes.
\end{proof}


\section{From computations to networks}\label{sec:problem}

\subsection{Networks and the two savings}\label{sec:networks}

\begin{definition}[Network]\label{def:network}
A \emph{network} consists of a finite multigraph $G=(V,E)$, a
nonnegative integer \emph{width} $w_e$ for every wire $e\in E$, and for
every vertex $v$ a \emph{table} $T_v$ with one argument in
$\bits^{w_e}$ for each end of a wire $e$ at $v$. Its \emph{value} is
\[
  \operatorname{val}(G,T)
  =\sum_{(z_e)\in\prod_{e\in E}\bits^{w_e}}
      \prod_{v\in V}T_v\big((z_e)_{e\ni v}\big).
\]
Its \emph{total width} is $W=\sum_e w_e$, and the \emph{incident width}
of $v$ is the sum of the widths of the wire ends at $v$.
\end{definition}

A loop supplies two copies of one string to a single table and can be
summed locally. Parallel wires count separately. A wire of width zero
has one possible value. A table is specified by an algorithm that
computes one entry given its arguments, and this algorithm can be
called repeatedly.

Equivalently, give each end its own variable and insert the equality table
$\mathbf 1[z=z']$ between the two variables.
We may then take out any collection of equalities, leaving their
arguments open, and substitute an identity that holds for every choice of
these arguments. For example, if the identity writes their product as a
sum of smaller networks, the original value becomes an ordinary sum of
network values. This follows by distributing the product over the sum
before summing the open arguments. A term index in such a sum is part of
the counting algorithm. When there are two ways of contracting a term, we
choose one deterministically, so that this term contributes exactly once.

There are two different space costs. A direct enumeration of all wire
strings uses the total width $W$, whereas evaluating a single table
requires access to its incident arguments and its own computation. Our
first reduction will make $W$ small on every term of a sum while keeping
this second cost smaller still.

\begin{proposition}[Compression of a computation]\label{prop:compress}
Assume the local comparison of Lemma~\ref{lem:local}. Let $M,A$ be as in
Theorem~\ref{thm:main}. There are a constant $c$, depending only on $M$
and $A$, and a uniform deterministic algorithm with the following
property. For every input $x$, every sufficiently large $H$ and every
prime of at most $cL$ bits, the algorithm expresses $C_H(x)$ modulo this
prime as a sum of network values. It enumerates the summands using
$o(H/L)$ bits, including the descriptions needed to access the current
summand. In each summand,
\begin{enumerate}
  \item\label{it:compress-size} the number of vertices and wires is at most $H^{1/2+o(1)}$,
  \item\label{it:compress-width} the total wire width is at most $cH/\sqrt L$, and
  \item\label{it:compress-local} each vertex has incident width at most $H^{4/5}$, and each of its
  entries can be computed in at most $H^{4/5}$ additional work bits.
\end{enumerate}
\end{proposition}

The proof occupies Sections~\ref{sec:segments}--\ref{sec:workspace} and
is completed at the end of Section~\ref{sec:workspace}.
Section~\ref{sec:backend} then contracts each summand using a further
factor of order $\sqrt L$ less space than the total width bound. The
exponent $4/5$ supplies slack for this second step. Only the first step
uses the order of the original computation.

\subsection{The initial network}\label{sec:segments}

We first write $C_H(x)$ as a sum of network values with total width
$O(H)$. Put $b=\lceil\sqrt H\rceil$ and $n_0=\lceil H/b\rceil$.
Divide the computation into $n_0$ consecutive segments of $b$ steps each, except possibly for a shorter last segment.
Enumerate records of the states and head positions at the segment boundaries.
Use a unique encoding in $O(n_0 L)$ bits, since every head has displacement at most $H$.
Require the correct initial data, agreement of the two descriptions at each shared boundary, and membership in the specified set of states at the end.

Fix such a record.
On each work tape partition the cells into consecutive blocks of $b$ cells.
If the head starts segment $i$ in block $j_i$, supply that segment with blocks $j_i-1,j_i,j_i+1$, respecting the tape's boundary convention.
The head cannot use any other cell during these $b$ steps.
Require $|j_{i+1}-j_i|\le 1$.
For each block, join successive segments that include the block by a wire carrying its entire updated contents, even if no cell changed.
At its first occurrence use the initial contents and after its last occurrence discard the output.
Each alphabet symbol has a unique constant-length binary code.
Illegal block codes have table entry zero.

\begin{lemma}[The initial networks]\label{lem:initial}
For each record the construction above defines a network whose value is
the number of strings $u\in\bits^H$ that are consistent with the record and
lead to a state in $A$. Summed over all records these values give
$C_H(x)$. Each network has bounded degree counting multiplicities,
$O(n_0)$ wires of width $O(b)$, and total width $O(H)$, and each of its
entries can be computed in $O(b+L)$ work bits.
\end{lemma}

\begin{proof}
\pstep{Segment tables}
A segment table counts the bit strings for that segment whose simulation agrees with the boundary record and all transmitted outputs.
With the incident strings given, enumerate the local strings and simulate directly, reading input symbols from $x$.
The work space is $O(b+L)$, including the local count.

\pstep{Exact count}
For a fixed full string of $H$ bits there is a unique valid record and set of wire values if the final state is in the specified set, and none otherwise.
Indeed, the initial configuration and the first segment's bits determine the next boundary and the first updated blocks.
Inductively, the last transmitted contents and initial contents determine every block supplied to the next segment.
Conversely, compatible local simulations concatenate to the run specified by their bits.
Thus the sum over records gives $C_H(x)$.

\pstep{Size}
Each segment touches three blocks on each of a constant number of tapes,
so every vertex has bounded degree. There are $O(n_0)$ wires, each of
width $O(b)$, hence total width $O(n_0b)=O(H)$.
\end{proof}

Figure~\ref{fig:excursion} illustrates the order constraint on these wires.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.46cm,y=.75cm,every node/.style={font=\small},
  dot/.style={circle,fill=white,draw=navy,minimum size=5.9mm,inner sep=1pt}]
  \draw[slate!60] (0,0)--(6,0);
  \foreach \l/\r/\k/\hh/\col in {0/6/0/2.05/navy,1/5/1/1.39/teal,2/4/2/.77/ochre}{
      \draw[\col,thick] (\l,0) .. controls (\l,\hh*1.34) and (\r,\hh*1.34) .. (\r,0);
      \node[fill=white,inner sep=1.3pt,text=\col] at (3,\hh) {block $\k$};
  }
  \node[anchor=east] at (-.38,0) {Segment $i$};
  \node[anchor=east] at (-.38,-.73) {Start block $j_i$};
  \foreach \x/\i/\a in {0/1/1,1/2/2,2/3/3,3/4/4,4/5/3,5/6/2,6/7/1}{
    \node[dot] at (\x,0) {$\i$};
    \node at (\x,-.73) {$\a$};
  }
\end{tikzpicture}
\caption{The long transfers on one side of a head excursion. Block $0$
belongs to the supplied triple at segments $1$ and $7$ only. Block $1$
is passed from $2$ to $6$, and block $2$ from $3$ to $5$. Transfers
between consecutive segments are omitted.}
\label{fig:excursion}
\end{figure}

\subsection{A hierarchy of intervals}\label{sec:hierarchy}

Contraction of intervals can create a vertex of large degree even when
the original degree is bounded. We will split intervals at each scale to
bound all degrees simultaneously, increasing the number of intervals by
only a constant factor. The following two lemmas concern the original
network of a fixed record.

\begin{definition}[Simple quotient]\label{def:quotient}
Let $\mathcal I$ be a partition of the segments into consecutive
intervals. The \emph{simple quotient} of the original network by
$\mathcal I$ is the graph on $\mathcal I$ obtained by merging each
interval into a vertex, deleting loops, and identifying parallel edges.
\end{definition}

\begin{lemma}[Sparse interval quotients]\label{lem:order}
There is a constant $C$, depending only on the machine, such that for
every record and every partition of the segments into $g\ge1$
consecutive intervals, the simple quotient has degree sum at most $Cg$.
\end{lemma}

The lemma is the only place where the proof uses the geometry of the
tapes. The constant does not depend on the sizes of the intervals, which
may be very unequal. Bounded degree of the original network would not be
enough: Section~\ref{sec:questions} gives a bounded-degree network with
an order in which the quotient by $g$ intervals has $\Theta(g^2)$ edges.

\begin{proof}
\pstep{Noninterleaving classes}
The wires between consecutive segments form one class.
For one tape, consider a block $k$ passed from segment $i_1$ to segment $i_2$ with $i_2>i_1+1$.
For $i_1<t<i_2$, block $k$ is absent from the three supplied blocks, so either $j_t\ge k+2$ or $j_t\le k-2$.
Since the indices of successive blocks differ by at most one, the same alternative holds throughout this interval.
In the first case $j_{i_1}=j_{i_2}=k+1$.
If two wires of this case for blocks $k,k'$ had endpoints $i_1<i_1'<i_2<i_2'$, then $k'+1\ge k+2$ and $k+1\ge k'+2$, a contradiction.
The other case is symmetric.
We therefore have a constant number of classes in which no two wires interleave.
A decomposition of this kind into noncrossing pages goes back to Paul, Pippenger, Szemer\'edi and Trotter~\cite{PPST83}.

\pstep{Contraction}
This property survives contraction of consecutive intervals, since four
distinct interleaving intervals would give four interleaving endpoints.

\pstep{Counting}
On $g\ge2$ cyclically ordered vertices there are at most $2g-3$ distinct
noncrossing edges, by triangulation for $g\ge3$ and direct inspection for
$g=2$. Sum over the classes and count both ends. For $g=1$ the quotient
is edgeless.
\end{proof}

\begin{lemma}[Nested partitions of bounded degree]\label{lem:refinement}
There is a constant $\Delta\ge2$, depending only on the machine, with the
following property. Let $S\ge0$, let $P_0=1$ and $P_{i+1}=k_iP_i$ for
integers $k_i\ge4$, $0\le i<S$, and append isolated unit tables to bring
the number of vertices to a multiple $n_*$ of $P_S$. Then there are
interval partitions $\mathcal I_0,\ldots,\mathcal I_S$, each refining the
next, such that
\[
  |I|\le P_i\quad (I\in\mathcal I_i),\qquad
  |\mathcal I_i|\le 4 n_*/P_i,
\]
and all closed neighborhoods in every simple quotient $F_i$ by
$\mathcal I_i$ have size at most $\Delta$. The partitions can be
constructed from lists of boundaries and the original wires.
\end{lemma}
\begin{proof}
Let $a$ bound the original simple degree and choose an integer $K>2C$,
with $C$ from Lemma~\ref{lem:order}. We show that $\Delta=2K+a+1$ works.

\pstep{Splitting one partition}
Start with any partition into $g$ intervals.
If a part has degree at least $2K+a$, split off its shortest prefix meeting at least $K$ other parts by an edge.
The last vertex of the prefix adds at most $a$ neighbors, so the prefix meets fewer than $K+a$ other parts.
Both new parts have degree at least $K$.
Splits elsewhere cannot reduce this degree.
Repeat with the leftmost eligible part until none remains.

\pstep{Counting the parts}
Among the resulting $g'$ parts at most $g$ were never split off or
created by a split. Each of the others has degree at least $K$. Hence
$K(g'-g)\le Cg'$ by Lemma~\ref{lem:order}, so $g'\le2g$ since $K>2C$.
Padding preserves the same degree-sum estimate.

\pstep{Nesting across levels}
Now work from $S$ down to $0$.
At level $i$ take the union of the grid boundaries of step $P_i$ and the boundaries already chosen for level $i+1$, then perform the splits.
There are at most $2(n_*/P_i+|\mathcal I_{i+1}|)$ parts, omitting the second term at level $S$.
Induction gives the asserted bound since $k_i\ge4$.
Every part of the final partition at level $i$ has degree less than
$2K+a$, so its closed neighborhood has at most $2K+a+1=\Delta$ elements.
\end{proof}

The graphs $F_i$ remain fixed throughout the algorithm.
A new wire will carry an upper bound on the distance between its projected endpoints in every coarser $F_i$.
Thus we can use this hierarchy even after replacements have destroyed the noninterleaving property.


\section{An asymmetric replacement on six sites}\label{sec:local}

The first saving comes from repeated replacements of two equality tensors.
We use the placements in~\cite[Section~12.1, Figure~6]{EG}, with two auxiliary edges omitted; our auxiliary site $U$ is the party called $N$ there.
A replacement introduces six wires, of which only three need to survive.
Its cost depends on which three we keep.
We choose between two possible placements after we know the term of the identity being used.

\subsection{Mass, energy, and the comparison lemma}\label{sec:mass}

\begin{definition}[Mass, energy and width]\label{def:energy}
A \emph{weighted} wire $e$ has an integer width $w_e\ge0$ and a positive
rational \emph{mass} $a_e$. For a finite collection of weighted wires put
\[
  \mass=\sum_e a_e,\qquad
  \energy=\sum_e\frac{w_e^2}{a_e},\qquad
  \width=\sum_e w_e.
\]
\end{definition}

By Cauchy--Schwarz, $\width\le\sqrt{\mass\energy}$.
Initially we take $a_e=w_e$ on the nonempty wires and omit the others.
Thus both $\mass$ and $\energy$ start at $O(H)$.
It will suffice to keep the active mass at most this large and reduce the active energy to $O(H/L)$, provided we can also control the wires that leave the active collection.
A wire may later have width zero and still carry positive mass.

\begin{definition}[Comparison parameters]\label{def:parameters}
For an integer $j\ge2$ put
\begin{equation}\label{eq:parameters}
  \begin{gathered}
    p=j^{-2},\qquad t=1-p,\qquad h=j^5,\qquad s=1-pt/h,\\
    N=h+s,\qquad D=h+1-pt,\qquad \beta=D/N+h^{-2}.
  \end{gathered}
\end{equation}
\end{definition}

The difference $N-D=pt(1-1/h)$ gives $\beta<1$ for $j\ge2$.
At six sites $A,B,C,\mathsf D,M,U$, place two \emph{demand} wires $AB,C\mathsf D$ of masses $hm,sm$, where $m>0$ is rational.
The typeface of $\mathsf D$ distinguishes the site from the number $D$.
The six \emph{supply} wires form a cycle and come in two batches.
Their parameters are
\begin{center}
\begin{tabular}{c@{\qquad}ccc@{\qquad}ccc}
\toprule
Batch & \multicolumn{3}{c}{$1$} & \multicolumn{3}{c}{$0$}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Wire $e$ & $AC$ & $AM$ & $\mathsf D U$ & $BC$ & $BU$ & $\mathsf D M$\\
\midrule
$\theta_e$ & $p$ & $p$ & $p$ & $t$ & $t$ & $t$\\
$r_e$ & $h-pt$ & $t$ & $p$ & $h-pt$ & $p$ & $t$\\
\bottomrule
\end{tabular}
\end{center}
Set $q_e=(N/D)r_e$.
The $q_e$ in each batch sum to $N$.
We give the supply wire $e$ mass $m q_e$ whenever it survives.

\begin{lemma}[Local comparison]\label{lem:local}
There are absolute constants $j_\star$ and $c_\star$ such that for every
integer $j\ge j_\star$ the following holds, with the parameters of
Definition~\ref{def:parameters}. For every pair of integer widths
$b_1,b_2\ge0$, the product of the two demand equalities, of widths $b_1$
on $AB$ and $b_2$ on $C\mathsf D$, is a sum of networks on the six sites
using only the supply wires. Each site has a local table whose arguments
are the supply ends at that site and its open demand ends, if any. The
identity holds over the integers for every assignment to the open ends.
In every summand the supply widths $c_e$ satisfy
\begin{equation}\label{eq:local-energy}
  \sum_e\theta_e \frac{c_e^2}{q_e}
   \le \beta\left(\frac{b_1^2}{h}+\frac{b_2^2}{s}\right)+B_j,
  \qquad B_j\le 2^{j^{c_\star}}.
\end{equation}
Each summand has an index of at most $c_\star\log(2+b_1+b_2)+j^{c_\star}$
bits. Given $j,b_1,b_2$ and an $l$-bit prime, one can enumerate the
indices without repetition, recover the six widths, and evaluate a
specified local entry modulo the prime, using at most
$2^{j^{c_\star}}(1+b_1+b_2+l)$ work bits.
\end{lemma}

Dividing~\eqref{eq:local-energy} by $m$ shows how the lemma is used. The
left side is $t$ times the retained energy of one layout below plus $p$
times that of the other, and the right side is $\beta$ times the energy of
the demand plus $B_j/m$. Since $\beta<1$, the weighted average of the two
layouts saves a fraction $1-\beta\approx p/h$ of the demand energy. The
additive term is harmless because the masses $m$ that occur are large;
Section~\ref{sec:uniform} bounds the total contribution of $B_j/m$.

Sections~\ref{sec:price}--\ref{sec:realization} prove Lemma~\ref{lem:local};
the proof is completed at the end of Section~\ref{sec:packets}.
We explain the choice of parameters now.
This also gives a separate fixed-$j$ version in which constants may depend arbitrarily on $j$ and finitely many primes may be excluded.
The rest of this subsection relies on the spectral theory of~\cite{EG}.
It motivates the parameters and supports only the fixed-$j$ variant of Remark~\ref{prop:fixed}.
The proof of Theorem~\ref{thm:main} does not use it: Sections~\ref{sec:price}--\ref{sec:realization} prove the uniform comparison directly, from the identity reproduced in Appendix~\ref{sec:crossing-app}.

\paragraph{The squared-distance comparison.}
Use the spectral formulation of~\cite[Corollary 3.4 and Theorems 4.3 and 12.1]{EG} over $\mathbb Q$.
For each spectral point, the induced distances on the sites admit a common CAT$(0)$ extension after identifying sites at distance zero.
Write $XY$ for the distance between $X$ and $Y$, and take $V$ at fraction $p$ along a geodesic from $A$ to $B$.
The geometric input is the inequality
\[
  t\,AX^2+p\,BX^2\ge VX^2+pt\,AB^2 .
\]
Let $d_e$ denote the distance between the endpoints of $e$ and put $a_e^*=r_e/\theta_e$.
We claim that
\begin{equation}\label{eq:cat}
  \sum_e a_e^*d_e^2\ \ge\ h\,AB^2+s\,C\mathsf D^2 .
\end{equation}
Indeed, the contribution from $AC,BC$ is
\[
  \frac{h-pt}{pt}\left(t\,AC^2+p\,BC^2\right)
    \ge \left(\frac h{pt}-1\right)CV^2+(h-pt)AB^2 .
\]
On the path from $A$ through $M$ to $\mathsf D$, the two coefficients are $t/p$ and $1$.
Their reciprocals sum to $1/t$, so weighted Cauchy--Schwarz and the triangle inequality give a contribution at least $t\,A\mathsf D^2$.
The path from $B$ through $U$ analogously gives at least $p\,B\mathsf D^2$.
Together these two paths contribute at least $V\mathsf D^2+pt\,AB^2$.
This restores the missing $pt\,AB^2$.
The remaining terms satisfy
\[
  \left(\frac h{pt}-1\right)CV^2+V\mathsf D^2
  \ge (1-pt/h)C\mathsf D^2=s\,C\mathsf D^2 ,
\]
again by weighted Cauchy--Schwarz.

Since $a_e^*=(D/N)q_e/\theta_e$, the comparison has factor $D/N$ for demand masses $h,s$ and supply masses $q_e/\theta_e$.
The supply graph is connected and $\beta>D/N$.
For fixed $j$, the comparison theorem cited above therefore gives~\eqref{eq:local-energy} with constants depending on $j$.
The finitely many rational maps can be built into a machine, excluding the primes dividing their denominators.
In the construction following (12.2) of~\cite{EG}, one scans constant-size choice fields in order, checks consistency on incident wires, data offsets and padding, and multiplies entries of fixed tables.
A constant number of counters suffices for the total widths at fixed $j$.
The space used is $O_j(1+b_1+b_2+l)$.
This argument leaves the dependence on $j$ unspecified, which is why we will need a quantitative proof for the full logarithmic saving.

\subsection{Two ways to contract a term}\label{sec:layouts}

We distinguish the six sites in the identity from the locations where their tables will be evaluated.
Fix locations $x,y,z'$ for $A,B,\mathsf D$ respectively.
For either choice of where to place $C$, we can place the two auxiliary sites so that a whole batch is internal to locations, as in Figure~\ref{fig:layouts}.
\begin{center}
\begin{tabular}{ccccccl}
\toprule
Layout & $C$ & $M$ & $U$ & Internal batch & Retained batch & Retained links\\
\midrule
$0$ & $x$ & $x$ & $z'$ & $1$ & $0$ & $xy,\ yz',\ xz'$\\
$1$ & $y$ & $z'$ & $y$ & $0$ & $1$ & $xy,\ xz',\ yz'$\\
\bottomrule
\end{tabular}
\end{center}
In either layout the retained links $xy,xz',yz'$ have respective masses
\begin{equation}\label{eq:masses}
 \frac{Nm}{D}\,(h-pt,\ t,\ p).
\end{equation}
In particular, the total mass of these links equals the original mass $Nm$.
We keep the three links in this accounting even when some locations coincide.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
    every node/.style={font=\small},
    site/.style={circle,fill=white,draw=navy,minimum size=5.6mm,inner sep=1pt},
    loc/.style={rectangle,rounded corners=2pt,minimum width=10mm,
        minimum height=6mm,fill=white,draw=navy,inner sep=2pt}]
  \coordinate (A) at (-1.28,.75);
  \coordinate (B) at (1.28,.75);
  \coordinate (C) at (0,1.5);
  \coordinate (U) at (1.28,-.75);
  \coordinate (M) at (-1.28,-.75);
  \coordinate (D) at (0,-1.5);
  \draw[navy,dashed] (A)--(B) (C)--(D);
  \draw[ochre,very thick] (C)--(A)--(M) (D)--(U);
  \draw[teal,very thick] (C)--(B)--(U) (D)--(M);
  \foreach \s in {A,B,C,U,M} \node[site] at (\s) {$\s$};
  \node[site] at (D) {$\mathsf D$};
  \node[navy] at (0,-2.12) {Six sites};
  \foreach \i/\col/\xx/\yy/\zz/\toplink/\leftlink/\rightlink in
    {0/teal/{A,C,M}/{B}/{\mathsf D,U}/{BC}/{\mathsf D M}/{BU},
     1/ochre/{A}/{B,C,U}/{\mathsf D,M}/{AC}/{AM}/{\mathsf D U}} {
   \begin{scope}[xshift={(4.66+4.68*\i)*1cm}]
    \coordinate (x) at (-1.58,.87);
    \coordinate (y) at (1.58,.87);
    \coordinate (z) at (0,-1.22);
    \draw[\col,very thick] (x)--node[above] {$\toplink$} (y)
      -- node[right=2pt] {$\rightlink$} (z)
      -- node[left=2pt] {$\leftlink$} (x);
    \node[loc,label=above:{$x$}] at (x) {$\xx$};
    \node[loc,label=above:{$y$}] at (y) {$\yy$};
    \node[loc,label=below:{$z'$}] at (z) {$\zz$};
    \node[\col] at (0,-2.12) {Layout \i};
   \end{scope}
  }
\end{tikzpicture}
\caption{The two dashed edges specify the demand.
In layout $0$, $AC$, $AM$ and $\mathsf D U$ become internal.
In layout $1$, $BC$, $BU$ and $\mathsf D M$ become internal.
The retained triangle has the same masses in both layouts.}
\label{fig:layouts}
\end{figure}

In the algorithm, a round expands the identities of many comparisons at
once. The next lemma shows that a single layout for the entire list loses
nothing compared with the weighted average in Lemma~\ref{lem:local}.

\begin{lemma}[One layout for a list of comparisons]\label{lem:layout}
Consider a finite list of comparisons, the $k$th with demand masses
$hm_k,sm_k$ and demand widths $b_{1,k},b_{2,k}$, and fix one summand of
the identity of Lemma~\ref{lem:local} for each comparison. For $b=0,1$ let
$\energy^{(b)}$ be the sum over the list of the energies of the retained
links in layout $b$, and let
$\energy_{\rm dem}=\sum_k\big(b_{1,k}^2/(hm_k)+b_{2,k}^2/(sm_k)\big)$ be the
energy of the demand. Then
\[
  \min\{\energy^{(0)},\energy^{(1)}\}
   \le \beta\,\energy_{\rm dem}+\sum_k\frac{B_j}{m_k}.
\]
\end{lemma}

\begin{proof}
In layout $0$ the retained links carry the supply wires of batch~$0$, for
which $\theta_e=t$, with mass $m_kq_e$. In layout $1$ they carry batch~$1$,
for which $\theta_e=p$. Hence
\begin{align*}
  \min\{\energy^{(0)},\energy^{(1)}\}
   &\le t\energy^{(0)}+p\energy^{(1)}
    = \sum_k\frac1{m_k}\sum_e\theta_e\frac{c_e^2}{q_e}\\
   &\le \beta\,\energy_{\rm dem}
       +\sum_k\frac{B_j}{m_k},
\end{align*}
where the last step is~\eqref{eq:local-energy} for each comparison,
divided by $m_k$.
\end{proof}

The algorithm uses the layout of smaller total retained energy, with a
fixed tie rule. The location of a site affects which indices are summed
locally but does not affect the tensor identity. Summing the two layouts
would count the term twice. The next section explains why even a table
used in many comparisons can be placed consistently in either layout.


\section{One round of compression}\label{sec:round}

The local comparison saves energy when the two demands occur in a prescribed mass ratio and the table at $C$ can be placed at either end of $AB$.
In a network a single table contributes many arguments.
Placing one of them at $x$ and another at $y$ would require a further mechanism to make the table available at both locations.
We avoid that cost by assigning each table a single destination in each layout, before subdividing any of its bit strings.

\paragraph{The state at the start of a round.}
Round $i$ passes from $\mathcal I_i$ to $\mathcal I_{i+1}$, for $0\le i<S$.
Its length cap $B_i$ is fixed for the round, and the caps are nondecreasing in $i$; put $B_S=B_{S-1}$.
When the round is clear we write $B=B_i$.

\begin{definition}[Summand at the start of a round]\label{def:state}
A \emph{summand at the start of round $i$} is a network
(Definition~\ref{def:network}) whose vertices are grouped by the
intervals of $\mathcal I_i$, together with the following data.
\begin{enumerate}
  \item Each vertex is either a \emph{main} vertex or a \emph{dummy}
  vertex with constant table one.
  \item Each wire is either \emph{active} or \emph{frozen}. An active wire
  $e$ carries, besides its width $w_e$, a positive rational mass $a_e$ and
  an integer length $u_e$. A frozen wire keeps its two arguments at their
  tables for the final contraction.
  \item The external bits fixed in earlier rounds, which are part of the
  index of the summand.
\end{enumerate}
The statistics $\lambda,\mass,\energy,\width,\meanq,\momt$ are always
computed from the active wires alone.
\end{definition}

The following lemma collects what each round preserves.
We prove it at the end of Section~\ref{sec:moments}, after the freezing rule.

\begin{lemma}[Round invariant]\label{lem:invariant}
For each $0\le i\le S$, every summand at the start of round $i$ produced
by Algorithm~\ref{alg:round} has the following properties.
\begin{enumerate}[label=\textup{(R\arabic*)}]
  \item\label{inv:vertices} Each interval of $\mathcal I_i$ contains one main vertex and at most two dummy vertices.
  Every wire at a dummy vertex is active and has width zero.
  \item\label{inv:wires} Every active wire $e$ joins two distinct vertices and has an integer width $w_e\ge0$, a positive rational mass $a_e$ and an integer length $u_e$ with $1\le u_e\le B_i$.
  \item\label{inv:lengths} For every active wire $e$ and every $d$ with $i<d\le S$, the intervals of $\mathcal I_d$ containing the two endpoints of $e$ are at distance at most $u_e$ in $F_d$.
  \item\label{inv:frozen} Both arguments of every frozen wire are attached to main tables.
  \item\label{inv:value} Summed over all current summands and over the external bits fixed so far, the network values add up to the same total as at $i=0$.
\end{enumerate}
Moreover, during round $i$ the freezing rule leaves the active incidence $\lambda_x$ of every box $x$ unchanged.
\end{lemma}

The invariant is what allows the round to be iterated: \ref{inv:lengths}
replaces the noninterleaving property of Lemma~\ref{lem:order}, which
replacements destroy, by distance bounds in the fixed quotients $F_d$,
and \ref{inv:value} says that no round changes the count.
At $i=0$ the intervals are singletons and there are no dummy or frozen wires.
Each original wire of positive width joins two distinct segments that are adjacent in the original network, so its endpoints are at distance at most one in every quotient $F_d$; it receives length one and mass equal to its width.
Wires of width zero have a single value and are omitted.
Thus the lemma holds at the start.

Call the $g=|\mathcal I_{i+1}|$ parent intervals \emph{boxes}.
Write $\lambda_x$ for the total mass of active ends in box $x$.
For $\lambda_x>0$, draw such an end with probability proportional to its mass.
Let $K(x;y,u)$ be the probability that the opposite end is in box $y$ and that the wire has length $u$.
In particular $x=y$ is allowed.
We have
\[
  \lambda_x K(x;y,u)=\lambda_y K(y;x,u).
\]
Ignore boxes of zero incidence when drawing ends.
We also use $K$ for the transition matrix with the length summed out.
The radius-$B$ ball of any box in $F_{i+1}$ has size at most $\Delta^B$ by Lemma~\ref{lem:refinement}.
By~\ref{inv:wires} and~\ref{inv:lengths} with $d=i+1$, each row therefore admits at most $J=B\Delta^B$ possible pairs $(y,u)$, regardless of wire multiplicities.

Algorithm~\ref{alg:round} summarizes the round. The remainder of this
section and Section~\ref{sec:moments} describe and analyze its steps.

\begin{algorithm}[htbp]
\caption{One round of compression (round $i$, cap $B=B_i$, parameter $j$)}\label{alg:round}
\begin{algorithmic}[1]
\Require a summand at the start of round $i$ (Definition~\ref{def:state})
\Ensure a list of summands at the start of round $i+1$, with the same total value
\State Call the intervals of $\mathcal I_{i+1}$ boxes; compute the incidence $\lambda$ and the transition rule $K$
\State Choose marks, draws and trimmings deterministically \Comment{Lemma~\ref{lem:assignment}}
\State Split the demand wires, concatenate each bundle, allocate substrings \Comment{Lemma~\ref{lem:allocation}}
\For{each assignment of the external bits}
  \For{each list of term indices of Lemma~\ref{lem:local}, one per allocated demand pair}
    \State Choose the layout of smaller retained energy \Comment{Lemma~\ref{lem:layout}}
    \State Place every old table at one box and form the new main tables \Comment{Section~\ref{sec:rounding}}
    \State Apply the freezing rule \Comment{Section~\ref{sec:moments}}
    \State Output the resulting summand
  \EndFor
\EndFor
\end{algorithmic}
\end{algorithm}

\subsection{Assigning entire tables}\label{sec:assign}

The following experiment defines an ideal distribution of output masses and lengths.
The algorithm itself will deterministically choose one outcome close to that distribution.
Independently mark each vertex of positive active incidence \emph{thick} with probability $a=\sqrt{h/N}$ and \emph{thin} otherwise.
Each thin vertex in box $x$ independently draws one pair $(y,u)$ from $K(x;\cdot)$, to be used for all its incident wires.
Vertices of zero incidence stay in their boxes.

\begin{enumerate}
  \item On a wire with two thick ends, split the mass equally between the two possible orientations from $A$ to $B$.
  Pool these pieces into \emph{bundles} indexed by the ordered pair of boxes $x,y$ and the length $u$.
  \item On a wire with two thin ends, split the mass equally between the two possible orientations from $C$ to $\mathsf D$.
  On a wire with one thin end, use the whole mass with that end at $C$.
\end{enumerate}

Each piece of the second kind requests the bundle $(x,y,u)$ selected by its $C$ vertex.
Its \emph{record} consists of this bundle, the original box $z$ at $\mathsf D$, the original wire length $v$, and the draw $(w,d)$ of the $\mathsf D$ vertex if thin.
Use $(w,d)=(z,0)$ for a thick $\mathsf D$.
For an end at $x$ the expected fractions of mass used as $A$ and $C$ are respectively $a^2/2$ and $(1-a)^2/2+a(1-a)=(1-a^2)/2$.
Independence here uses the fact that the two vertices are distinct, even if they are in the same box.
Consequently the expected available $AB$ mass and requested $C\mathsf D$ mass of a bundle are
\[
  \frac{\lambda_x}{2}a^2 K(x;y,u),\qquad
  \frac{\lambda_x}{2}(1-a^2)K(x;y,u).
\]
Their ratio is exactly $h:s$ when the bundle has positive expected mass.
To distribute the latter expectation among records, independently draw $(z,v)$ from $K(x;\cdot)$.
Then with probability
\[
  d_*=\frac{(1-a)^2}{1-a^2}=\frac{1-a}{1+a}
\]
draw $(w,d)$ from $K(z;\cdot)$, and otherwise use $(z,0)$.
This follows by attributing the fraction $(1-a)^2/2$ to an opposite thin vertex.
These are identities of expected masses and require no independence between the records of different wires.

\paragraph{From records to retained links.}
For a record of mass $sm$, reserve mass $hm$ in the requested bundle.
A thick vertex always stays in its original box.
A matched thin vertex with draw $(y,u)$ stays at $x$ in layout $0$ and moves to $y$ in layout $1$.
In every other comparison where it serves as $\mathsf D$, it follows this same placement.
For the displayed record set $(z',d')=(z,0)$ in layout $0$ and $(z',d')=(w,d)$ in layout $1$.
The links $xy,xz',yz'$ have the masses in~\eqref{eq:masses} and respective lengths
\begin{equation}\label{eq:linklengths}
  u,\qquad v+d',\qquad u+v+d'.
\end{equation}
We use the length of a draw even if its source and destination coincide.
The bounds in every coarser quotient follow by concatenating paths through $x$ and $z$, since each box projects to one vertex there.
The new lengths are at most $3B$.

Apply this rule linearly to the expected record masses, counting both ends of every resulting link.
This defines the \emph{ideal output} on ordered triples (box, opposite box, length) for either layout.
A particular realization may lack enough $AB$ mass for some records.
The following lemma bounds the effect of trimming it to capacity.

\begin{lemma}[Assignment and trimming]\label{lem:assignment}
  For every $c_{\mass}\ge1$ there is a constant $C_1$, depending only on
  $c_{\mass}$, such that the following holds in every round $i$ and for
  every $j\ge j_\star$. Suppose the total active mass is at most
  $c_{\mass}H$ and the active mass incident to any one old vertex is at
  most $D_i$. Then one can deterministically choose marks and draws and
  then trim requests, by deleting whole sets of $C$ requests of individual
  thin vertices, so that the following hold with
  \begin{equation}\label{eq:error}
    e_i=C_1 j^{C_1}\left(\sqrt{g(1+J)^3 H D_i}+g(1+J)D_i\right).
  \end{equation}
  \begin{enumerate}
    \item The total unmatched mass on both demand types is at most $e_i$.
    \item In either layout the oriented mass distribution of the retained
    links, before freezing, differs from the ideal output in $\ell_1$ norm
    by at most $e_i$.
  \end{enumerate}
\end{lemma}

The ideal output balances supply and requests exactly in every bundle,
so the error comes only from fluctuations. The bound~\eqref{eq:error} is
small compared with $H$ because the dimension $g(1+J)^3$ of the record
vector is much smaller than $H/D_i$; Section~\ref{sec:uniform} chooses
the scales so that $e_i\le H2^{-\Omega(L^{3/4})}$.

\begin{proof}
  \pstep{Variance of the record vector}
  Form the vector of available masses by bundle and requested masses by full record, before trimming.
  Its dimension is $O(g(1+J)^3)$ since a record uses at most three draws from rows with support size at most $J$.
  Its contribution from an edge $e$ has $\ell_1$ norm at most $a_e$ and depends only on the independent random labels at the endpoints.
  Disjoint edges give zero covariance.
  For any two edges $e,f$ the sum over coordinates of the absolute covariances is at most $2a_ea_f$, by bounding separately the product moment and the product of the means.
  The total mass of edges meeting $e$ is at most $2D_i$.
  Thus the sum of the coordinate variances is at most $4c_{\mass}HD_i$.

  \pstep{Choosing an assignment}
  Let $\Xi$ be the $\ell_1$ distance of this vector from its expectation.
  Cauchy--Schwarz gives
  \[
    \mathbb E\Xi=O\left(\sqrt{g(1+J)^3 H D_i}\right).
  \]
  Enumerate assignments in the support of the experiment and take the first minimizing $\Xi$.
  All entries lie in the single quadratic field $\mathbb Q(a)$, which may equal $\mathbb Q$.
  Section~\ref{sec:workspace} accounts for exact comparisons.

  \pstep{Trimming overfull bundles}
  For a bundle with available mass $A_0$ and requested mass $R_0$, the capacity for requests is $sA_0/h$.
  For an overfull bundle, remove thin vertices in a fixed order until it fits.
  A vertex requests just one bundle, and its requests have total mass at most $D_i$.
  The mass removed from a bundle is therefore at most $(R_0-sA_0/h)_++D_i$, where $r_+=\max\{r,0\}$.
  The excesses before removing vertices sum to at most $(1+s/h)\Xi$ by the exact balance in expectation.
  There are at most $gJ$ bundles.
  The total removed request mass $R_{\rm del}$ and unused available mass $A_{\rm left}$ satisfy
  \[
    R_{\rm del}\le (1+s/h)\Xi+gJD_i,\qquad
    A_{\rm left}\le (1+h/s)\Xi+(h/s)R_{\rm del}.
  \]
  The second inequality follows by subtracting $h/s$ times the mass of surviving requests from the total available mass.

  \pstep{Resetting destinations}
  A removed vertex stays in its original box.
  Its surviving appearances as $\mathsf D$ can therefore change their destinations in layout $1$.
  We reset their last draw to $(z,0)$.
  The mass of these appearances is at most the mass of its deleted requests, because on every incident wire the vertex served as $C$ for at least half the mass.
  The $\ell_1$ cost of deleting requests and updating the destinations is at most $3R_{\rm del}$.
  We can now allocate $hm$ from the prescribed bundle for each surviving request of mass $sm$.
  A unit of record mass produces $2N/s$ units of oriented mass under either layout.
  Hence the resulting discrepancy is at most $(2N/s)(\Xi+3R_{\rm del})$.

  \pstep{Conclusion}
  For $j\ge2$ we have $s\ge1/2$, so $h/s\le2j^5$ and $N/s\le4j^5$.
  The unmatched mass $R_{\rm del}+A_{\rm left}$ and the discrepancy
  $(2N/s)(\Xi+3R_{\rm del})$ are therefore both at most a constant times
  $j^5(\Xi+gJD_i)$. Together with the bound on $\Xi$ this proves both
  claims for a suitable $C_1$.
\end{proof}

\subsection{Integer widths and exactness}\label{sec:rounding}

The matching just constructed allocates rational masses.
To turn it into an identity of networks, we specify which argument bits are used and how to count every assignment exactly once.
An \emph{external} bit is enumerated in the outer sum, with its value fixed at both ends of its wire.

\begin{lemma}[Bit allocation and exactness]\label{lem:allocation}
In round $i$, let $\energy_i$ be the active energy before the round, $f_i$
the number of active wires, and $e_i$ as in Lemma~\ref{lem:assignment}.
Given the choices of that lemma, the round can be written as a sum over
external bits and lists of term indices such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item\label{it:alloc-ext} The number of external bits is at most
  \begin{equation}\label{eq:outer}
    \sqrt{\energy_i e_i}+O(f_i).
  \end{equation}
  \item\label{it:alloc-energy} In every summand the retained energy
  $\energy'$ before freezing satisfies
  \begin{equation}\label{eq:round-energy}
    \energy'\le \beta\energy_i+\sum_{\rm comparisons} B_j/m ,
  \end{equation}
  and the retained mass is at most the active mass before the round.
  \item\label{it:alloc-value} The sum over the external bits and the term
  indices of the new network values equals the old network value.
\end{enumerate}
\end{lemma}

\begin{proof}
\pstep{Splitting the demands}
Whenever a wire of mass $a_e$ and width $w_e$ is halved, give the two pieces $\lfloor w_e/2\rfloor$ bits each, in disjoint positions, and make any remaining bit external.
Their energies sum to at most $w_e^2/a_e$.
For each bundle of positive mass $A_0$, concatenate its strings in the same fixed order at both ends.
This is possible because every $A$ end in the bundle lies in one prescribed box and every $B$ end lies in another prescribed box, possibly the same one.
All these endpoints are thick.
Write $W_0$ for the concatenated width.
Allocate a disjoint consecutive substring of length $\lfloor W_0 hm/A_0\rfloor$ to each matched request, using the order of those requests.
Make unused bits of the bundle and all bits of unmatched $C\mathsf D$ pieces external.

\pstep{Energy of the allocation}
The energy of the concatenation is $W_0^2/A_0$, at most the sum of its constituent energies by Cauchy--Schwarz.
The sum of the allocated energies is bounded by
\[
  \sum_{\rm matched}\frac{\lfloor W_0 hm/A_0\rfloor^2}{hm}
    \le \frac{W_0^2}{A_0^2}\sum_{\rm matched}hm
    \le \frac{W_0^2}{A_0}.
\]
Hence the demand energy of the round is at most $\energy_i$.

\pstep{External bits}
Each bundle contributes at most $W_0$ times its unused mass fraction plus one bit per allocation to the external width.
Apply Cauchy--Schwarz to these fractional remainders and the unmatched $C\mathsf D$ pieces, with weights their unused masses.
The total of these weights is at most $e_i$ by Lemma~\ref{lem:assignment}.
There are at most $2f_i$ comparisons for $f_i$ active wires.
Including the losses from halving, this proves~\eqref{eq:outer}.

\pstep{Contraction at a box}
After fixing the external bits use Lemma~\ref{lem:local} on the allocated demand equalities.
Distribute the product of the sums, enumerating a list of term indices.
For each list use the common layout of smaller retained energy.
Lemma~\ref{lem:layout}, applied to this list with demand energy at most
$\energy_i$, gives~\eqref{eq:round-energy}.
By~\eqref{eq:masses}, the retained mass of a comparison equals its demand
mass, so the retained mass is at most the original active mass.
Pieces of width zero can still carry mass.

\pstep{Exactness}
Form the new main table of each box by multiplying the old tables placed there and the local replacement tables there, summing over their internal variables.
The auxiliary sites $M,U$ are private to a comparison.
The placement rule for thin vertices puts every old table at just one location, with every active argument attached exactly once, either to a fixed value or to its slot in an allocated string.
The frozen arguments follow their tables.
Marks, trimming, allocations, and the layout are deterministic functions of the data already fixed.
Consequently the sum over the external bits and genuine local term indices gives precisely the old network value, including when several sites have the same location.
\end{proof}


\section{Controlling lengths and freezing long wires}\label{sec:moments}

The inequality~\eqref{eq:round-energy} controls width, but a single long wire could allow a draw from a large set of boxes.
We keep a cap on active lengths by setting long wires aside and bounding their total width at the time of removal.
The crude bound $3B$ on the length produced by a round would be too expensive if iterated.
The distribution of the lengths allows a sharper estimate.

\begin{definition}[Length statistics]\label{def:lengthstats}
For the incidence measure $\lambda_x K(x;y,u)$ of the active wires define
\[
  \mu_x=\sum_{y,u} K(x;y,u)u,\qquad
  \meanq=\sum_x\lambda_x\mu_x^2,\qquad
  \momt=\sum_{x,y,u}\lambda_x K(x;y,u)u^2,
\]
with $\mu_x=0$ at boxes of zero incidence.
\end{definition}

Both statistics count ends, so $\momt$ is twice the sum of mass times squared length over wires.
The quantity $\meanq$ takes the mean at each box before squaring.
It controls products of lengths along a walk.
Passing to a coarser partition preserves $\momt$ and can only decrease $\meanq$, by convexity.

\begin{definition}[Freezing rule]\label{def:freezing}
At the end of round $i$, process each retained link as follows.
\begin{enumerate}
  \item If both ends are in the same box, sum the wire locally and replace
  it for bookkeeping by a wire of the same mass and length one between
  the two local dummy vertices.
  \item If the ends are in distinct boxes and the length exceeds $B_i$,
  \emph{freeze} the actual wire, leaving both of its arguments at their
  tables. At each of the two boxes insert a wire of half its mass and
  length one between the two local dummy vertices.
\end{enumerate}
All dummy wires have width zero.
\end{definition}

The two ends of a half-mass wire restore exactly the incidence removed at that box.
Thus the rule preserves the active incidence at each box, only shortens recorded lengths and leaves all active wires between distinct vertices.
The distance bound for coarser quotients continues to hold.
The next round can project the main and dummy vertices of a box to their common parent.

\begin{proof}[Proof of Lemma~\ref{lem:invariant}]
The case $i=0$ was checked after the statement.
Assume the lemma at the start of round $i<S$ and follow the round.
We check each property for the boxes, which are the intervals of $\mathcal I_{i+1}$.

\pstep{Placement}
Every old vertex, main or dummy, is placed at exactly one box in the chosen layout.
A thick vertex and a thin vertex removed by trimming stay in their own box.
A matched thin vertex stays in its box in layout $0$ and moves to the box of its draw in layout $1$, and it keeps this placement in every comparison in which it occurs.
The new main table of a box is the product of all old tables placed there and of the local replacement tables there, summed over their internal variables.
Every old vertex is absorbed in this way, the old dummy vertices included, since their tables are constant.
The only vertices of a box after the round are therefore its new main vertex and the dummy vertices created below.

\pstep{Arguments}
By Section~\ref{sec:rounding}, every active argument of an old table is attached exactly once, either to a fixed external bit or to its slot in an allocated demand string.
The demand strings are consumed by the identities of Lemma~\ref{lem:local}.
A frozen argument moves with its table, so by~\ref{inv:frozen} for round $i$ it ends at a new main table.

\pstep{Retained links}
The new wires of a comparison are its three retained links, joining the new main vertices of the boxes $x,y,z'$ of~\eqref{eq:linklengths}.
Their widths are the nonnegative integers given by Lemma~\ref{lem:local}, and their masses~\eqref{eq:masses} are positive.
Their lengths~\eqref{eq:linklengths} are at least one since $u,v\ge1$.
For~\ref{inv:lengths} fix $d$ with $i+1<d\le S$.
Each box projects to a single interval of $\mathcal I_d$.
A draw $(y,u)$ from $K(x;\cdot)$ comes from an active wire of length $u$ with one end in $x$ and the other in $y$.
By~\ref{inv:lengths} for round $i$, the projections of $x$ and $y$ are at distance at most $u$ in $F_d$.
The same holds for the original wire of the record, from $x$ to $z$ with length $v$, and for the pair $(z',d')$ of the chosen layout, which is either a draw from $K(z;\cdot)$ or $(z,0)$.
Every old active wire takes part in this accounting: its mass is split into demand pieces, and bits that are not allocated become external.
The triangle inequality in $F_d$ along $y,x,z,z'$ gives the bounds~\eqref{eq:linklengths}.
This applies equally to records whose last draw was reset by trimming.

\pstep{Freezing}
A retained link with both ends at one box joins the new main vertex to itself.
It is summed inside the main table, and the dummy wire that replaces it joins the two distinct dummy vertices of that box, with width zero and length one.
Its two ends lie in one interval of every $\mathcal I_d$ with $d>i+1$.
A link between distinct boxes of length greater than $B_i$ is frozen with both arguments at main tables, which proves~\ref{inv:frozen}, and the two dummy wires inserted for it have width zero and length one.
Every remaining active link joins distinct main vertices and has length at most $B_i\le B_{i+1}$.
Together with the placement step, this proves~\ref{inv:vertices}--\ref{inv:lengths} at the start of round $i+1$.
A wire of mass $a$ with both ends at $x$ contributes $2a$ to $\lambda_x$, as does its replacement.
A frozen wire of mass $a$ contributes $a$ at each of its boxes, as does the dummy wire of mass $a/2$ inserted there.
Hence $\lambda$ is unchanged.

\pstep{Value}
Lemma~\ref{lem:allocation}\ref{it:alloc-value} shows that the sum over the external bits and the term indices of the round reproduces each old network value exactly.
The freezing rule changes only which wires are active: a frozen wire is still summed in the final contraction, a local wire is summed inside its table, and a dummy wire of width zero has a single value between constant tables.
This proves~\ref{inv:value}.
\end{proof}

\begin{lemma}[Length moments]\label{lem:moments}
  In round $i$, let $\meanq,\momt$ be the statistics at the start of the
  round, $\meanq',\momt'$ those of the retained links, and $e_i$ as in
  Lemma~\ref{lem:assignment}.
  For the chosen layout let $\delta=0$ in layout $0$ and $\delta=d_*$ in layout $1$.
  Put
  \[
    \sigma=\frac{(1-\delta)p+\delta t}{D},\qquad
    \tau=\frac{\delta p}{D},\qquad
    \gamma=1+\sigma+2\tau=1+\frac{p+\delta}{D}.
  \]
  The actual output before freezing satisfies
  \begin{align*}
    \meanq'&\le\gamma^2\meanq+9B^2e_i,\\
    \momt'&\le\gamma\momt+3(\gamma-1)\meanq+9B^2e_i.
  \end{align*}
  The same upper bounds hold after freezing.
\end{lemma}

The factor $\gamma$ is the expected number of steps of $K$ in a retained
link, and $\gamma-1=(p+\delta)/D=O(p/h)$ is of the same order as the
energy saving $1-\beta$. The first moment enters only through $\meanq$,
which compares the lengths of consecutive steps. A crude bound by $3B$
for every new length would instead multiply $\momt$ by a constant in
every round.

\begin{proof}
  \pstep{The ideal output as a mixture of walks}
  First consider the ideal output of Section~\ref{sec:assign}.
  Its oriented measure is a mixture of walks of one, two and three steps of $K$ started with measure $\lambda$, with lengths added along each walk.
  The weights in the mixture are $1-\sigma-\tau,\sigma,\tau$.

  Indeed, at $x$ the expected $C\mathsf D$ mass is $\lambda_x s/(2N)$.
  Multiplying by $N/s$ for the mass of all three retained links gives $\lambda_x/2$.
  Given $x$, draw the steps to $y$ and to $z$ independently.
  Extend the latter by one step with probability $\delta$.
  The $xy$ link uses just one step.
  The $xz'$ link, of relative weight $t/D$, uses one or two.
  The $yz'$ link, of relative weight $p/D$, uses two or three.
  For this last link, reverse the step from $x$ to $y$ by detailed balance, including its length, to obtain a walk through $x$.
  Each of these walk laws is invariant under reversal, so counting both orientations cancels the factor $1/2$.

  \pstep{First and second moments}
  All three laws have initial measure $\lambda$.
  Their mixture has mean vector
  \[
    \mu+(\sigma+\tau)K\mu+\tau K^2\mu.
  \]
  Stationarity and Jensen's inequality give $\|K\mu\|_{\ell_2(\lambda)}\le\|\mu\|_{\ell_2(\lambda)}$.
  Hence the squared norm of this vector is at most $\gamma^2\meanq$.
  For any two consecutive steps the integrated product of their lengths equals $\meanq$.
  Conditional on the middle box, the incoming and outgoing lengths are independent with the same mean by reversibility.
  For the first and last of three steps the corresponding product integrates to $\langle\mu,K\mu\rangle_\lambda\le\meanq$.
  Thus the integrated square of the total length is
  \[
    \gamma\momt+2(\sigma+2\tau)\meanq+2\tau\langle\mu,K\mu\rangle_\lambda
    \le \gamma\momt+3(\gamma-1)\meanq.
  \]

  \pstep{Transfer to the actual output}
  To transfer the bounds to the actual output we must allow the initial masses at the boxes to change.
  For a nonnegative measure $\nu$ on lengths in $[1,3B]$, its mass times its squared mean, interpreted as zero at zero mass, is
  \[
    \max_{0\le r\le3B}\sum_u(2ru-r^2)\nu(u).
  \]
  The maximum is attained at the mean for positive mass.
  All coefficients have absolute value at most $9B^2$, so the difference between two such maxima is at most $9B^2$ times the $\ell_1$ distance between the measures.
  Apply this at each starting box and sum, using the $\ell_1$ bound $e_i$
  of Lemma~\ref{lem:assignment}.
  For $\momt$ the same estimate follows directly from $u^2\le9B^2$.
  The freezing rule cannot increase either statistic.
\end{proof}

\begin{corollary}[Frozen width]\label{cor:frozen}
The total width of the wires frozen at the end of round $i$ is at most
\begin{equation}\label{eq:frozen}
  \sqrt{\energy'\momt'/2}\,/B_i,
\end{equation}
where $\energy'$ and $\momt'$ are the pre-freezing values.
\end{corollary}

\begin{proof}
Since $\momt'$ counts both ends of every wire and a frozen wire has length
greater than $B_i$, the total mass of the newly frozen wires is at most
$\momt'/(2B_i^2)$. Cauchy--Schwarz, with the energy of these wires at most
$\energy'$, gives the bound.
\end{proof}

These bits will be counted in the final width.
They do not enter the external enumeration in~\eqref{eq:outer}.


\section{The schedule and the space bound}\label{sec:schedule}

Our target for the active energy is $O(H/L)$.
A stage of the schedule will roughly halve this energy while allowing the root mean square length to double.
By~\eqref{eq:frozen}, successive stages then increase the numerator of our freezing bound by about $\sqrt 2$ each.
We choose length caps that grow more slowly, so that the total frozen width can be estimated from the last stages.
At the same time the sum of all caps must be $O(L)$ to bound the sizes of neighborhoods used by the algorithm.

\subsection{Choosing the stages}\label{sec:stages}

Assume $H$ is sufficiently large throughout, using direct enumeration for
the finitely many smaller horizons.

\begin{definition}[Schedule]\label{def:schedule}
Fix integers $j_0\ge j_\star$, $K_0\ge20(1+\lceil\log\Delta\rceil)$ and
$c_0\ge0$, depending only on the machine; $j_0$ is taken sufficiently
large and $c_0$ is fixed in~\eqref{eq:budget} below. Put
\[
  m_0=\lfloor\log L\rfloor-c_0,\qquad A_*=2^{m_0}.
\]
The \emph{stages} run in decreasing order $q=m_0,m_0-1,\ldots,0$.
Stage $q$ uses the parameters~\eqref{eq:parameters} with $j=q+j_0$, and
consists of $\nu_q$ rounds, where $\nu_q$ is the least positive integer
with $(1+p/h)^{\nu_q}\ge2$. In each round $i$ of stage $q$ the cap and the
ratio in Lemma~\ref{lem:refinement} are
\begin{equation}\label{eq:scale}
  B=B(q)=2^{m_0-\lfloor q/4\rfloor},\qquad
  k_i=2^{K_0 B(q)}.
\end{equation}
Write $q(i)$ for the stage of round $i$, $S$ for the total number of
rounds, and set $P_0=1$ and $P_{i+1}=k_iP_i$.
\end{definition}

Thus the cap of round $i$ in Section~\ref{sec:round} is $B_i=B(q(i))$, and it never decreases.
Since $\nu_q=O(j^7)$, the total number of rounds is $S=O((m_0+j_0)^8)$.
The caps grow by a factor two every four stages, while the length scale
roughly doubles in every stage. The caps therefore lag behind the
lengths, which is why only a small width is frozen in any one stage.

The sum $\sum_i B(q(i))$ is at most a constant times $A_*\sum_{q\ge0}(q+j_0)^7 2^{-q/4}$.
The series converges, so we can fix $c_0$ sufficiently large that
\begin{equation}\label{eq:budget}
  \log P_S+\left(1+\sum_{i<S} B(q(i))\right)\log\Delta\le L/32.
\end{equation}
Thus $A_*=\Theta(L)$ and $P_S\le 2^{L/32}$.
Padding $n_0$ to its next multiple of $P_S$ gives $n_*=O(\sqrt H)$.
The schedule depends only on the machine and $H$, and can be generated by integer arithmetic on $\poly(L)$ bits.

\paragraph{Accumulation of the multiplicative factors.}
For the layout actually selected in round $i$, let $\gamma_i$ be the factor in Lemma~\ref{lem:moments} and let $\beta_i$ be given by~\eqref{eq:parameters}.

\begin{lemma}[Products over the stages]\label{lem:products}
For any prefix of $i$ rounds ending just before or just after a round of
stage $q$,
\begin{equation}\label{eq:products}
  \Gamma_i:=\prod_{r<i}\gamma_r=O(2^{m_0-q}),\qquad
  \prod_{r<i}\beta_r=O(2^{q-m_0}),
\end{equation}
with constants depending only on $j_0$.
\end{lemma}

\begin{proof}
Uniformly over layouts, $d_*=O(1/h)$ and
\[
  1\le\gamma_i\le1+p/h+O(h^{-2}),\qquad
  \beta_i=1-p/h+O(p^2/h+h^{-2}).
\]
By the choice of $\nu_q$ we have $\nu_q p/h=\ln 2+O(p/h)$.
Taking logarithms and summing over a stage gives
\[
  \prod_{i\,:\,q(i)=q}\gamma_i\le 2\exp(O(j^{-3})),\qquad
  \prod_{i\,:\,q(i)=q}\beta_i\le 2^{-1}\exp(O(j^{-2})),
\]
since $\nu_q/h^2=O(j^{-3})$ and $\nu_q p^2/h=O(j^{-2})$.
Both sequences of error exponents are summable as $j$ ranges over the stages.
This is the reason for allowing $j$ to vary.
The completed stages therefore give~\eqref{eq:products}, and a partial
stage changes either upper bound by at most a constant factor.
\end{proof}

\subsection{Uniform bounds for one summand}\label{sec:uniform}

We now bound all the additive costs along an arbitrary sequence of terms in the expansion.
We repeatedly use $2^{\poly(\log L)}=H^{o(1)}$.
Constants denoted by $C$ in these estimates depend only on the machine,
and may be enlarged a fixed number of times.

\begin{lemma}[Masses along a branch]\label{lem:masses}
Along every sequence of terms, the following hold at the start of every
round $i\le S$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item\label{it:mass-count} The numbers $f_i$ of active wires and of frozen wires are at most
  $C^in_*$, hence $H^{1/2+o(1)}$, and the total active mass is $O(H)$.
  \item\label{it:mass-precision} All masses have a common denominator of $\poly(\log L)$ bits;
  in particular $1/m\le2^{\poly(\log L)}$ in every comparison.
  \item\label{it:mass-local} For each $I\in\mathcal I_i$, the total active mass incident to the
  vertices in $I$ is at most $C^iC_Mb|I|$, where $C_M$ depends only on the
  machine. In particular Lemma~\ref{lem:assignment} applies with
  $D_i=C^iC_MbP_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
\pstep{Number of wires}
The total active mass never increases.
At level $i$ the number $f_i$ of active wires is at most $C^i O(n_*)$, since each wire gives at most two demand pieces and each comparison creates a bounded number of wires, including the dummy replacements.
After enlarging $C$, the same estimate holds for the number of frozen wires.
Both counts are $H^{1/2+o(1)}$, since $i\le S=\poly(\log L)$.

\pstep{Precision}
At each level the masses have a common denominator of $\poly(\log L)$ bits.
They start as integers.
In each comparison $sm$ is the mass of a single old wire or half of one.
By~\eqref{eq:masses} and the freezing rule, each new mass is this quantity times one of a constant number of rationals of bit length $O(\log j)$.
Multiplying all their denominators into the common denominator once per round suffices.
In particular $1/m\le 2^{\poly(\log L)}$ in every comparison.

\pstep{Mass at one interval}
The bound in~\ref{it:mass-local} holds initially by bounded degree and the initial widths.
To prove the induction step, let $x$ be a box in $\mathcal I_{i+1}$ and let $M_x$ be the total active incidence in its children.

First account for moving old tables.
The matched thin vertices placed at $x$ have total mass at their $C$ ends at most $(s/h)M_x$.
Indeed, for each such request the prescribed bundle has an $A$ end there in layout $0$ or a $B$ end there in layout $1$.
The allocations use disjoint portions of the bundle's mass.
All ends of these thin vertices together have mass at most twice their $C$ mass.
All other vertices placed at $x$ come from within $x$, so the incidence at $x$ after placement is at most $(1+2s/h)M_x$.

Now account for retained links.
In each comparison charge the new ends at $x,y,z'$ to the demand ports $A,B,\mathsf D$, respectively, using the names of the locations in~\eqref{eq:linklengths}.
By~\eqref{eq:masses} the three ratios of charged mass to port mass are bounded by $N/h,N/h,N/(sD)$.
Each is below two for large $j$.
These charges remain valid when locations coincide, and dummy replacements preserve total incidence.
Thus the new incidence at any box is at most $2(1+2s/h)$ times its old incidence.
Sum the induction hypothesis over its children to obtain the claim.
The number of children of a box need not be bounded by $k_i$, but only
their total size enters.
\end{proof}

\begin{lemma}[Matching errors and energy]\label{lem:energy}
Along every sequence of terms, for every round $i$ of stage $q$,
\[
  e_i\le H2^{-\Omega(L^{3/4})}
  \qquad\text{and}\qquad
  \energy_i,\ \energy'\ \le O(H\,2^{q-m_0}),
\]
where $\energy'$ denotes the retained energy of round $i$ just before
freezing. Moreover the external bits~\eqref{eq:outer} of all rounds
number $o(H/L^2)$.
\end{lemma}

\begin{proof}
\pstep{Matching errors}
Lemma~\ref{lem:masses} shows that Lemma~\ref{lem:assignment} applies with
$D_i=C^iC_MbP_i$. Use this choice, $g\le4n_*/(P_i k_i)$ and $J=B\Delta^B$
in~\eqref{eq:error}.
Since $bn_*=O(H)$, this gives
\[
  \frac{e_i}{H}
  \le O(C^i j^{O(1)})\left(
      \sqrt{\frac{(1+J)^3}{k_i}}+\frac{1+J}{k_i}\right)
  \le 2^{-\Omega(L^{3/4})}.
\]
For the last step use~\eqref{eq:scale}, $B\ge A_*^{3/4}$ and $i\le S=\poly(\log L)$.

\pstep{Energy}
The other additive cost is the sum of $B_j/m$ in~\eqref{eq:round-energy}.
Each term is at most $2^{\poly(\log L)}$ and there are $H^{1/2+o(1)}$ comparisons over all rounds.
The initial energy is $O(H)$ and freezing cannot increase energy.
Since each $\beta_i<1$, the total additive contribution to any later energy is at most $H^{1/2+o(1)}$.
By~\eqref{eq:round-energy} and Lemma~\ref{lem:products} applied to the
initial contribution, this gives the energy bound in stage $q$.

\pstep{External bits}
Summing~\eqref{eq:outer} over all rounds, with $\energy_i=O(H)$,
$e_i\le H2^{-\Omega(L^{3/4})}$ and $f_i=H^{1/2+o(1)}$, gives $o(H/L^2)$
external bits.
\end{proof}

\begin{proposition}[Width after the schedule]\label{prop:width}
Along every sequence of terms, the total width of all wires frozen in
rounds $0,\dots,S-1$ and the active width at the end of round $S-1$ are
both $O(H/\sqrt L)$, with constants depending only on the machine.
\end{proposition}

\begin{proof}
\pstep{Moments}
Write $\meanq_i,\momt_i$ for the statistics at the start of round $i$ and set $\chi_i=9B(q(i))^2 e_i$.
Both statistics start at $O(H)$, and $\sum_i \chi_i=o(H)$.
Divide the first recurrence in Lemma~\ref{lem:moments} by $\Gamma_{i+1}^2$ and use $\Gamma_{i+1}\ge1$ to obtain $\meanq_i=O(H\Gamma_i^2)$ by summation.
For the second recurrence we then have
\[
  \frac{\momt_{i+1}}{\Gamma_{i+1}}
  \le \frac{\momt_i}{\Gamma_i}
      +O\big(H(\gamma_i-1)\Gamma_i\big)+\chi_i .
\]
The sum of $(\gamma_r-1)\Gamma_r$ for $r<i$ equals $\Gamma_i-1$.
Thus $\momt_i=O(H\Gamma_i^2)$.
The same bounds at the output of a round hold before freezing with $\Gamma_{i+1}$, since the lemma bounds the pre-freezing quantities as well.

\pstep{Frozen width}
By Corollary~\ref{cor:frozen}, Lemma~\ref{lem:products} and
Lemma~\ref{lem:energy}, the width newly frozen in one round of stage $q$
is at most
\[
  O\left(\frac{H\,2^{(m_0-q)/2}}{B(q)}\right)
   = O\left(\frac{H}{\sqrt{A_*}}\,2^{-q/4}\right).
\]
The sum $\sum_{q\ge0} \nu_q 2^{-q/4}$ converges.
It follows that the entire frozen width is $O(H/\sqrt L)$, since
$A_*=\Theta(L)$.

\pstep{Active width}
At the end of stage $0$, Lemma~\ref{lem:energy} gives active energy
$O(H2^{-m_0})=O(H/L)$, and the active mass is $O(H)$, so
$\width\le\sqrt{\mass\energy}$ gives the same bound for the last active
width.
\end{proof}

\subsection{Workspace for the descriptions and tables}\label{sec:workspace}

To complete Proposition~\ref{prop:compress} we must generate the descriptions in small space and bound a single table call.
The second task includes recovering arguments inherited from earlier rounds, even if their tables have moved many times.

\begin{lemma}[Descriptions]\label{lem:descriptions}
Along every branch the descriptions of all rounds, the exact comparisons
of Lemma~\ref{lem:assignment} and Lemma~\ref{lem:layout}, and the
enumeration of the summands use $o(H/L)$ bits.
\end{lemma}

\begin{proof}
\pstep{Stored lists}
Store the lists of boundaries, marks, draws, allocations, placements, lengths, widths, masses and local indices for all rounds on the current branch.
The lists have $H^{1/2+o(1)}$ entries.
Masses use $O(L+\poly(\log L))$ bits, and the same bound holds for widths by~\eqref{eq:local-energy} and the energy estimates.
Lemma~\ref{lem:local} gives the same bound for a summand index.
Endpoints of allocated substrings are stored as offsets.
There are $O(g(1+J)^3)=O(n_*)$ possible record types per round by~\eqref{eq:scale}.
They can be enumerated from sparse lists of the supports of $K$.
There is no need to store a matrix on all pairs of boxes.

\pstep{Exact comparisons}
The minimization in Lemma~\ref{lem:assignment} can be implemented exactly.
Clear the common denominator of the masses and take the product of all positive incident mass numerators for the boxes.
Every conditional probability in $K$ has denominator dividing this product.
Its cube, together with the common mass denominator and the factors from $a=\sqrt{h/N}$, suffices for the joint record masses.
A number in $\mathbb Q(a)$ can be stored as $r_0+r_1a$ with rational $r_0,r_1$, and its sign can be tested by comparing squares if the two terms have opposite signs.
Hence we can compute $\Xi$ one coordinate at a time on a common denominator of $H^{1/2+o(1)}$ bits, regenerating individual expectations by scans.
The enumeration keeps just the current assignment and a best one.
Similarly the product of the supply mass numerators after clearing denominators suffices for comparing the two retained energies.
These computations use $H^{1/2+o(1)}$ work bits.

\pstep{Enumeration}
Summands are enumerated in depth-first order, so the external bits
in~\eqref{eq:outer} cost only the sum of their counts on one branch,
which is $o(H/L^2)$ by Lemma~\ref{lem:energy}.
\end{proof}

\begin{lemma}[Local workspace]\label{lem:workspace}
Along every branch, for every round $i$ and every box
$I\in\mathcal I_{i+1}$, all old active arguments, internal supply
variables and new retained arguments at $I$, including those about to be
frozen, use at most
\begin{equation}\label{eq:local-space}
  2^{\poly(\log L)}b|I|
\end{equation}
bits. The workspace for one application of Lemma~\ref{lem:local} also
fits this bound for primes of $O(L)$ bits.
\end{lemma}

\begin{proof}
\pstep{Ratio of width to mass}
At the start of any round the maximum ratio of width to mass on active wires is at most $2^{\poly(\log L)}$, with maximum zero for an empty collection.
To see this, start with ratio one.
Splitting into halves, concatenating and taking a rounded proportional share cannot increase the maximum.
If it is $R$ at the start of the round, the two demand widths satisfy $b_1\le R hm$ and $b_2\le R sm$.
For each supply wire, including those in the internal batch, \eqref{eq:local-energy} gives
\[
  \frac{c_e}{m q_e}\le
  \sqrt{\frac{\beta N R^2+B_j/m^2}{\theta_e q_e}} .
\]
The multiplicative factor on $R$ is polynomial in $j$, and the additive term is at most $2^{\poly(\log L)}$.
The bound on the maximum follows by iteration for $S=\poly(\log L)$ rounds.

\pstep{Mass at a box}
In a box $I\in\mathcal I_{i+1}$ the old active arguments placed there have total mass $O(C^i b|I|)$ by the placement estimate in the proof of Lemma~\ref{lem:masses}.
The same bound applies to the allocated $AB$ ports, because a bundle has both ends in prescribed boxes and the allocations respect its capacity.
Only aggregate mass at a box enters here.
Individual bits of a concatenated string need not correspond to particular fractional portions of that mass.
Any comparison with a site in the box has at least one demand port there.
Its total mass $Nm$ can be charged to such a port with factor at most $N/s=\poly(j)$, and each of the two batches has this same mass.
Multiplying these masses by the ratio bound gives~\eqref{eq:local-space}.
The workspace bound of Lemma~\ref{lem:local}, with $j=O(\log L)$, fits
the same estimate. This last observation applies during generation of the summand indices as well as during evaluation.
A local sum over strings uses their total length and counters.
Multiply local entries and add the terms modulo the prime, calling the earlier tables successively and keeping one return value at a time.
\end{proof}

\begin{lemma}[Inherited arguments]\label{lem:inherited}
Along every branch, every table at every level $d\le S$, including the
frozen arguments it has inherited, has incident width at most $H^{4/5}$,
and each of its entries can be computed with at most $H^{4/5}$ additional
work bits, for all sufficiently large $H$.
\end{lemma}

\begin{proof}
\pstep{Where earlier tables can be}
Fix $I\in\mathcal I_d$ and trace back all earlier tables contributing to its entry.
Project their locations to $F_d$.
In round $i<d$ a table can move by at most $B(q(i))$ steps in this quotient, since its destination belongs to the support of its draw or is its current box.
Each earlier location thus projects to the ball of radius $\sum_{i<d} B(q(i))$ about $I$ in $F_d$.
The closed neighborhoods of $F_d$ have size at most $\Delta$.
Each of the intervals at level $d$ contains at most $P_d$ original segments.
By nesting and disjointness, at any earlier level the sum of the sizes of the contributing intervals is therefore at most
\[
   P_d \Delta^{1+\sum_{i<d} B(q(i))}.
\]
\pstep{Charging the arguments}
Every frozen argument follows its table.
Charge it to~\eqref{eq:local-space} at the level and location of its creation, summing that estimate over the contributing intervals and levels.
If both ends come together, their common string can be summed locally.
By~\eqref{eq:budget} the resulting bound, including the new local arguments, is $H^{1/2+1/32+o(1)}$.
The initial segment tables fit this estimate too.
Along one path of recursive calls the additional factor $S+1$ does not affect the exponent.
Since $1/2+1/32<4/5$, both claims follow for all sufficiently large $H$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:compress}]
Run Algorithm~\ref{alg:round} for the rounds of the schedule
(Definition~\ref{def:schedule}), starting from the networks of
Lemma~\ref{lem:initial}, and output the final summands with all frozen
wires restored as ordinary wires. By Lemma~\ref{lem:invariant}\ref{inv:value}
the values add up to $C_H(x)$. Item~\ref{it:compress-size} follows from
Lemma~\ref{lem:masses}\ref{it:mass-count}, item~\ref{it:compress-width}
from Proposition~\ref{prop:width}, and item~\ref{it:compress-local} from
Lemma~\ref{lem:inherited}. The enumeration uses $o(H/L)$ bits by
Lemma~\ref{lem:descriptions}.
\end{proof}

\subsection{The second saving and bit recovery}\label{sec:backend}

We finish the proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:local}.
The second saving concerns arbitrary networks with small incident widths, so we can now discard the order used to construct the summands.

\begin{restated}{Theorem}{thm:main}
Let $M$ read at most one fresh bit per step and let $A$ be a set of its
states. Given $x$, $H\ge\max(1,|x|)$ and $0\le i\le H$, the bit
$\lfloor C_{M,A}(x,H)/2^i\rfloor\bmod2$ can be computed deterministically
with at most $c_{M,A}H/L$ work bits, where $c_{M,A}$ depends only on $M$
and $A$.
\end{restated}

\begin{lemma}[Enough primes]\label{lem:primes}
For all sufficiently large $H$ there are at least $H+1$ distinct odd
primes below $2H^2$, and they can be listed in order using $O(L)$ work bits.
\end{lemma}

\begin{proof}
Here $\pi(u)$ denotes the number of primes at most $u$. The elementary
estimates
\[
  \frac{4^m}{2m+1}\le\binom{2m}{m}\le (2m)^{\pi(2m)}
\]
with $m=H^2$ give $\pi(2H^2)\ge(2H^2\ln2-\ln(2H^2+1))/\ln(2H^2)$, which
exceeds $H+2$ for large $H$. The first inequality follows by taking the
largest binomial coefficient. For the second, each prime power
$p^k\le2m$ contributes at most one to the $p$-adic valuation in the
factorial formula, so each prime contributes a factor at most $2m$.
Trial division and repeated enumeration produce the primes using $O(L)$
bits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\pstep{One modulus}
We use Proposition~\ref{prop:grid} in Appendix~\ref{sec:second}.
Suppose a network has total width $W=O(H)$, at most $H^{1/2+o(1)}$ vertices and wires, and maximum incident width at most $H^{4/5}$.
Its contraction modulo an $O(L)$-bit prime takes
\[
  O\left(H^{9/10}+W/\sqrt L\right)
\]
work bits in addition to the descriptions and one call to an old table.
The grouping and choice of direction follow the grid method of~\cite{Ant,BD,Cruz}.
For the two diagonal wires we use the telescoping identity in Appendix~\ref{sec:telescope}, based on the shifted crossing of Lemma~\ref{lem:shift}.
In particular the contraction is valid for every prime.

Apply this bound to each summand of Proposition~\ref{prop:compress}.
The widths satisfy $W=O(H/\sqrt L)$, so the contraction costs $O(H/L)$ bits even after including the descriptions and the space to evaluate an entry.
Accumulate the entire sum modulo the prime, including all boundary records, external bits and term indices.
This gives the residue of $C_H(x)$.
Individual summands may be signed and need no integer size bound.

\pstep{Choice of primes}
Use the first $H+1$ distinct odd primes of Lemma~\ref{lem:primes}, each
of $O(L)$ bits. We can also exclude any fixed finite set of primes, as
needed for the fixed-parameter result below.

\pstep{Computing one output bit}
Write $Q=\prod_k p_k$, $Q_k=\prod_{k'\ne k}p_{k'}$ and $a_k=C_H(x)\bmod p_k$ with $0\le a_k<p_k$.
Then $Q>2^H$.
Find $1\le u_k<p_k$ with $u_k Q_k\equiv1\bmod p_k$ by scanning the primes modulo $p_k$ and testing candidates.
The integer
\[
   S_0=\sum_k a_k u_k Q_k
\]
satisfies $S_0\equiv C_H(x)\pmod Q$ and $S_0/Q<\sum_k p_k$.
Enumerate the integers in this polynomial range to find the largest $t$ with $tQ\le S_0$.
Since $0\le C_H(x)\le2^H$, the desired bit is the corresponding bit of $S_0-tQ$.

\pstep{Arithmetic in small space}
The integers in these expressions may have $O(HL)$ bits.
Evaluate balanced product and sum trees by regenerating subexpressions as needed.
To recover one bit of a product, scan binary columns from the least significant through the requested one.
For each column compute its sum of pairwise bit products plus the carry, calling the children successively for each pair.
The column sum and the carry use $O(L)$ bits since the number of contributing pairs is $O(HL)$.
Addition and subtraction use the same procedure with a single carry or borrow, and comparison scans the bits from the most significant end.
All trees have height $O(L)$.
The recursion needs only $\poly(L)$ bits in addition to one modular count at a time.
Conversion from Chinese remainder representation to binary is even
possible in logarithmic space~\cite{CDL}. The direct procedure above
suffices for our purpose.

\pstep{Total space}
For each prime the modular count uses $O(H/L)$ bits by the first step,
and the arithmetic adds $\poly(L)$ bits. Hence the bit is computed with
$O(H/L)$ work bits, with a constant depending only on $M$ and $A$. This
proves Theorem~\ref{thm:main} subject to the local comparison.
\end{proof}

\subsection{A consequence using only fixed comparisons}\label{sec:fixed}

The precise role of uniformity can be seen by stopping just short of the logarithmic saving.
For this variant the fixed-$j$ comparison from Section~\ref{sec:mass} and the direct contraction in Appendix~\ref{sec:second} suffice.
The variant is not used elsewhere. Unlike the rest of the proof, it depends on the spectral theory of~\cite{EG} through Section~\ref{sec:mass}, so we record it only as a remark with a sketch.

\begin{remark}\label{prop:fixed}
  Using only the fixed-parameter version of Lemma~\ref{lem:local} from Section~\ref{sec:mass}, for each fixed $0<\eps<1/2$ the bit problem of Theorem~\ref{thm:main} can be solved in space $O_\eps(H/L^{1-\eps})$.
\end{remark}
\begin{proof}[Sketch]
  \pstep{Stages}
  Use a single sufficiently large $j$ in every stage.
  Put $\bar\gamma=1+(p+d_*)/D$ and take $\nu_q=\lfloor\ln 2/\ln\bar\gamma\rfloor$ in each stage.
  Then $\bar\gamma^{\nu_q}\le2$.
  As $j$ grows, $(1-\beta)/(\bar\gamma-1)\to1$ and $\bar\gamma\to1$.
  Hence $\nu_q\ln\beta\to-\ln 2$, and we may fix $j$ with $\beta^{\nu_q}\le2^{-(1-2\eps)}$.
  All these choices, including the integer number of rounds, can be built into the machine.

  \pstep{Errors and widths}
  Keep the same caps and scale ratios, choosing $c_0$ to satisfy~\eqref{eq:budget} for these stage lengths.
  The matching and additive energy errors have the previous bounds.
  The products and the energy now satisfy
  \[
    \Gamma_i=O(2^{m_0-q}),\qquad
    \energy_i,\energy'=O(H 2^{(1-2\eps)(q-m_0)}).
  \]
  The moment argument is unchanged.
  Substitution into~\eqref{eq:frozen} bounds the frozen width per round of stage $q$ by
  \[
    O\left(H A_*^{-1/2+\eps}2^{-(1/4+\eps)q}\right).
  \]
  Thus the sum of all frozen widths and the final active width are both $O(H A_*^{-1/2+\eps})$.
  The description and local workspace estimates still apply.
  Proposition~\ref{prop:grid} saves the other factor of $\sqrt L$, and the bit recovery skips the finitely many primes excluded by the fixed rational maps.
\end{proof}


\section{Finite tests for prices}\label{sec:price}

The remaining task is to prove the uniform comparison of Lemma~\ref{lem:local}.
For each fixed $j$ a version over the rationals follows from the geometry of the asymptotic spectrum, as explained in Section~\ref{sec:local}.
In the simulation $j$ grows with the input.
We need bounds both on the sizes of the auxiliary tensors and on the space required to generate their entries.
A compactness argument for each fixed $j$ leaves both quantities uncontrolled.

Our starting point is the finite integer crossing in the proof of \cite[Theorem~4.1]{EG}.
Throughout the paper, \cite{EG} refers to the version of December~10, 2026, fixed by commit \texttt{7711c10} of its repository (see the references).
Of that work the main proof uses only this crossing identity, which we reproduce with its proof in Appendix~\ref{sec:crossing-app}.
Section~\ref{sec:mass}, Remark~\ref{prop:fixed} and Appendix~\ref{sec:sharp} also use its spectral theory, but the proof of Theorem~\ref{thm:main} does not depend on them.
We follow the geometric argument of \cite[Sections~3--4]{EG} with three quantitative steps.
\begin{enumerate}
  \item In this section we associate a cost, called a \emph{price}, with each site pair.
  A failure of a basic geometric inequality gives a rule that decreases cost in \emph{every} summand.
  Some of the rules act only on a vector of widths.
  \item In Section~\ref{sec:geometry} we specify a finite set of auxiliary sites.
  If no rule gives the required decrease, the prices on the original sites satisfy the squared-distance comparison~\eqref{eq:cat} up to a controlled error.
  \item In Section~\ref{sec:realization} we combine the rules for different prices into an integer tensor identity.
  We eliminate all the auxiliary sites, including the signed changes of widths, and account for the information needed to specify a summand.
\end{enumerate}

\subsection{Prices and replacements}\label{sec:prices-def}

For a finite set of sites let $e_{ab}$ denote the coordinate vector for a pair of distinct sites, taking $e_{aa}=0$.
For a nonnegative integer vector $x$ let $\net(x)$ be the product of the corresponding equality tensors.

\begin{definition}[Replacements and prices]\label{def:replacement}
An identity
\begin{equation}\label{eq:rewrite}
                \net(x)=\sum_\omega L_\omega \net(y_\omega)
\end{equation}
is an \emph{actual replacement} if each $L_\omega$ is a tensor product of
integer linear maps, one at each site. We refer to $x$ as the
\emph{demand} and to $y_\omega$ as the \emph{supply} in branch $\omega$.
A \emph{price} $d$ is a nonnegative vector on pairs of sites with
$\|d\|_\infty=1$; we write $d(a,a)=0$ and use the symmetric notation
$d(a,b)$. The \emph{cost} of $x$ is $x\cdot d$. A replacement
\emph{saves} $\zeta>0$ at $d$ if $(y_\omega-x)\cdot d\le-\zeta$ for every
branch $\omega$.
\end{definition}

We impose no metric axioms on prices.
A replacement may be applied to a subcollection of wires in a larger product.
A wire at a single site is free, since both ends can be prepared there.
If a demand wire on a single site is omitted under $e_{aa}=0$, project both its output indices to zero in the identity, which gives scalar one.
Extra supply bits can always be ignored by fixing their two ends to zero.
A wire can be implemented along a path of equal-width wires by contracting identities at the intermediate sites.
In particular a triangle inequality violated by more than $\zeta$ gives a one-bit path replacement with this saving.

\begin{definition}[Auxiliary sites and formal changes]\label{def:formal}
An \emph{auxiliary site} $v=[a,b]_u$ has two specified parents $a,b$ in
earlier layers and a rational $0\le u\le1$. We take the parents distinct,
using the original point if the parents are identical. The two vectors
\begin{equation}\label{eq:formal}
      e_{va}-u e_{ab},\qquad e_{vb}-(1-u)e_{ab}
\end{equation}
and their negatives are \emph{formal} single-branch changes. A formal
change saves $\zeta$ at $d$ if its cost is at most $-\zeta$, that is, if
a prescribed distance differs from the indicated fraction by at least
$\zeta$ in the appropriate direction.
\end{definition}

The notation for $v$ prescribes a test, with no a priori distances.
We will eliminate the signed formal changes algebraically in Section~\ref{sec:realization}.

\begin{definition}[Quantitative conventions]\label{def:conventions}
In Sections~\ref{sec:price}--\ref{sec:realization}, a width or space
cost is \emph{bounded} if it is at most $2^{j^{c}}$ for an absolute
constant $c$, after increasing the lower cutoff $j_\star$ on $j$ if
needed. A precision is \emph{admissible} if it lies in $(0,1]$ and is at
least $2^{-j^{c}}$ for an absolute constant $c$.
\end{definition}

We use dyadic precisions or rational ones with polynomial bit length.
A fixed number of polynomial losses in such a precision is allowed.
The number of sites and the bit lengths of their defining fractions will be polynomial in $j$.
The depth of parent relations will be constant.
All constants in these conventions are independent of $j,H$ and the price.

\subsection{Crossing at prescribed finite widths}

We need a decomposition of two equalities in which the intermediate dimensions on two different cuts can be traded against one another.
An intermediate width $w$ on a cut means a factorization as a product of two matrices with common index in $\bits^w$, the external indices on opposite sides of the cut indexing the rows and columns.
We may pad a smaller intermediate dimension with zeros.
If the two equalities are the diagonals of a rectangle, name their endpoints $i,j'$ and $\alpha,\beta'$ with $i,\alpha$ in its top row.
Then the first cut below separates the rows and the second separates the columns.

\begin{lemma}[Finite crossing]\label{lem:shift}
There is an absolute constant $C_\times$ with the following property.
Let $b,c$ be nonnegative integers and $-1\le z\le1$.
The tensor $\mathbf 1_{i=j'}\mathbf 1_{\alpha=\beta'}$, with $i,j'\in\bits^b$ and $\alpha,\beta'\in\bits^c$, is a sum of two integer tensors.
The first factors on $(i,\alpha)\mid(j',\beta')$ and the second on $(i,\beta')\mid(j',\alpha)$.
Their intermediate widths are at most
\[
  \sqrt{(1\pm z)(b^2+c^2)}+C_\times(1+b+c)^{3/4},
\]
respectively.
For rational $z$ the widths and the factors modulo an $l$-bit prime are computable in space polynomial in $1+b+c+l$ and the bit length of $z$.
\end{lemma}
The parameter $z$ shifts the cost between the two cuts. At $z=0$ both
widths are about $\sqrt{b^2+c^2}$, which is less than $b+c$ unless one
width vanishes; at $z=\pm1$ one cut is free and the other costs about
$\sqrt2$ times the Euclidean norm. Lemma~\ref{lem:joint} uses the shift to
make the two terms of a crossing differ in cost by a prescribed amount.

\begin{proof}
\pstep{The finite identity}
For a finite subset $I$ of the nonnegative integers write $E(I)=\sum_{i\in I}(i+1/2)$.
Let $D_*(R)$ count such subsets of energy at most $R$, with $D_*(R)=0$ when $R<0$.
For integers $R,S\ge1$ and $v\in\mathbb Z$, Proposition~\ref{prop:crossing}, taken from the proof of \cite[Theorem~4.1]{EG}, gives a finite factorization with external dimensions $D_*(R)-1$ and $D_*(S)$.
The two intermediate dimensions are at most
\[
  8(R+1)^4D_*(R+S+v),\qquad
  8(R+1)^4D_*(R+S-v).
\]
An intermediate dimension of zero denotes a zero summand, for which we may use width zero and a zero factor.

\pstep{From dimensions to bit widths}
To estimate $D_*$ it suffices to keep the first-order term with a power saving.
For $A=\int_0^\infty\ln(1+e^{-x})\,dx$ the product partition function $Z(\lambda)=\prod_{i\ge0}(1+e^{-\lambda(i+1/2)})$ satisfies
\[
 \ln Z=A/\lambda+O(1),\qquad
 \E_\lambda Y=A/\lambda^2+O(1/\lambda),\qquad
 \operatorname{Var}_\lambda Y=O(\lambda^{-3}),
\]
where $Y=E(I)$ for $I$ drawn with probabilities $e^{-\lambda E(I)}/Z(\lambda)$, and the estimates hold as $\lambda\downarrow0$.
The first two Riemann-sum errors follow by bounding them by the mesh times the total variation of $\ln(1+e^{-x})$ and $x/(1+e^x)$, respectively, before rescaling.
The latter integral is $A$ by parts.
The occupation variables are independent and their variances are bounded by the corresponding exponentials, giving the third estimate.
At $\lambda=\sqrt{A/R}$ use $D_*(R)\le e^{\lambda R}Z(\lambda)$.
At $\lambda=\sqrt{A/R}(1+R^{-1/8})$ the mean is $R-2R^{7/8}+O(R^{3/4})$.
Chebyshev's inequality gives probability $1-o(1)$ to $[R-3R^{7/8},R]$.
Each such state has probability at most $e^{-\lambda(R-3R^{7/8})}/Z$.
Thus
\[
          \log D_*(R)=c_*\sqrt R+O(R^{3/8}),\qquad
          c_*=2\sqrt A/\ln 2.
\]
Choose the least integers $R,S\ge1$ giving dimensions at least $2^b,2^c$.
Applying the estimate at $R$ and $R-1$ gives $c_*\sqrt R=b+O((1+b)^{3/4})$, with the analogous formula for $S,c$.
Use $v=\lfloor z(R+S)\rfloor$, restrict the output indices to the requested sizes, and pad inner dimensions to powers of two.
Rounding $v$ changes each square root by at most a constant, even at $z=\pm1$.
The triangle inequality for the Euclidean norm applied to $(c_*\sqrt R,c_*\sqrt S)$ gives the asserted width estimates.
The polynomial prefactors contribute only $O(\log(2+b+c))$ bits.

\pstep{Access to entries}
We have $R+S=O((1+b+c)^2)$.
One may count the states by subset enumeration.
Proposition~\ref{prop:crossing} computes every factor entry modulo the prime in space polynomial in $R+S+|v|+l$; Section~\ref{sec:crossing-space} gives the procedure.
In particular the inverse of the coefficient matrix is obtained from minors of Pascal matrices, so no division in the residue field is needed.
\end{proof}

\subsection{Joint convexity as a replacement}\label{sec:joint}

For $0\le u\le1$, call $v$ an $\eta$-approximate $u$-point on $a_0a_1$ if
\[
 \left|d(a_0,v)-u d(a_0,a_1)\right|\le\eta,\qquad
 \left|d(a_1,v)-(1-u)d(a_0,a_1)\right|\le\eta.
\]
We would like to pay for a wire on $vw$ by averaging the prices of two wires, one on each of the endpoint pairs $a_0c_0$ and $a_1c_1$.
The crossing identity will do this after adding some auxiliary wires to the demand.
For the geometric argument it matters that the test uses only the displayed distance bounds.
The points under test may have been introduced with entirely different parents.

\begin{lemma}[Joint convexity]\label{lem:joint}
There is an absolute constant $C_J$ with the following property.
Let $d$ be a price and assume all triangle inequalities hold with
additive error $\eta\le1$.
Let $v,w$ be $\eta$-approximate $u$-points on $a_0a_1,c_0c_1$ respectively.
For $0<\xi<1/8$ either
\begin{equation}\label{eq:joint}
 d(v,w)\le (1-u)d(a_0,c_0)+u d(a_1,c_1)
       +C_J\big(\xi\log(1/\xi)+\eta/\xi\big)
\end{equation}
or there is an actual replacement saving at least $\xi$.
Its widths are polynomial in $1/\xi$ and its branch descriptions use $O(\log(1/\xi))$ bits.
Coincidences among sites are allowed.
\end{lemma}
We adapt \cite[Lemma~3.2 and Proposition~3.3]{EG} to finite widths.
The idea is to build a binary tree of crossings. At each node the two
terms of a crossing are made to differ by a prescribed amount in cost.
We use this freedom to drive a $2\times2$ table of costs towards one that
is nearly a sum of a row function and a column function, and then
interpolate the two marks separately. The tree has
$O(\log(1/\xi))$ levels, which is the source of the logarithm
in~\eqref{eq:joint}.

\begin{proof}
\pstep{Controlling the widths}
Use a marked index of $n$ bits and a new auxiliary equality of width $b=\lceil n/\xi\rceil$.
For any $-1\le z_0\le1$ the two crossing widths can be taken at most
\begin{equation}\label{eq:bias}
                 b\pm n z_0+O(n\xi).
\end{equation}
Indeed, choose the shift parameter in Lemma~\ref{lem:shift} within $O(\xi^2)$ of $2nbz_0/(b^2+n^2)$.
Expand the square roots using $b\ge n/\xi$, and take $n=\lceil\xi^{-10}\rceil$ so the finite error is $O(n\xi)$.
The auxiliary equality remains part of the demand.

\pstep{Cost tables}
Start with an equality of width $n$ with two marked ends.
A node represents an integer tensor with these two marked indices and the additional open ends of all auxiliary equalities introduced so far.
For each of the four placements of the marks at $a_i,c_k$, keep an implementation by local maps from wires.
Its cost is the price of its supply wires minus the price of the auxiliary equalities already introduced, divided by $n$.
The initial table of upper bounds is $T_{ik}=d(a_i,c_k)$.
Implementations for different placements may differ.

To split the first mark of a tensor $F$, multiply by one auxiliary equality on $a_0a_1$.
Write $P_+,P_-$ for the two terms of Lemma~\ref{lem:shift}, with $i,j'$ of width $n$, $\alpha,\beta'$ of width $b$.
The split is the integer identity
\[
 F(j',\ldots)\mathbf1_{\alpha=\beta'}
    =\sum_{\sigma\in\{+,-\}}\sum_i F(i,\ldots)P_\sigma(i,j',\alpha,\beta').
\]
Here $i$ is the old mark, $j'$ is the new one, and the auxiliary ends $\alpha,\beta'$ are at $a_1,a_0$, respectively.
Fix the shift once at the node, common to the two terms and all four placements.
The child tensors are then fixed independently of their eventual implementations.

Put $d_0=d(a_0,a_1)$ and $c=z_0 d_0$.
The \emph{ideal table} $\widehat T$ of a node is the initial table at the root, and at a child it is obtained from the parent's by the updates
\begin{equation}\label{eq:ideal-update}
 (\min(\widehat T_0,\widehat T_1+c),\widehat T_1)\ \text{in the plus child},\qquad
 (\widehat T_0,\min(\widehat T_1,\widehat T_0-c))\ \text{in the minus child},
\end{equation}
where $\widehat T_0,\widehat T_1$ are the two rows and all minima are entrywise.
Let $C_0$ be the constant in~\eqref{eq:bias}, so that the two crossing widths are at most $b\pm nz_0+C_0n\xi$.

\begin{claim}\label{cl:ideal}
At a node reached by $k$ splits, for each placement $(i,k')$ of the two
marks there is an implementation of the node tensor whose normalized cost
is at most $\widehat T_{ik'}+kC_0\xi$.
\end{claim}

We prove the claim by induction on $k$. At the root it holds with the single wire on $a_ic_{k'}$.
Suppose it holds at a node, with implementations $\Phi_{ik'}$, and consider a child $\sigma$ with the second mark at $c_{k'}$.
There are three ways to implement it.
\begin{enumerate}[label=(\roman*)]
  \item \emph{Same endpoint.} For the new mark at $a_{i}$ use $\Phi_{ik'}$, which has the old mark at $a_{i}$, and place both factors of $P_\sigma$ at $a_{i}$.
  Of the auxiliary ends, $\alpha$ belongs at $a_1$ and $\beta'$ at $a_0$; carry the one that is not at $a_{i}$ there by a wire of $b$ bits on $a_0a_1$.
  This adds $bd_0/n$ to the normalized cost, and the new auxiliary equality in the demand subtracts the same amount.
  \item \emph{Plus child, new mark at $a_0$.} Use $\Phi_{1k'}$.
  The factor of $P_+$ on $(i,\alpha)$ has both arguments at $a_1$ and the factor on $(j',\beta')$ has both at $a_0$.
  Joining them by the plus wire on $a_0a_1$ costs at most $(b+nz_0+C_0n\xi)d_0/n$, so the net change is at most $c+C_0\xi$ since $d_0\le1$.
  \item \emph{Minus child, new mark at $a_1$.} Use $\Phi_{0k'}$.
  The factor of $P_-$ on $(i,\beta')$ has both arguments at $a_0$ and the factor on $(j',\alpha)$ has both at $a_1$.
  The minus wire gives a net change of at most $-c+C_0\xi$.
\end{enumerate}
Taking the cheaper option for each placement gives exactly the updates~\eqref{eq:ideal-update}, with one more additive $C_0\xi$.
This proves Claim~\ref{cl:ideal}.
The child tensor itself is fixed by the split identity, so the choice of implementation affects only the cost, not the value of the sum.

\pstep{Reducing the mixed difference}
Write $D_k=\widehat T_{0k}-\widehat T_{1k}$ for the row differences in the ideal table.
Initially they lie in $[-d_0-\eta,d_0+\eta]$.
Choose $c$ at the midpoint of their range, clipped to $[-d_0,d_0]$.
For $d_0>0$ use $z_0=c/d_0$, and for $d_0=0$ use $z_0=0$.
The children replace $D_k$ by $\min(D_k,c)$ and $\max(D_k,c)$, respectively.
In either case the new range stays inside $[-d_0-\eta,d_0+\eta]$ and has length at most half the old length plus $\eta$.
The bound $|\widehat T_{i0}-\widehat T_{i1}|\le d(c_0,c_1)+\eta$ is preserved as well, since the minimum is $1$-Lipschitz in the supremum norm.
After $k_*=\lceil\log(4/\xi)\rceil$ splits, every leaf table therefore satisfies
\[
   |\widehat T_{00}-\widehat T_{10}-\widehat T_{01}+\widehat T_{11}|=O(\xi+\eta).
\]
Its entries are bounded above by the corresponding initial entries.
By Claim~\ref{cl:ideal}, each leaf has, for every placement, an implementation of normalized cost at most the corresponding ideal entry plus $k_*C_0\xi$.
Below we write $T$ for the ideal leaf table.
The number and sites of auxiliary equalities are independent of the branch.

\pstep{Moving the marks to the interior}
For costs $P_0,P_1$ at the two endpoints use one more split, but leave the new mark at the approximate $u$-point.
In the plus child put the old mark at $a_1$.
Use the plus width on $a_1v$ and transmit the auxiliary end $\beta'$ from $v$ to $a_0$ in $b$ bits.
In the minus child exchange the endpoints and auxiliary ends.
For instance, in the plus child the bound after subtracting the auxiliary price is
\[
 P_1+\frac bn\big(d(a_0,v)+d(v,a_1)-d_0\big)+z_0 d(v,a_1)+O(\xi).
\]
Using $b/n=O(1/\xi)$ and the two approximate distances, the bounds in the two children are therefore
\[
             P_1+(1-u)c,\qquad P_0-u c
\]
up to $O(\xi+\eta/\xi)$.
Taking $c$ equal to $P_0-P_1$ clipped to the allowed interval makes both bounds at most $(1-u)P_0+uP_1+O(\xi+\eta/\xi)$ whenever $|P_0-P_1|\le d_0+\eta$.

\pstep{Assembling the tree}
Apply this last construction to both marks of a leaf.
For the outer split moving the second mark to $w$, choose its slope from the two column costs $E_k=(1-u)T_{0k}+uT_{1k}$.
For each such branch the old second mark is at a known endpoint.
For that column use the corresponding inner split moving the first mark to $v$.
Its shift may depend on the outer branch because both inner terms together restore the same identity within each outer branch.
The slopes use the ideal table.
Only the crossing terms are summed.
The choices of implementation for a given placement do not introduce any further multiplicity.
By substitution the demand of the whole tree is
\[
     n e_{vw}+(k_*+1)b e_{a_0a_1}+b e_{c_0c_1}.
\]
The ideal value for each branch $(i,k)$ before clipping is
\[
 T_{ik}+(i-u)(T_{0k}-T_{1k})+(k-u)(E_0-E_1)=(1-u)E_0+uE_1.
\]
Subtracting the weighted diagonal mean $(1-u)T_{00}+uT_{11}$ gives $-u(1-u)(T_{00}-T_{10}-T_{01}+T_{11})$.
The diagonal mean can only have decreased from its initial value.
Adding the implementation and interpolation errors gives the right side of~\eqref{eq:joint} as an upper bound on each normalized cost.
\pstep{Conclusion}
If~\eqref{eq:joint} fails for a sufficiently large absolute constant $C_J$, every branch saves at least $n\xi$.
Coincident sites require only local contractions.
A branch uses $k_*+2$ binary choices, and the sum of the widths on it is $O((k_*+2)b+n)$.
\end{proof}

We record the consequences of Lemma~\ref{lem:joint} that
Section~\ref{sec:geometry} uses.

\begin{corollary}[Uniqueness and normalization]\label{cor:joint}
Assume all triangle inequalities and the distance prescriptions of the
points under test hold with additive error $\eta\le1$, and that no
replacement of Lemma~\ref{lem:joint} with $\xi$ of order $\sqrt\eta$
saves $\xi$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item\label{it:joint-conv} Joint convexity~\eqref{eq:joint} holds with
  error $O(\sqrt\eta\log(1/\eta))$, and in particular with error
  $O(\eta^{1/3})$.
  \item\label{it:joint-unique} \emph{Uniqueness.} Two $\eta$-approximate
  $u$-points $v,v'$ on the same pair satisfy $d(v,v')=O(\eta^{1/3})$.
  \item\label{it:joint-scale} \emph{Normalization.} All assertions of
  Lemma~\ref{lem:joint} and of the two preceding items remain valid after
  dividing the prices on the sites in the test by any common upper bound
  $R>0$ on their pair distances, provided the required saving in the
  original units is replaced by $R\xi$.
\end{enumerate}
\end{corollary}

\begin{proof}
For the first item take $\xi$ of order $\sqrt\eta$ in~\eqref{eq:joint}.
For the second apply the first with both parent pairs equal,
$c_0=a_0$ and $c_1=a_1$, and with $w=v'$; the right side is then
$(1-u)d(a_0,a_0)+u\,d(a_1,a_1)+O(\eta^{1/3})=O(\eta^{1/3})$. For the third, the proof of Lemma~\ref{lem:joint}
uses only that the prices of the sites in the test lie in $[0,1]$, and
rescaling multiplies every saving by $R$.
\end{proof}

The normalization will be important for very small triangles.


\section{A finite curvature argument}\label{sec:geometry}

Joint convexity controls distances under simultaneous interpolation.
To obtain~\eqref{eq:cat}, we also need to control their squares, including the correction term $\alpha(1-\alpha)d(x,y)^2$.
We derive this inequality for a single prescribed triangle.
All auxiliary sites in its proof must be fixed before the price is known, even though the scale at which the argument succeeds will depend on the price.

\begin{lemma}[Finite squared-distance test]\label{lem:finite}
Let $j\ge j_\star$, let $0<\alpha<1$ be rational of bit length polynomial in $j$, and let $\varepsilon\ge j^{-c}$ be a target error, for a constant $c$.
Given sites $x,y,z$ and $m=[x,y]_\alpha$, one can specify polynomially many additional sites of constant parent depth, with defining fractions of polynomial bit length, and an admissible $\zeta$ such that for every price either
\begin{equation}\label{eq:finitecurv}
 (1-\alpha)d(x,z)^2+\alpha d(y,z)^2
 \ \ge\ d(m,z)^2+\alpha(1-\alpha)d(x,y)^2-\varepsilon,
\end{equation}
or there is a saving of $\zeta$ by a formal change, a path replacement, a replacement of Lemma~\ref{lem:joint}, or one crossing with paths to its two factor sites.
The widths are bounded and a branch is described by $\poly(j)$ bits.
The tests may be chosen independently of the price.
\end{lemma}

The lemma is a finite version of the CAT$(0)$ inequality used in
Section~\ref{sec:mass}. The difficulty is that a price need not come from
a metric space, and that every test must be fixed before the price is
known. We prove Lemma~\ref{lem:finite} in three steps.
We first look near $m$ along the three segments to $x,y,z$.
At some common scale the two sectors bounded by the segments to $x,z$ and to $y,z$ each admit coordinates in which interpolation is nearly affine.
In each sector this forces distances to be approximately translation invariant.
We then use a crossing to show that the resulting function of a displacement satisfies the parallelogram law to high enough accuracy.
Finally we compare the two sectors along their common segment to $z$.

We work with a small dyadic inverse polynomial $\delta$ and obtain error $O(\sqrt\delta)$.
All exponents of $\delta$ below are powers of two. They are far from
optimal, and are chosen only so that each step leaves a comfortable margin
for the next.
Taking $\delta\asymp\varepsilon^4$ suffices for all sufficiently large $j$.
Whenever an interpolation $[a,b]_u$ is requested, introduce a label with these parents or reuse the endpoint for $u=0,1$.
A variable point in the argument always ranges over a finite list of rational coordinates.
We describe how to generate the list at the end of the proof.
Throughout, assume that none of the indicated rules achieves the required saving.

\subsection{Two sectors at a common scale}\label{sec:sectors}

Write $\omega=\delta^{2048}$.
Consider the three families
\[
       a_s=[m,x]_s,\qquad a'_s=[m,y]_s,\qquad b_s=[m,z]_s.
\]
Here $a_0=a'_0=b_0=m$.
Figure~\ref{fig:sectors} shows the common ray and the interpolation used to form the charts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round,
   pt/.style={circle,fill=navy,inner sep=1.45pt}]
\begin{scope}
  \coordinate (x) at (0,0);
  \coordinate (m) at (2.45,0);
  \coordinate (y) at (5.78,0);
  \coordinate (z) at (3.0,2.42);
  \coordinate (a) at (1.0535,0);
  \coordinate (ap) at (4.3481,0);
  \coordinate (b) at (2.7635,1.3794);
  \fill[teal!10] (m)--(a)--(b)--cycle;
  \fill[ochre!10] (m)--(ap)--(b)--cycle;
  \draw[slate!72] (x)--(z)--(y)--(x) (m)--(z);
  \draw[thick,teal] (m)--(a)--(b);
  \draw[thick,ochre] (m)--(ap)--(b);
  \draw[navy,thick] (m)--(b);
  \foreach \k/\lab in {x/x,a/a_r,m/m,ap/{a'_r},y/y}
       \node[pt,label=below:{$\lab$}] at (\k) {};
  \node[pt,label=above:{$z$}] at (z) {};
  \node[pt,label=left:{$b_r$}] at (b) {};
  \node[navy] at (2.89,-.94) {(a) A common scale on the three rays};
\end{scope}
\begin{scope}[xshift=8.28cm]
  \coordinate (m) at (0,0);
  \coordinate (x) at (4.32,0);
  \coordinate (b) at (0,2.42);
  \coordinate (s) at (2.808,0);
  \coordinate (t) at (0,1.573);
  \coordinate (p) at (1.5552,.7018);
  \fill[teal!8] (m)--(x)--(b)--cycle;
  \draw[slate] (m)--(x)--(b)--cycle;
  \draw[teal,thick] (s)--(t);
  \draw[slate,densely dashed] (1.5552,0)--(p)--(0,.7018);
  \node[pt,label=below:{$m$}] at (m) {};
  \node[pt,label=below:{$a_r$}] at (x) {};
  \node[pt,label=above:{$b_r$}] at (b) {};
  \node[pt,label=below:{$a_{r\lambda}$}] at (s) {};
  \node[pt,label=left:{$b_{r\lambda}$}] at (t) {};
  \draw[slate,thin] (p)--(2.80,1.43);
  \node[anchor=west,inner sep=1pt] at (2.80,1.43) {$H(u,v)$};
  \node[pt] at (p) {};
  \node[below] at (1.5552,0) {$u$};
  \node[left] at (0,.7018) {$v$};
  \node[navy] at (2.16,-.94) {(b) The first coordinate triangle};
\end{scope}
\end{tikzpicture}
\caption{The two sectors in the proof of Lemma~\ref{lem:finite}.
In (b) put $\lambda=u+v>0$. The label $H(u,v)$ is defined by
interpolating from $a_{r\lambda}$ to $b_{r\lambda}$ at fraction
$v/\lambda$. The second chart uses $a'$ in place of $a$.
The drawings specify interpolation parameters only. No Euclidean
realization of the prices is assumed.}
\label{fig:sectors}
\end{figure}

We select a single scale for both pairs of families $(a,b)$ and $(a',b)$.
Put $b_0^*=\log(1/\omega)$, $J_*=16/\omega$, and $r_{\min}=2^{-b_0^* J_*}=\omega^{J_*}$. Since $\delta$ is dyadic, $b_0^*$ and $J_*$ are integers.
The error in all triangle and parent tests may be assumed at most $\nu=(\omega r_{\min})^{100}$ by taking the saving threshold small enough.

\begin{claim}[Distances along a ray]\label{cl:ray}
For all requested $0\le s\le t\le1$,
\[
 d(a_s,a_t)=(t-s)d(m,x)+O(\nu^{1/3}),
\]
and the same holds on the other two rays.
\end{claim}

\begin{proof}
For $0\le s<t\le1$ take $v=(t-s)/(1-s)$ and introduce $q=[a_s,x]_v$.
The parent tests give
\[
   d(q,x)=(1-v)d(a_s,x)+O(\nu)=(1-t)d(m,x)+O(\nu).
\]
The triangle through $a_s$ gives $d(m,q)\le s d(m,x)+v(1-s)d(m,x)+O(\nu)=t d(m,x)+O(\nu)$.
The triangle through $q$ from $m$ to $x$ gives the reverse bound with the same error.
Thus $q$ and $a_t$ are both $O(\nu)$-approximate $t$-points on $mx$.
Uniqueness from Corollary~\ref{cor:joint}\ref{it:joint-unique} gives $d(q,a_t)=O(\nu^{1/3})$ and hence
\[
 d(a_s,a_t)=v d(a_s,x)+O(\nu^{1/3})=(t-s)d(m,x)+O(\nu^{1/3}).
\]
The formula is immediate for $s=t$, and the argument applies equally to
the other two rays.
\end{proof}

In particular each intermediate ray point is an $O(\nu^{1/3})$-approximate interpolation of any two bracketing points with the corresponding affine parameter.
Joint convexity involving these points has error $O(\nu^{1/9})$.
Every such estimate follows directly from the ray endpoints, so the exponent does not deteriorate as the list grows.

\paragraph{Selecting the scale.}
We next choose one scale at which both pairs of rays are nearly flat.
Define
\[
     f(s)=d(a_s,b_s)/s,\qquad f'(s)=d(a'_s,b_s)/s
      \qquad(r_{\min}\le s\le1),
\]
where the prime distinguishes the second pair of rays.
For $r_{\min}\le s\le t\le1$, compare the two interpolations from $m$ to $a_t,b_t$ at fraction $s/t$.
We obtain
\[
 f(s)\le f(t)+O(\nu^{1/9}/r_{\min}),
 \qquad f'(s)\le f'(t)+O(\nu^{1/9}/r_{\min}).
\]
Consider the scales $r_k=2^{-k b_0^*}$ for $0\le k\le J_*$.
The sum of the two functions is between zero and $4+o(1)$ by the paths through $m$.
\begin{claim}[A common scale]\label{cl:scale}
There is a candidate scale $r=r_k$, $0\le k<J_*$, such that with $c=f(r)$
and $c'=f'(r)$, for every requested $0\le u\le1$,
\begin{equation}\label{eq:flat}
 d(a_{ru},b_{ru})/r=c u+O(\omega),\qquad
 c\le d(x,z)+O(\omega),
\end{equation}
and the same bounds hold for $(a',b)$ with $c'$ in place of $c$.
\end{claim}

\begin{proof}
By telescoping, there is a $k<J_*$ for which the sum drops by at most $(4+o(1))/J_*\le\omega/2$ from $r_k$ to $r_{k+1}$.
Neither individual drop is below $-O(\nu^{1/9}/r_{\min})$, so both are $O(\omega)$ in absolute value.
Put $r=r_k$.
For $u\ge2^{-b_0^*}$ use near-monotonicity between $ru$ and the two
bracketing candidate scales, and for smaller $u$ the triangle inequality
through $m$. The bound on $c$ is near-monotonicity with $t=1$, since $a_1=x$ and
$b_1=z$.
\end{proof}

\paragraph{Affine coordinates in one sector.}
Use either pair, writing it as $(a,b)$.
In the coordinate triangle $\mathcal T=\{(u,v): u,v\ge0,\ u+v\le1\}$ define the sites
\[
       H(u,v)=[a_{r(u+v)},b_{r(u+v)}]_{v/(u+v)},\qquad H(0,0)=m .
\]
The notation $H(P)$ for a site is local to this section.
All distances in the chart are divided by $r$.
Write $d_H(P,Q)=d(H(P),H(Q))/r$.
\begin{claim}[Affine charts]\label{cl:affine}
For requested $P,Q\in\mathcal T$, $0\le s\le1$ and $W=(1-s)P+sQ$,
\begin{equation}\label{eq:affine}
     d\big(H(W),[H(P),H(Q)]_s\big)/r=O(\omega^{1/3}).
\end{equation}
\end{claim}

\begin{proof}
Set $w=[H(P),H(Q)]_s$ and, for $P=(u_P,v_P)$, put $A_P=a_{r(u_P+v_P)}$ and $B_P=b_{r(u_P+v_P)}$.
The site $A_W$ is an approximate $s$-point on $A_PA_Q$, with the analogous assertion on the other ray.
By the parent test at $H(P)$ and~\eqref{eq:flat} we have $d(H(P),A_P)/r=cv_P+O(\omega)$, also when $P=(0,0)$.
Joint convexity gives
\begin{align*}
 d(w,A_W)/r
 &\le (1-s)d(H(P),A_P)/r+s d(H(Q),A_Q)/r+O(\nu^{1/9}/r)\\
 &\le c v_W+O(\omega),\\
 d(w,B_W)/r &\le c u_W+O(\omega).
\end{align*}
Since $d(A_W,B_W)/r=c(u_W+v_W)+O(\omega)$, the triangle through $w$ gives matching lower bounds for both distances.
When $W\ne(0,0)$ these are the prescribed distances for $H(W)$ up to $O(\omega)$ in chart units.
The factor $v_W/(u_W+v_W)$ lies in $[0,1]$, so a small denominator causes no additional loss.

For uniqueness, normalize the prices in this test by a fixed multiple of $r$.
This is valid because the rays stay within $r+O(\nu)$ of $m$, and every site in this test is obtained from them by at most two interpolations.
In these units the distance prescriptions and triangle inequalities hold with error $O(\omega)$.
Local uniqueness, Corollary~\ref{cor:joint}\ref{it:joint-unique}
and~\ref{it:joint-scale}, proves~\eqref{eq:affine}, even for vanishing endpoint distance.
At the origin the upper bound on $d(w,A_W)/r$ suffices.
\end{proof}

It follows that affine interpolation in the chart has the prescribed constant speed from either endpoint and obeys joint convexity up to a common additive error $\kappa_0=O(\omega^{1/3})$ in chart units.
For joint convexity, apply Lemma~\ref{lem:joint} to the actual interpolation labels and then use~\eqref{eq:affine} to move the two results into the chart.
This order avoids a further loss of precision.

\subsection{Translation and the parallelogram law}\label{sec:rigidity}

\paragraph{Comparison with a fixed base point.}
To measure all displacements at the same point, fix $o=(1/4,1/4)$ and $t_0=1/128$.
In this subsection and the next write
\[
 N(v)=d_H(o,o+t_0 v)/t_0\qquad\text{for }\|v\|_\infty\le 8.
\]
All these points lie inside $\mathcal T$, and all values are $O(1)$.

\begin{claim}[Translation]\label{cl:translation}
For requested $P,Q\in\mathcal T$ and $W=Q-P$,
\begin{equation}\label{eq:translation}
                  d_H(P,Q)=N(W)+O(\delta^{256}).
\end{equation}
\end{claim}

\begin{proof}
For one direction, interpolate from $(o-t_0P)/(1-t_0)\in\mathcal T$ towards $P,Q$ at fraction $t_0$.
The resulting points are $o$ and $o+t_0 W$.
Joint convexity gives $t_0 N(W)\le t_0d_H(P,Q)+O(\kappa_0)$.
For the other take $\lambda=\delta^{256}$, $P'=(1-\lambda)P+\lambda o$, and the analogous $Q'$.
The point $P''=(1-\lambda)P+\lambda(o+t_0 W)$ is at affine fraction $\lambda t_0/(1-\lambda)$ on $P'Q'$.
Thus
\[
 \frac{\lambda t_0}{1-\lambda}d_H(P',Q')
       \le d_H(P',P'')+O(\kappa_0)
       \le\lambda t_0 N(W)+O(\kappa_0).
\]
The endpoints moved by $O(\lambda+\kappa_0)$, so
\[
 d_H(P,Q)\le N(W)+O\big(\lambda+\kappa_0/(\lambda t_0)\big).
\]
This proves~\eqref{eq:translation} since $\kappa_0=O(\omega^{1/3})=O(\delta^{512})$.
\end{proof}

Constant speed on the segment from $o$ to $o+t_0v$ gives $N(sv)=sN(v)+O(\kappa_0/t_0)$ for $0\le s\le1$.
Using symmetry, apply~\eqref{eq:translation} with $P=o+t_0w$, $Q=o+t_0v$ and use this homogeneity to obtain
\[
 d_H(o+t_0 v,o+t_0 w)=t_0 N(v-w)+O(\delta^{256})
\]
whenever $v,w,v-w$ are in the stated domain.
Exchanging the points gives approximate evenness.
The triangle through $o$ gives $N(v-w)\le N(v)+N(w)+O(\delta^{256})$.

\begin{claim}[Parallelogram law]\label{cl:parallelogram}
For requested pairs $\|v\|_\infty,\|w\|_\infty\le 2$,
\begin{equation}\label{eq:parallelogram}
 N(v+w)^2+N(v-w)^2=2N(v)^2+2N(w)^2+O(\delta).
\end{equation}
\end{claim}

The proof is by contradiction. If the left side were too large somewhere,
we choose a pair where the ratio of the two sides is maximal on a finite
grid, and exhibit a crossing that saves at this pair in both of its
terms. This is the only place where Lemma~\ref{lem:shift} enters
Section~\ref{sec:geometry} directly.

\begin{proof}
\pstep{A finite maximization}
We prove the upper bound on the larger domain $\|v\|_\infty,\|w\|_\infty\le4$ so that it can also be applied to the sum and difference of the original vectors.
If $\min(N(v),N(w))\le\delta$, the triangle inequality and boundedness of $N$ give it immediately.
Otherwise let $h_0=\delta/8$ and take the finite grid of pairs
\[
       ((1-h_0)^i v,w),\quad(v,(1-h_0)^i w)
       \qquad (0\le i\le I),
\]
ending at the first $I$ with $(1-h_0)^I\le\delta^4$.
At a grid pair $(x_1,y_1)$ write
\begin{align*}
 &X=N(x_1),\qquad Y=N(y_1),\qquad b=N(x_1+y_1),\qquad c=N(x_1-y_1),\\
 &S_*=b^2+c^2,\qquad \kappa=\frac{S_*}{2(X^2+Y^2)} .
\end{align*}
Here $X,Y\ge\delta^5/3$ by approximate homogeneity.
Choose a pair maximizing $\kappa$.
We have $\kappa=O(1)$ by the triangle inequality.
At either last pair $\kappa\le1+O(\delta^3)$ by comparing the smaller argument of size $O(\delta^4)$ to the other of size at least $\delta$.

Suppose the maximum satisfies $\kappa>1+\delta$.
As it is attained away from the two last pairs, we may shrink either argument by $1-h_0$.
For example at $((1-h_0)^iv,w)$ with $0<i<I$, shrinking the first argument advances one grid step, while shrinking the second gives $1-h_0$ times the preceding pair.
At $i=0$ both shrinkages lie on the grid.
Thus maximality and homogeneity give
\[
 N((1-h_0)x_1+y_1)^2+N((1-h_0)x_1-y_1)^2
 \le 2\kappa\big((1-h_0)^2X^2+Y^2\big)+O(\delta^{256}).
\]
The corresponding bound holds when shrinking $y_1$.
For the first shrinkage the right side equals $S_*-2\kappa(2h_0-h_0^2)X^2+O(\delta^{256})$.
Multiplying its square root by $\sqrt{S_*}$ and using Cauchy--Schwarz and $\sqrt{1-u}\le1-u/2$ gives
\begin{align}
 &bN((1-h_0)x_1+y_1)+cN((1-h_0)x_1-y_1)\notag\\
 &\hspace{26mm}\le S_*-\kappa(2h_0-h_0^2)X^2+O(\delta^{128}).
 \label{eq:loss}
\end{align}

\pstep{A crossing that saves in both terms}
The loss in~\eqref{eq:loss} will pay for an intermediate wire in the plus term of a crossing, and the loss from shrinking $y_1$ will pay for the wire in the minus term.
Place the four ports of Lemma~\ref{lem:shift} at the following chart labels, listing the positive sign first in each pair,
\[
   (i,j')\ \text{at } o\pm t_0(x_1+y_1),
   \qquad
   (\alpha,\beta')\ \text{at } o\pm t_0(x_1-y_1).
\]
Here $\alpha$ in the port list is a wire index.
Choose the two widths $\lfloor nb\rfloor,\lfloor nc\rfloor$ with $n=\delta^{-256}$.
Let $z_*=(X^2-Y^2)/(X^2+Y^2)$ and use the nearest shift parameter on a rational mesh of size at most $\delta^{128}$ in $[-1,1]$.
The identities
\[
 (1+z_*)S_*=4\kappa X^2,\qquad (1-z_*)S_*=4\kappa Y^2
\]
show that the intermediate widths, divided by $n$, are at most $2\sqrt\kappa X+O(\delta^{64})$ and $2\sqrt\kappa Y+O(\delta^{64})$.
Indeed, the finite-width error divided by $n$ is $O(n^{-1/4})$, and the square root of the mesh size bounds the loss from rounding, up to a constant.

For the plus term place the factors at $o\pm t_0h_0x_1$.
Connect each demand port to the factor of the same sign by a wire of its own width.
For the minus term place the factors at $o\pm t_0h_0y_1$.
Connect $i,\beta'$ to the positive site and $j',\alpha$ to the negative one.
These assignments use precisely the cuts of the crossing identity.

For a pair $o\pm t_0 z$ with $\|z\|_\infty\le8$, use
\[
 d_H(o-t_0 z,o+t_0 z)=N(2t_0 z)+O(\delta^{256})
                       =2t_0N(z)+O(\delta^{256}).
\]
This stays within the domain of $N$ even if $2z$ would lie outside.
Measure costs in units of $2nr t_0$.
The demand costs $S_*+O(\delta^{128})$ in these units.
In the plus term the two pairs of port wires have displacements, up to sign and the factor $t_0$, equal to $(1-h_0)x_1+y_1$ and $(1-h_0)x_1-y_1$.
Thus their total cost is at most the right side of~\eqref{eq:loss} up to $O(\delta^{64})$.
The central wire costs at most $2h_0\sqrt\kappa X^2+O(\delta^{64})$.
The minus term gives the corresponding estimates with $Y$ in place of $X$.
The saving in each term is at least
\[
 h_0\big((2-h_0)\kappa-2\sqrt\kappa\big)\min(X^2,Y^2)-O(\delta^{64}).
\]
Since $\kappa>1+\delta$ and $h_0=\delta/8$, the expression in parentheses is at least $\delta/2$; indeed it is increasing in $\kappa\ge1$, and at $\kappa=1+\delta$ it is at least $2+2\delta-h_0(1+\delta)-(2+\delta)\ge\delta/2$.
Together with $X,Y\ge\delta^5/3$ this gives a saving of $\Omega(\delta^{12})$ in these units, contradicting our assumption because $r\ge r_{\min}$.
We conclude that $\kappa\le1+\delta$ throughout the grid, including at $(v,w)$, which proves the upper bound.
For $\|v\|_\infty,\|w\|_\infty\le2$ we may now apply this upper bound to $v+w,v-w$.
The resulting left side is $4N(v)^2+4N(w)^2+O(\delta^{256})$ by homogeneity at fraction $1/2$.
This proves the reverse bound in~\eqref{eq:parallelogram}.
The argument also covers a degenerate chart, since small values were handled before taking ratios.
\end{proof}

\subsection{Recovering the squared-distance test}\label{sec:recover}

We now combine the two charts. In each chart the parallelogram law makes
$s\mapsto N(e-sf)^2$ a quadratic polynomial up to small errors, and the
common scale lets us compare the two charts along the ray to $z$.

Write $D_{xy}=d(x,y)$, $A_x=\alpha D_{xy}$, $A_y=(1-\alpha)D_{xy}$ and $B_z=d(m,z)$.
Let $e,f$ be the two coordinate unit vectors.
In the first chart put $g_x(s)=N(e-sf)^2$.
By~\eqref{eq:translation} and the ray prescriptions, $g_x(0)=A_x^2+O(\delta)$, $g_x(1)=c^2+O(\delta)$, and $N(f)=B_z+O(\delta)$.
For dyadic $s=2^{-k}$, $k\ge1$, apply~\eqref{eq:parallelogram} to $e,e-2sf$.
This gives
\[
 g_x(s)=\tfrac12\big(g_x(0)+g_x(2s)\big)-s^2 B_z^2+O(\delta).
\]
The quadratic polynomial with endpoint values $A_x^2,c^2$ and leading coefficient $B_z^2$ obeys this recurrence exactly.
At each halving, the coefficient of the preceding error is $1/2$.
Summing the resulting geometric series gives
\[
       g_x(s)= A_x^2+s(c^2-A_x^2-B_z^2)+s^2 B_z^2+O(\delta).
\]
The second chart gives the same formula for $g_y$ with $A_y,c'$ in place of $A_x,c$.
The common scale is essential here.
The path $x,a_r,a'_r,y$ has outside lengths summing to $(1-r)D_{xy}+O(\nu^{1/3})$, so
\[
              d(a_r,a'_r)/r\ge D_{xy}-O(\delta).
\]
Put $L_x=d(a_r,b_{rs})/r$ and $L_y=d(a'_r,b_{rs})/r$.
These lengths are bounded, and the triangle through $b_{rs}$ gives $L_x+L_y\ge D_{xy}-O(\delta)$.
By~\eqref{eq:translation}, $L_x^2=g_x(s)+O(\delta)$ and $L_y^2=g_y(s)+O(\delta)$.
Weighted Cauchy--Schwarz therefore gives
\begin{align*}
 \alpha(1-\alpha)D_{xy}^2
 &\le\alpha(1-\alpha)(L_x+L_y)^2+O(\delta)\\
 &\le (1-\alpha)g_x(s)+\alpha g_y(s)+O(\delta).
\end{align*}
The constant terms on the right add to $(1-\alpha)A_x^2+\alpha A_y^2=\alpha(1-\alpha)D_{xy}^2$.
Cancel them and divide by $s$ to obtain
\[
 (1-\alpha)c^2+\alpha(c')^2
   \ge \alpha(1-\alpha)D_{xy}^2+B_z^2-O(s+\delta/s).
\]
Taking a dyadic $s\asymp\sqrt\delta$ and using the upper bounds~\eqref{eq:flat} for $c,c'$ proves~\eqref{eq:finitecurv} with error $O(\sqrt\delta)$.
Since $\delta\asymp\varepsilon^4$, this error is at most $\varepsilon$ for all sufficiently large $j$.

\paragraph{Finiteness and order of choices.}
\pstep{Generating the list}
To see that all the sites can be fixed in advance, generate them in the reverse order of their use.
\begin{enumerate}
 \item List all arguments $2^{-k}$ in the preceding recurrence down to the chosen $s$.
 For each parallelogram test include the original pair and the sum-difference pair for the reverse inequality.
 \item Include every grid pair of Section~\ref{sec:rigidity}, both shrinkages, and both choices of factor centers.
 Each invocation of a distance comparison or an estimate on $N$ requires a fixed number of chart points, including the intermediate points in the proofs of translation and homogeneity.
 Include the interpolation sites in~\eqref{eq:affine} for each affine relation used in these proofs.
 \item Repeat this list for each candidate $r$ in both charts.
 Include the ray sites at the scale endpoints and at all arguments required by the chart formulas, including both rays for each use of~\eqref{eq:flat}.
 For every ordered pair of arguments on a ray include the auxiliary site used in the subsegment calculation.
 Joint convexity and uniqueness require no further sites.
\end{enumerate}
In particular the scale list can reach $r_{\min}$ without sampling the whole triangle at that spacing.

\pstep{Counting the labels}
Let $K_s=\log(1/s)=O(\log(1/\delta))$ be the number of dyadic arguments in the recurrence, and recall that $I\le 32\delta^{-1}\ln(1/\delta)+1$ and $J_*+1\le 17\omega^{-1}$.
Each parallelogram test runs two grids of $2(I+1)$ pairs, and each grid pair, shrinkage, factor center or use of~\eqref{eq:translation} needs a bounded number of chart points.
So each chart at each candidate scale uses at most $C_2IK_s$ chart points, for an absolute constant $C_2$.
Each chart point needs two ray sites and one chart label, and each affine relation one interpolation label.
Over both charts and all candidate scales this gives at most $C_3J_*IK_s$ ray arguments, chart labels and interpolation labels, and at most $(C_3J_*IK_s)^2$ subsegment helpers.
Hence the number of sites is at most $C_4(J_*IK_s)^2\le\omega^{-3}$ once $\delta$ is small, since $J_*IK_s=O(\omega^{-1}\delta^{-1}\log^2(1/\delta))$ and $\omega=\delta^{2048}$.
With $\delta\asymp\varepsilon^4$ this is polynomial in $1/\varepsilon$, hence in $j$.
The bit lengths of all defining fractions, such as $r_{\min}=2^{-b_0^*J_*}$ and the grid powers $(1-h_0)^i$, are polynomial in $1/\delta$, hence in $j$.

\pstep{Layers}
Call the given sites $x,y,z,m$ the base, and give each new site the layer one more than the larger layer of its parents, counting the base as layer zero.
Ray labels $[m,x]_s$, $[m,y]_s$, $[m,z]_s$ form layer one.
Chart labels, whose parents are two ray labels, and subsegment helpers $[a_s,x]_v$ form layer two.
The test interpolations $[H(P),H(Q)]_s$ between chart labels form layer three.
No further sites occur: joint convexity, uniqueness, translation and the crossings only test or use labels already listed.
In the application of Section~\ref{sec:realization}, $m=V=[A,B]_p$ is itself a new site above the six original sites, so all auxiliary sites there lie in layers one to four, and the parent depth is four.

\pstep{Scales}
The scale $r$ selected in Section~\ref{sec:sectors} depends on the price, but the list does not: it contains the sites for all $J_*+1$ candidate scales.
For a given price the argument uses only the sites of the selected scale and of the scale-free steps, so every saving it finds is a saving by a test in the fixed list.
Local normalization at scale $r$ changes only the size of the saving, by the factor $r\ge r_{\min}$, which the thresholds below account for.

Table~\ref{tab:parameters} lists the parameters of this section and the next.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.15\linewidth}p{.34\linewidth}p{.36\linewidth}r@{}}
\toprule
Symbol & Value & Role & Section\\
\midrule
$\varepsilon$ & $j^{-100}$ & target error in Lemma~\ref{lem:finite} & \ref{sec:separating}\\
$\delta$ & dyadic, $\delta\asymp\varepsilon^4$ & working precision & \ref{sec:geometry}\\
$\omega$ & $\delta^{2048}$ & flatness at the selected scale & \ref{sec:sectors}\\
$b_0^*,\ J_*$ & $\log(1/\omega)$, $16/\omega$ & scale ratio and number of candidate scales & \ref{sec:sectors}\\
$r_{\min}$ & $2^{-b_0^*J_*}=\omega^{J_*}$ & smallest candidate scale & \ref{sec:sectors}\\
$\nu$ & $(\omega r_{\min})^{100}$ & accuracy of triangle and parent tests & \ref{sec:sectors}\\
$\kappa_0$ & $O(\omega^{1/3})$ & error of affine charts & \ref{sec:sectors}\\
$o,\ t_0,\ \lambda$ & $(1/4,1/4)$, $2^{-7}$, $\delta^{256}$ & base point, step and shrinking in~\eqref{eq:translation} & \ref{sec:rigidity}\\
$h_0,\ I$ & $\delta/8$, least $I$ with $(1-h_0)^I\le\delta^4$ & grid step and grid length & \ref{sec:rigidity}\\
$n$ (grid) & $u_*\delta^{-256}$ & width unit of the crossing & \ref{sec:rigidity}\\
$s,\ K_s$ & dyadic $s\asymp\sqrt\delta$, $\log(1/s)$ & final argument and number of halvings & \ref{sec:recover}\\
$\xi,\ n,\ b,\ k_*$ & $\xi$ of order the square root of the test accuracy; $u_*\lceil\xi^{-10}\rceil$, $\lceil n/\xi\rceil$, $\lceil\log(4/\xi)\rceil$ & parameters of a tree of Lemma~\ref{lem:joint} & \ref{sec:joint}\\
$\zeta$ & $\nu^2$ & required saving & \ref{sec:recover}\\
$F$ & number of pairs of sites; the parent depth is $4$ & number of coordinates & \ref{sec:recover}\\
$\rho$ & $2^{-\lceil20\log j\rceil}$ & mesh of demand directions & \ref{sec:separating}\\
$\bar\beta_i$ & $D/N+i/(4h^2)$, $0\le i\le4$ & successive slack levels & \ref{sec:separating}\\
$J_\zeta$ & $\lceil3/\zeta\rceil$ & repetitions of a saving & \ref{sec:iteration}\\
$N_{\rm br},\ u_*$ & branch bits of a rule; unit with $J_\zeta N_{\rm br}/u_*\le\rho$ & encoding of branches & \ref{sec:iteration}\\
$M_0$ & bound on one step & increments of the residual & \ref{sec:iteration}\\
$\eta_0,\ N_{\rm st}$ & $\rho/(10^4F)$, $\lceil M_0^2/\eta_0^2\rceil$ & final residual and number of steps & \ref{sec:iteration}\\
$m_*$ & at least $10^4FM_0/\rho$ & copies per eliminated layer & \ref{sec:eliminate}\\
$n_{\rm p},\ I_{\rm p}$ & $N_{\rm st}u_*m_*^5$, $N_{\rm st}J_\zeta N_{\rm br}m_*^5$ & packet size and code length & \ref{sec:eliminate}\\
$n_{\max},\ B_j$ & largest packet size, $12h^2n_{\max}^2$ & additive term in Lemma~\ref{lem:local} & \ref{sec:packets}\\
\bottomrule
\end{tabular}
\caption{Parameters of Sections~\ref{sec:geometry} and~\ref{sec:realization}, with $j$ the comparison parameter. Each is given by an explicit formula in $j$ with absolute numerical constants.}
\label{tab:parameters}
\end{table}

\paragraph{Uniform thresholds.}
Triangle and parent tests need precision $\nu$.
For the joint tests we use accuracy $O(\nu)$ or $O(\nu^{1/3})$ at the original scale, and $O(\omega)$ after normalizing by a constant multiple of $r$.
Round the accuracy parameters up to dyadic powers within a constant factor and take $\xi$ of order the square root of the corresponding accuracy.
A saving in a locally normalized test is multiplied by the normalization factor on returning to the original price.
Since $r\ge r_{\min}$ and $\nu=(\omega r_{\min})^{100}$, we may take $\zeta=\nu^2$ throughout for sufficiently large $j$.
This quantity is admissible.

The actual replacements are paths, two-term crossings with attached paths, and the trees in Lemma~\ref{lem:joint}.
All have bounded widths.
For a rational price we can search over the indicated sites, widths, integer shifts and legal implementations.
In a tree we choose a single shift at each node, then an implementation separately for each placement of each child.
Such a tree has bounded size and depth polynomial in $j$.
The elementary identities guarantee validity independently of the price, and all branch costs can be compared exactly by enumeration.
This completes the proof of Lemma~\ref{lem:finite}.

\paragraph{Scaling a test.}\label{par:scaling}
We need the following strengthening.
For any integer unit $u_*\ge1$, require an actual saving of $u_*\zeta$, widths at most $u_*2^{\poly(j)}$, and the
\emph{same} branch bit bound independent of $u_*$. A path uses $u_*$
parallel bits.
In Lemma~\ref{lem:joint} use $n=u_*\lceil\xi^{-10}\rceil$, $b=\lceil n/\xi\rceil$, and in the grid argument use $n=u_*\delta^{-256}$.
All errors after division by $n$ satisfy the same estimates, and the number of splits is unchanged.
The absolute savings in the two arguments were at least $n\xi$ in the normalized distance units and $\Omega(nr t_0\delta^{12})$ in the original units, respectively.
These give the required bound for $\zeta=\nu^2$.
A formal change is simply multiplied by $u_*$.
Thus one uses a single larger crossing at a split, avoiding a separate choice bit for each copy of a small crossing.


\section{From the tests to integer identities}\label{sec:realization}

We now prove Lemma~\ref{lem:local} from the finite tests.
There are two obstacles to turning price inequalities into tensor identities.
A different replacement may save at each price, and the formal changes used to impose distances have no tensor interpretation yet.
We first choose prices successively so that the total discrepancy between demand and supply is small on every branch.
We then remove the formal changes in reverse order of the introduction of the sites.
Finally we encode a long sum of these identities on the supply graph itself.
All bounds in this section use the conventions of Section~\ref{sec:price}.

\subsection{Separating prices}\label{sec:separating}

For nonnegative vectors $b=(b_1,b_2)$ and $c$ on the two demand and six supply coordinates, respectively, write
\[
      R(b)=\sqrt{b_1^2/h+b_2^2/s},\qquad
      Q(c)=\sqrt{\sum_e\theta_e c_e^2/q_e}.
\]
Use the same letters for the norms on signed vectors.
Put $\bar\beta_i=D/N+i/(4h^2)$ for $0\le i\le4$, so $\bar\beta_4=\beta$.
Take a demand direction $b\in[0,1]^2$ with $\|b\|_\infty=1$.
Let $\mathcal K_b=\{c\ge0:Q(c)\le\sqrt{\bar\beta_1}R(b)\}$.
Embed both coordinate sets in all pairs of sites by zero extension.
Put $\rho=2^{-\lceil20\log j\rceil}$; a vector is on the $\rho$-grid if all
its coordinates are integer multiples of $\rho$.

\begin{lemma}[Separating prices]\label{lem:separating}
There is a list of sites and elementary rules, depending only on $j$, such
that for every grid direction $b$ and every price $d$ on these sites one
of the following holds.
\begin{enumerate}
  \item There is $c\in\mathcal K_b$ on the $\rho$-grid with $(b-c)\cdot d\le0$.
  \item A formal change, a path replacement, a replacement of
  Lemma~\ref{lem:joint}, or a crossing with paths to its two factor sites
  saves at least $\zeta$ at $d$.
\end{enumerate}
\end{lemma}

The first alternative is a supply vector that pays for the demand at
this one price; it need not work at any other price. The squared-distance
comparison~\eqref{eq:cat} is exactly what makes such a $c$ exist, and the
slack between $\bar\beta_0$ and $\bar\beta_1$ absorbs all finite errors.

\begin{proof}
\pstep{Choice of tests}
Use Lemma~\ref{lem:finite} twice with $\alpha=p$, the same point $V=[A,B]_p$, and third sites $C$ and $\mathsf D$.
Use target accuracy $j^{-100}$ in each invocation.
The list of sites depends only on $j$.
Test triangles and all formal changes as well.
\pstep{The squared-distance comparison}
If there is no saving, the proof of~\eqref{eq:cat} gives
\begin{equation}\label{eq:supportquad}
 h d(A,B)^2+s d(C,\mathsf D)^2
 \ \le\ \bar\beta_0\sum_e(q_e/\theta_e)d_e^2+O(j^{-90}).
\end{equation}
The first squared-distance test costs a factor $h/(pt)-1=O(j^7)$.
Triangle errors in the two supply paths and in $C,V,\mathsf D$ are smaller than $j^{-100}$ before polynomial factors.
The diameter of the six original sites is bounded below by a positive constant.
Indeed, if the sites of the earlier layers have diameter $\diam$, an interpolation lies within $\diam+O(\zeta)$ of a parent, so the new diameter is at most $3\diam+O(\zeta)$.
There are only constantly many layers and the final diameter is one.
The supply graph is connected and $\min_e q_e/\theta_e\ge j^{-2}$.
Consequently $\Phi=(\sum_e(q_e/\theta_e)d_e^2)^{1/2}=\Omega(j^{-1})$.
We can absorb the additive error by replacing $\bar\beta_0$ by $\bar\beta_0+1/(8h^2)$.

\pstep{A supply vector}
Weighted Cauchy--Schwarz now gives
\begin{align*}
 b\cdot d&\le R(b)\sqrt{\bar\beta_0+1/(8h^2)}\,\Phi,\\
 \max_{c\in\mathcal K_b}c\cdot d&= R(b)\sqrt{\bar\beta_1}\,\Phi .
\end{align*}
Indeed, nonnegativity of the price makes the maximizing choice
\[
         c_e=R(b)\sqrt{\bar\beta_1}\,(q_e/\theta_e)d_e/\Phi
\]
feasible.
The difference between the two right sides is $\Omega(j^{-10}j^{-5/2}j^{-1})$, since the square roots differ by $\Omega(h^{-2})$ and $R(b)\ge1/\sqrt h$.
Rounding down the maximizing $c$ to this mesh leaves it in $\mathcal K_b$ and loses at most $6\rho$ in cost.
Since $6\rho$ is smaller than the gap above, the rounded vector satisfies
the first alternative. Grid membership is tested by squaring, with
rational arithmetic.
\end{proof}

\subsection{Following a sequence of prices}\label{sec:iteration}

The discrepancy is the demand minus the chosen supply, corrected for changes of width already made.
We use the positive part of the discrepancy as a price, so the coordinates for which supply is still insufficient carry the greatest weight.
Fix $b$ on the same $\rho$-grid.
Write $F$ for the number of all pair coordinates; by
Section~\ref{sec:recover} the parent relations have depth four.
Take $J_\zeta=\lceil3/\zeta\rceil$.
Work in units of $u_*$ bits, where $u_*$ is divisible by the denominators of the grid and all parent fractions.
A product of these denominators suffices since there are polynomially many fractions of polynomial bit length.
Let $N_{\rm br}$ bound the number of branch bits for any elementary rule.
We also require $J_\zeta N_{\rm br}/u_*\le\rho$ to make the cost of encoding choices small compared with the widths.
The scaling observation in Section~\ref{sec:geometry} ensures that $N_{\rm br}$ is independent of $u_*$, so a bounded $u_*$ suffices.
Take a bounded integer $M_0$ that dominates both $\|b-c+a\|_2$ and the
sum of all actual demands in a step below, in normalized units, and put
\[
  \eta_0=\frac{\rho}{10^4F},\qquad N_{\rm st}=\lceil M_0^2/\eta_0^2\rceil .
\]

\begin{lemma}[Following a sequence of prices]\label{lem:iteration}
Let $n=N_{\rm st}u_*$ and $\Lambda=nM_0\mathbf1$, where $\mathbf1$ is the
all-ones vector on the $F$ pairs. There is an integer identity
\begin{equation}\label{eq:catalyst}
 \net(nb+\Lambda)
 =\sum_\omega L_\omega\,
 \net\left(\Lambda+c_\omega+
             \sum_{v,i}\Delta_{\omega,vi}\phi_{vi}+R_\omega\right),
\end{equation}
in which each $L_\omega$ is a tensor product of integer local maps, and
for every branch $\omega$,
\begin{enumerate}
  \item $c_\omega/n\in\mathcal K_b$ and $c_\omega$ is supported on the six supply pairs,
  \item $\phi_{vi}=e_{vi}-t_{vi}e_{a_v b_v}$ are the two formal vectors at
  $v$ with parents $a_v,b_v$ and weights $t_{vi}$ summing to one, and
  every $t_{vi}\Delta_{\omega,vi}$ is an integer,
  \item $R_\omega\ge0$ and $\|R_\omega\|_1/n\le F\eta_0$,
  \item the supply vector inside $\net$ is nonnegative.
\end{enumerate}
\end{lemma}

The identity is the integer analogue of a convex combination of supply
vectors. Its demand contains $\Lambda$, a reserve of common wires on all
pairs, which also appears in every supply. The reserve lets us apply the
actual replacements in sequence without running out of width, and the
formal vectors record the signed distance prescriptions that
Section~\ref{sec:eliminate} removes.

\begin{proof}
\pstep{The iteration}
Maintain a signed vector $r$ starting at zero.
At each step, if $r^+\ne0$, use $d=r^+/\|r^+\|_\infty$, where $r^+$ denotes the coordinatewise positive part.
If $r^+=0$ use any fixed nonnegative unit price.
\begin{enumerate}
\item If there is a grid point $c\in\mathcal K_b$ with $(b-c)\cdot d\le0$, use the first such point and make no changes.
\item Otherwise take $c=0$.
Choose the first certified saving at this price.
It is either a formal change or an actual replacement.
Apply it $J_\zeta$ times, allowing every list of branches in the actual case.
Measure the net change $a$ in units of $u_*$, with a supply minus demand sign.
Thus $a\cdot d\le-J_\zeta\zeta$ in every branch.
\end{enumerate}
In the first case set $a=0$.
In either case set $r\gets r+b-c+a$.
The choices of a grid point or a rule are deterministic given the preceding branch.
In particular we do not sum over different rules that happen to work at the same price.
\pstep{A potential bound}
For the increment $v=b-c+a$ we have $r^+\cdot v\le0$ before the update, since $b\cdot d\le2$.
The scalar inequality $((x+y)^+)^2\le (x^+)^2+2x^+y+y^2$ gives
\[
 \|(r+v)^+\|_2^2\le\|r^+\|_2^2+2r^+\cdot v+M_0^2
                  \le\|r^+\|_2^2+M_0^2.
\]
Run $N_{\rm st}$ steps. At the end
$\|r^+\|_2\le\sqrt{N_{\rm st}}M_0\le N_{\rm st}\eta_0$.

\pstep{Realizing the actual replacements}
Initially take demand $nb$ together with the $\Lambda$ additional wires.
Along any branch, the total width consumed in one step is at most $u_*M_0$, even if all consumption is on a single pair.
Thus every actual replacement can be applied in sequence.
Grid choices and formal changes affect only the computation of $r$.
By composing local maps separately along each branch, the only new summations come from the actual replacements.
The end supply vector, before padding, is
\[
 \Lambda+u_*\left(Ub+\sum a_{\rm act}\right)
  =\Lambda+u_*\left(\sum c-\sum a_{\rm form}+r\right).
\]
Here the subscripts indicate the two types of change summed over the steps, using zero for the other type.
Padding replaces $r$ by $r^+$.
Write $c_\omega=u_*\sum c$ and $R_\omega=u_*r^+$ on branch $\omega$.
This is the identity~\eqref{eq:catalyst}, with
$\Delta_{\omega,vi}$ the coefficients in $-u_*\sum a_{\rm form}$.

\pstep{Properties}
They are signed multiples of $u_*$, so every $t_{vi}\Delta_{\omega,vi}$ is integral.
Convexity gives $c_\omega/n\in\mathcal K_b$, since the zero supply on a saving step also belongs to this set.
Moreover $R_\omega\ge0$ and $\|R_\omega\|_1/n\le\sqrt F\|r^+\|_2/N_{\rm st}\le F\eta_0$.
The supply vector in~\eqref{eq:catalyst} is nonnegative by construction.
The individual signed contributions need no separate tensor interpretation.
\end{proof}

\subsection{Eliminating one layer at a time}\label{sec:eliminate}

Our aim is to remove a highest site by turning its two parent wires into a single wire between its parents.
We first have to clear away all the other wires incident with that site.
For this purpose the common wires in~\eqref{eq:catalyst} will be reused for several applications of the identity.
This makes the cost of clearing them small relative to the new demand.

We maintain~\eqref{eq:catalyst} with changing $n$ and $\Lambda$, keeping $c_\omega/n\in\mathcal K_b$.
Track the ratios
\[
           c_\Lambda=\|\Lambda\|_1/n,\qquad
           c_R=\max_\omega\|R_\omega\|_1/n.
\]
Initially $c_\Lambda=F M_0$ and $c_R\le F\eta_0$ by Lemma~\ref{lem:iteration}.
Fix an integer $m_*\ge10^4 F M_0/\rho$ of this order.

The first step reuses part of the common wires.
For a set $J_0$ of coordinates write $x_{J_0}$ for the restriction of a vector $x$ to $J_0$, and $\bar J_0$ for the complement.
Recall that an equality tensor on a sum of widths is the tensor product of the equality tensors on the parts, so $\net(x+y)=\net(x)\otimes\net(y)$.

\begin{lemma}[Chaining with a common part]\label{lem:chaining}
Suppose that
\[
  \net(nb+\Lambda)=\sum_\omega L_\omega\,\net(Y_\omega)
\]
with nonnegative integer vectors $Y_\omega$ and tensor products $L_\omega$ of integer local maps.
Let $J_0$ be a set of coordinates disjoint from the support of $b$ such that $Y_{\omega,J_0}=\Lambda_{J_0}+R_{\omega,J_0}$ with $R_{\omega,J_0}\ge0$ for every $\omega$.
Then for every integer $m\ge1$,
\[
  \net\big(m(nb+\Lambda_{\bar J_0})+\Lambda_{J_0}\big)
  =\sum_{\omega_1,\dots,\omega_m}L_{\omega_1\dots\omega_m}\,
   \net\Big(\Lambda_{J_0}+\sum_{k=1}^m\big(R_{\omega_k,J_0}+Y_{\omega_k,\bar J_0}\big)\Big),
\]
where each $L_{\omega_1\dots\omega_m}$ is a tensor product of integer local maps.
Fixing both ends of the demand wires of $\Lambda_{J_0}$ to zero gives an identity of the same form with demand $m(nb+\Lambda_{\bar J_0})$ and the same supplies.
\end{lemma}
\begin{proof}
For $m=1$ this is the hypothesis.
Assume the identity for $m$ and take its tensor product with a fresh demand $\net(nb+\Lambda_{\bar J_0})$.
The left side becomes the left side for $m+1$.
In a summand on the right, write the supply as $\net(\Lambda_{J_0})\otimes\net(X)$, where $X$ is the sum over $k\le m$.
The wires of $\Lambda_{J_0}$ together with the fresh demand form $\net(nb+\Lambda)$, to which we apply the hypothesis.
The summand becomes
\[
  \sum_{\omega}\big(L_{\omega_1\dots\omega_m}\otimes\mathrm{id}\big)\circ\big(\mathrm{id}\otimes L_\omega\big)\,
  \net(X)\otimes\net(Y_\omega).
\]
At each site the composition of the two local maps is again an integer local map, and $\net(X)\otimes\net(Y_\omega)=\net(X+Y_\omega)$ has the form claimed for $m+1$ with $\omega_{m+1}=\omega$.
For the last assertion, an equality tensor takes the value one when both of its ends are zero, and fixing open ends of a local map to given values yields a local map.
\end{proof}

\begin{lemma}[Eliminating one layer]\label{lem:layer}
Suppose an identity of the form~\eqref{eq:catalyst} holds with
$c_\omega/n\in\mathcal K_b$, ratios $c_\Lambda,c_R$, and formal vectors
only at auxiliary sites of layers at most $k\ge1$. Then there is an
identity of the same form with $m_*n$ in place of $n$, formal vectors only
at layers at most $k-1$, $c_\omega/(m_*n)\in\mathcal K_b$, and ratios
\begin{equation}\label{eq:layer}
             c_\Lambda'\le c_\Lambda,\qquad c_R'\le3c_R+3c_\Lambda/m_*.
\end{equation}
\end{lemma}

The common wires are what make this work. To remove a site we must first
clear away all wires at it other than its two parent wires. Rerouting
them costs a constant factor in width, but because the common part is
reused for $m_*$ applications of the identity, this cost is only a
$1/m_*$ fraction of the new demand.

\begin{proof}
\pstep{Clearing the other wires}
Let $J_0$ consist of the edges incident with the highest layer, except the two parent edges at each of its sites.
No formal vector has support on $J_0$, since each auxiliary site has both parents in strictly earlier layers.
Also $b$ and $c_\omega$ have support on the original sites.
On $J_0$ the supply in~\eqref{eq:catalyst} is therefore exactly $\Lambda_{J_0}+R_{\omega,J_0}$ in every branch.
Apply Lemma~\ref{lem:chaining} with $m=m_*$ and fix the demand wires of $\Lambda_{J_0}$ to zero.
The demand is now $m_*(nb+\Lambda_{\bar J_0})$, while the supply keeps one copy of $\Lambda_{J_0}$ and the accumulated errors there.

For a highest site $v$ put $\pi(v)=a_v$ and otherwise let $\pi(v)=v$.
Reroute every remaining supply wire $xy$ on $J_0$ along $x,\pi(x),\pi(y),y$, omitting repeated consecutive sites.
All new edges either lie below the highest layer or are parent edges.
The total new error vector $\widehat R$, including the accumulated errors outside $J_0$, has
\[
          \|\widehat R\|_1\le3\|\Lambda_{J_0}\|_1+3m_* n E_*.
\]

\pstep{Removing the parent wires}
Sum the $m_*$ coefficients for each formal vector, denoting the sum by $\widehat\Delta_{vi}$.
For any highest $v$ augment its two parent wires on both sides to give them the same demand width $\kappa_v=m_*\max(\Lambda_{v a_v},\Lambda_{v b_v})$.
This is a tensor product with identical extra wires on both sides.
The two supply widths are now
\[
       u_i=\kappa_v+\widehat\Delta_{vi}+\widehat R_{vi},
          \qquad i\in\{a_v,b_v\}.
\]
They are nonnegative, being actual wire widths.

Contract the two demand ends at $v$ by equality.
This creates a demand wire of width $\kappa_v$ between its parents.
The local map on the right after this contraction is an integer matrix with two indices of widths $u_i$.
If $u_{a_v}\le u_{b_v}$, transmit the index at $a_v$ to $b_v$ on $u_{a_v}$ bits and apply the matrix there, composing it with the existing map at $b_v$.
The reverse choice works when $u_{b_v}<u_{a_v}$.
This implements the contracted site at width $\min_i u_i$ over the integers.
Pad the wire to the integer width
\[
 \kappa_v+\sum_i t_{vi}\widehat\Delta_{vi}
               +\widehat R_{v a_v}+\widehat R_{v b_v}
        \ \ge\ \sum_i t_{vi}u_i\ \ge\ \min_i u_i.
\]
The point of this padding is that the term $\sum_i t_{vi}\widehat\Delta_{vi}$ cancels exactly the contribution of the formal vectors at $v$ on $a_vb_v$.
Only the common width $\kappa_v$ and the two error widths remain from this elimination.
We may remove all highest sites at once because rerouting has left no edges between them.
Contributions with the same parent pair simply add.
Writing $\Lambda_{\rm lower}$ for the old vector on pairs entirely below the highest layer, the new common vector is
\[
           m_*\Lambda_{\rm lower}+\sum_v\kappa_v e_{a_v b_v}.
\]
Since $\kappa_v\le m_*(\Lambda_{v a_v}+\Lambda_{v b_v})$, the new total common width is at most $m_*\|\Lambda\|_1$.
The remaining error has total width at most $\|\widehat R\|_1$.
The new main supply is the sum of $m_*$ old ones, so its normalized vector stays in $\mathcal K_b$ by convexity.
Dividing the two width bounds by $m_* n$ proves~\eqref{eq:layer}.
\end{proof}

\paragraph{An identity on the original sites.}
We now collect the result.

\begin{definition}[Packet]\label{def:packet}
A \emph{packet} of size $n_{\rm p}$ for the grid direction $b$ is an
integer identity
\[
        \net(n_{\rm p}b)=\sum_\omega L_\omega\,
                  \net(Y_\omega),\qquad
        Y_\omega/n_{\rm p}\in\mathcal K_b+[0,\rho]^6 ,
\]
on the six original sites and the six supply pairs, in which each
$L_\omega$ is a tensor product of integer local maps and each branch
$\omega$ has a code of a fixed length $I_{\rm p}\le\rho n_{\rm p}$. We call
$Y_\omega$ the \emph{data widths} of the branch, to distinguish them from
the bits we will add to specify $\omega$.
\end{definition}

\begin{proposition}[Packets exist]\label{prop:packet}
For every grid direction $b$ there is a packet of size
$n_{\rm p}=N_{\rm st}u_*m_*^5$ with code length
$I_{\rm p}=N_{\rm st}J_\zeta N_{\rm br}m_*^5$.
\end{proposition}

\begin{proof}
\pstep{Eliminating the layers}
Start from Lemma~\ref{lem:iteration} and apply Lemma~\ref{lem:layer} four
times, once for each layer of auxiliary sites. After the four layers
there are no signed changes left.

\pstep{The last chaining}
Chain $m_*$ copies one last time with all of $\Lambda$ common, and project as in the proof of Lemma~\ref{lem:layer}.
Route remaining additional wires and errors along a fixed spanning tree of the original six-edge supply graph.
This costs at most five times their total width.

\pstep{Error}
By~\eqref{eq:layer}, started from $c_\Lambda=FM_0$ and $c_R\le F\eta_0$,
the final normalized error is at most
\[
 5\left(81F\eta_0+121FM_0/m_*\right)\le5\left(81+121\right)\frac{\rho}{10^4}\le\rho ,
\]
where $81=3^4$ and $121=1+3(1+3+9+27)$.

\pstep{Codes}
Each branch has a fixed-length encoding of $I_{\rm p}$ bits, setting
unused positions to zero, and $I_{\rm p}\le\rho n_{\rm p}$ since
$J_\zeta N_{\rm br}\le\rho u_*$.
The only choices that represent summation are the branches of the elementary integer identities.
None of the layer eliminations introduces additional ordinary summands.
\end{proof}

\subsection{Encoding a sum of packets}\label{sec:packets}

For a single packet we can sum over $\omega$ explicitly.
When concatenating many packets we need an index much shorter than a list of their branches.
We will carry the branch codes inside the network, using the same spanning tree as above.
Write $\mathbf1_{\rm tr}$ for its incidence vector on the six supply edges.
Since $\max_e\sqrt{\theta_e/q_e}\le j$ and $R(b)\ge j^{-5/2}$, the packet satisfies
\begin{equation}\label{eq:packet}
 Q(Y_\omega+I_{\rm p}\mathbf1_{\rm tr})
 \le n_{\rm p}\big(\sqrt{\bar\beta_1} R(b)+6j\rho\big)
 \le n_{\rm p}\sqrt{\bar\beta_2} R(b).
\end{equation}
Indeed the norm of a vector with all entries at most $2\rho$ in absolute value is at most $2\sqrt 6 j\rho$, and the gap in the square roots is $\Omega(j^{-10})$.

\begin{lemma}[Generating a branch]\label{lem:branch}
Given $j$, a grid direction $b$, a branch code and a site, the local map of
that branch at that site, its data widths and each of its entries can be
computed as exact integers with bounded space.
\end{lemma}

\begin{proof}
A selected branch of a packet can be generated within bounded space.
The price computation is rational.
After scaling by $u_*$ the residual vector is integral and remains of bounded magnitude throughout.
A tree for one joint convexity replacement has bounded size.
Its validity can be ensured by generating it from the listed operations, and the price of each branch can be checked by enumeration.
Each composition in a chosen packet consists of a bounded number of local maps and intermediate bit strings of bounded total length.
This follows by first counting $N_{\rm st}J_\zeta$ rules along a branch and then multiplying by $m_*^5$.
At a removed site the matrix described in Section~\ref{sec:eliminate} is itself a local contraction.
It can be kept as a formula with the two indices left open.
After expanding the chosen compositions, enumerate all local intermediate strings for a table entry.
The elementary coefficients have bounded integer bit length.
In Lemma~\ref{lem:shift} the lists and permutations have polynomial description length in the cutoffs and each product contains polynomially many binomial factors of polynomial bit length.
Products along a branch have bounded bit length, and the logarithm of the number of assignments to internal strings is bounded as well.
Thus individual packet entries can even be computed as exact integers.
In particular a prime of $l$ bits only adds linear dependence on $l$ for reduction and modular arithmetic.
We need no stored list of all branches.
\end{proof}

\paragraph{Finding the parameters uniformly.}
The construction gives bounded descriptions and bounded space, with large implicit constants.
The next lemma removes the need to know these constants.

\begin{lemma}[Uniform search]\label{lem:search}
There is an algorithm that, given $j\ge j_\star$ and a grid direction $b$,
finds a packet for $b$ together with a decoder for its branches, using
bounded space. The packet satisfies, for every valid code $\omega$,
\begin{equation}\label{eq:packet-check}
    Q(Y_\omega+I_{\rm p}\mathbf1_{\rm tr})^2
      \le n_{\rm p}^2\bar\beta_2 R(b)^2 .
\end{equation}
\end{lemma}

\begin{proof}
\pstep{The search}
We can dispense with knowledge of these constants by searching for and checking the integer identity directly.
Search in order of increasing integer $R_0\ge\lceil\log(2+j)\rceil$.
At each size try all $1\le n_{\rm p}\le R_0$ and $0\le I_{\rm p}\le\rho n_{\rm p}$ with $n_{\rm p}b$ integral, and all descriptions of deterministic decoders of length at most $R_0$ bits.
A decoder, given a code of $I_{\rm p}$ bits, reports whether it is valid and, if so, six nonnegative integer widths at most $R_0$.
On further input specifying a site and indices of the indicated lengths it reports a signed integer table entry of at most $R_0$ bits.
Truncate each call at $R_0$ work bits and $2^{R_0^2}$ steps, rejecting a decoder on any failure.

\pstep{The checks}
For every valid code check the endpoint inequality~\eqref{eq:packet-check}.
This is a rational comparison.
Also check the packet identity over the integers by enumerating every assignment to the open demand ends, every valid code and every assignment to the supply wires.
For one demand assignment the sum contains at most $2^{7R_0}$ products of six integers, so the entire verification takes $\poly(R_0)$ space.
Take the first successful description in a fixed ordering.
The endpoint inequality is all we will use about its widths.

\pstep{Termination}
The preceding construction guarantees success at a bounded $R_0$, since
by~\eqref{eq:packet} the packets of Proposition~\ref{prop:packet} pass the checks.
Indeed the description can include the finite parameters of the construction.
Each call of the resulting decoder halts and uses bounded space, with inputs, outputs and a program all of bounded length.
By configuration counting, the number of steps is at most doubly exponential in a polynomial in $j$.
Increasing $R_0$ within the bounded range covers these requirements, including simulation overhead.
Thus the search is uniform.
For the polynomially many grid directions take $n_{\max}$ to be the largest packet size found.
\end{proof}

\paragraph{Absolute exponents.}
The bounds of this section depend on $j$ alone, and the degrees of the polynomials in them are absolute.
Every entry of Table~\ref{tab:parameters} is defined from $j$ by an explicit formula with absolute numerical constants.
The number of sites, the parent depth and the widths and branch bits of the elementary rules are bounded in the same way by Section~\ref{sec:geometry}.
Hence there is an absolute constant $c_\star$, independent of $j$, $H$, the widths $b_1,b_2$ and the prime, such that every parameter in the table, every bounded width and every bounded space cost is at most $2^{j^{c_\star}}$ for all $j\ge j_\star$.
The decoder of the construction is a fixed program that receives these parameters as input.
Its description therefore has length $j^{O(1)}$ and its work space is at most $2^{j^{c_\star}}$.
Configuration counting bounds its running time by $2^{2^{O(j^{c_\star})}}$, so the search succeeds at some $R_0\le2^{O(j^{c_\star})}$.
After enlarging $c_\star$ once, $n_{\max}$, $B_j$ and the space factor in Lemma~\ref{lem:local} are at most $2^{j^{c_\star}}$; this is the constant $c_\star$ of Lemma~\ref{lem:local}.
In the application $j=O(\log L)$, so these quantities are $2^{O((\log L)^{c_\star})}=H^{o(1)}$, as used in Section~\ref{sec:schedule}.

\paragraph{Proof of the local comparison.}

\begin{restated}{Lemma}{lem:local}
For $j\ge j_\star$ and all widths $b_1,b_2\ge0$, the product of the two
demand equalities is a sum of networks on the six sites, using only the
supply wires, whose widths satisfy~\eqref{eq:local-energy} with
$B_j\le2^{j^{c_\star}}$; the summands can be indexed with
$c_\star\log(2+b_1+b_2)+j^{c_\star}$ bits and evaluated modulo an $l$-bit
prime in $2^{j^{c_\star}}(1+b_1+b_2+l)$ work bits.
\end{restated}

\begin{proof}[Proof of Lemma~\ref{lem:local}]
\pstep{Concatenation}
Write $b^*=(b_1^*,b_2^*)$ for the two widths of the lemma.
If $b_{\max}=\max_i b_i^*=0$, use the trivial scalar identity.
Otherwise round $b^*/b_{\max}$ up coordinatewise to a grid direction $b$ of mesh $\rho$.
Take $v=\lceil b_{\max}/n_{\rm p}\rceil$ packets for $b$, found by Lemma~\ref{lem:search}.
Since $v n_{\rm p}b\ge b^*$ coordinatewise, we can fix both ends of every surplus demand bit to zero.
Concatenate data wires edge by edge in packet order.
For a sequence of codes $\omega_1,\dots,\omega_v$, the external index is just the six aggregate data widths
\[
                    Y=\sum_{k=1}^vY_{\omega_k}.
\]
On each tree edge add $v I_{\rm p}$ control bits for the sequence itself.

\pstep{The external index}
At each site require the incident tree edges to carry identical control strings.
Check that all codes are valid and that their six sums of widths equal the specified $Y$.
If a check fails, the local entry is zero.
Otherwise use the codes to split the incident data into packet strings and multiply the corresponding local entries.
Because the tree is connected, each valid sequence has exactly one consistent assignment of the control bits, and that assignment contributes only to its own aggregate index.
This proves the identity including multiplicities even if several codes specify identical tables.

\pstep{The final width bound}
Write $c=Y+vI_{\rm p}\mathbf1_{\rm tr}$ for the aggregate vector including the control bits.
For every attainable $Y$, the triangle inequality and~\eqref{eq:packet} give
\[
 Q(c)\le v n_{\rm p}\sqrt{\bar\beta_2} R(b)
       \le (b_{\max}+n_{\rm p})\sqrt{\bar\beta_3}R(b^*/b_{\max}).
\]
For the second inequality use $R(b)-R(b^*/b_{\max})\le2\rho$ and $R(b^*/b_{\max})\ge j^{-5/2}$.
The gap $\sqrt{\bar\beta_3}-\sqrt{\bar\beta_2}=\Omega(j^{-10})$ absorbs the rounding error.
Squaring, using $R(b^*/b_{\max})^2\le 2$ for large $j$ and $\beta-\bar\beta_3=1/(4h^2)$, gives
\[
             Q(c)^2\le\beta R(b^*)^2+12h^2 n_{\max}^2 .
\]
Indeed $2b_{\max}n_{\rm p}\le b_{\max}^2/(4h^2)+4h^2n_{\rm p}^2$.

\pstep{Enumeration and space}

Enumerate once, in lexicographic order, all nonnegative integer vectors $Y$ for which $c=Y+v I_{\rm p}\mathbf1_{\rm tr}$ satisfies this last squared-norm bound.
Unattainable vectors give zero terms.
Since the six coefficients in $Q^2$ are inverse polynomial or larger, six counters of $O(\log(2+b_{\max})+\poly(j))$ bits suffice.
Decode one packet at a time, reusing its work space and multiplying the local entries modulo the given prime.
The strings, counters, decoder and modular arithmetic fit in $2^{\poly(j)}(1+b_{\max}+l)$ work bits.
By the paragraph on absolute exponents, this proves Lemma~\ref{lem:local}
with $B_j=12h^2 n_{\max}^2\le2^{j^{c_\star}}$.
\end{proof}

Together with Sections~\ref{sec:problem}--\ref{sec:schedule}, this
completes the proof of Theorem~\ref{thm:main}.


\Needspace{15\baselineskip}
\section{Further questions}\label{sec:questions}

The two factors of $\sqrt L$ enter the argument at different places.
The first depends on maintaining a useful description of the wires
through many successive replacements. The second depends only on
contraction after the ordered part of the computation has been used.
This distinction suggests three questions.

\paragraph{Can one improve the logarithmic saving?}
Theorem~\ref{thm:ntime} leaves open whether general nondeterministic
multitape time $T$ can be simulated in deterministic space $o(T/\log T)$.
The length estimate explains one difficulty. Reducing the active energy
by a factor $R$ in our schedule permits lengths to grow by a comparable
factor. In a bounded-degree quotient the number of possible destinations
within that distance can be exponential in $R$. The grouping budget
in~\eqref{eq:budget} therefore has room for $R$ of order $\log H$.
Appendix~\ref{sec:sharp} gives a precise obstruction to improving both
local estimates by changing the weights in the two layouts. It leaves
open decompositions using several different placements, or estimates
that exploit cancellations between terms.

\paragraph{Can the bounded-error promise help?}
The algorithm computes the same bits even if the acceptance probability
differs from $1/2$ by $2^{-H}$. To decide a bounded-error computation one
could instead try to estimate the acceptance probability to additive
error less than $1/6$. The signed terms used here need not themselves
be probabilities. An approximation applied separately to each term
would need a bound on the accumulated error. A natural goal is a
simulation in $O(T^{1-\varepsilon})$ space for one absolute
$\varepsilon>0$ and all the machines in Theorem~\ref{cor:lang} with
bounded error. By~\cite[Proposition~21]{BD}, recalled in
Section~\ref{sec:background}, such a simulation would have to use the
promise. Without it, the Weak Exponential Time Hypothesis would fail.

\paragraph{Which networks permit the first saving?}
In the proof of Lemma~\ref{lem:order}, the geometry of the tapes is
used to construct an order with sparse interval quotients. It would be
useful to find other efficiently constructible hierarchies that support
the same control on table sizes and possible destinations. For an
arbitrary bounded-degree graph a partition into $g$ intervals can have
$\Theta(g^2)$ distinct adjacent pairs. For instance, construct one
interval per vertex of a clique, give each interval one distinct port
for every other interval, and match opposite ports. Even this matching
has the clique as its simple quotient in the specified order. The
example concerns a given order. Finding a better order, or a contraction
that needs no such order, is a separate problem.

\clearpage
\appendix

\section{Contraction of the compressed network}\label{sec:second}

We prove the contraction bound used in Section~\ref{sec:backend}.
We use the grid recursion of Anthropic~\cite{Ant}, which also
underlies the simulations of Cruz~\cite{Cruz} and Ben Daniel~\cite{BD}.
As in~\cite[Section~5]{Cruz}, each summand for a rectangle admits two
cuts even when the diagonals have unequal widths. Here we obtain
the finite estimates by telescoping the shifted crossing of
Lemma~\ref{lem:shift}. Keeping the widths unequal throughout the
recursion makes a bound on the sum of their squares sufficient.

\begin{proposition}[Contraction with unequal widths]\label{prop:grid}
For every constant $c\ge1$ there is a constant $C$, depending only on
$c$, with the following property for all sufficiently large $H$. Let a
prime of at most $cL$ bits be given, and consider a network with at most
$H^{1/2+o(1)}$ vertices and wires, total width $W\le cH$, and maximum
incident width $D_0\le H^{4/5}$, for which the list of wires and an
algorithm for each table entry are available. Then its value modulo the
prime can be computed deterministically with at most
\[
                         C\big(H^{9/10}+W/\sqrt L\big)
\]
work bits in addition to the given descriptions and the space for a
single call to an original table.
\end{proposition}

In this appendix $K_d=2^{2^d}$, $g$ denotes the side of a grid, and $D_0$
the maximum incident width; these meanings are local to the appendix.

A term in the algorithm will be chosen before we decide whether to
group rows or columns. The tensor represented by that term must be the
same for both choices. We start with the identity that allows this.

\subsection{Two cuts of a rectangle}\label{sec:telescope}

Put indices $i,\alpha$ on the top left and top right corners of a
rectangle and $\beta',j'$ on the bottom left and bottom right.
The diagonal demand is
$T=\mathbf 1_{i=j'}\mathbf 1_{\alpha=\beta'}$, with widths $b,c$.
A factorization across rows uses one shared index between a function
of the top pair and a function of the bottom pair. A factorization
across columns has the analogous meaning for the left and right pairs.

\begin{lemma}[Two cuts]\label{lem:twocuts}
Let $j$ be a positive integer with $j=O(\log L)$ and let $b,c=O(H)$.
There is a sum of integer tensors equal to $T$ such that each term
factors across rows and across columns, with respective widths $R,C$
satisfying
\begin{equation}\label{eq:twocuts}
  (R^2+C^2)/2\le(1+j^{-2})(b^2+c^2)+\poly(j).
\end{equation}
One term is specified by
$O((1+(b+c)/L^8)\log(2+j))$ bits. Given the arguments and the
term, both factorizations can be evaluated modulo the prime with
$\poly(L)$ additional work bits.
\end{lemma}
The point of the lemma is that one term serves both cuts. The cost of a
term is measured by the average of its two squared widths, which is what
the recursion in Section~\ref{sec:gridsquare} needs.

\begin{proof}
\pstep{Telescoping}
For $z\in[-1,1]$ use the decomposition $T=P(z)+Q(z)$ of
Lemma~\ref{lem:shift}, with the plus sign for the cut across rows and
the minus sign for the cut across columns. Set $k=4j^2$ and
$z_i=-1+2i/k$. Telescoping gives
\[
 T=P(-1)+\sum_{i=1}^k\big(P(z_i)-P(z_{i-1})\big)+Q(1).
\]
Each middle term also equals $Q(z_{i-1})-Q(z_i)$.
For a difference, use the direct sum of the two factorizations,
with a sign on one of the two factors in the second summand.
This needs at most one more bit than the larger width. At an endpoint
the opposite cut costs at most $b+c$ bits. Send the entire argument of
one group to the other and there compute the endpoint entry by summing
its original factorization.

\pstep{Widths of one term}
For a middle term, writing $S=b^2+c^2$, the squared row width
is at most $(1+z_i)S+O((1+b+c)^{7/4})$ and the squared column width
at most $(1-z_{i-1})S+O((1+b+c)^{7/4})$. The mesh spacing is
$1/(2j^2)$. At an endpoint use $(b+c)^2\le2S$ and the bound with
vanishing leading coefficient for the other cut. In every case,
\[
       (R^2+C^2)/2\le (1+1/(4j^2))S+O((1+b+c)^{7/4}).
\]
This argument only needs the individual upper bounds of
Lemma~\ref{lem:shift}.

\pstep{Blocks}
To control the evaluation space, split the two demands into
$k'=\max(1,\lceil\max(b,c)/L^8\rceil)$ paired blocks, dividing each
width as evenly as possible. Use the decomposition separately on each
pair. Expand the tensor product of sums and concatenate the row indices
or the column indices for each list of choices. The Euclidean triangle
inequality, applied to the resulting width vector $(R,C)/\sqrt2$, gives
\[
 \sqrt{(R^2+C^2)/2}
 \le \sqrt{1+1/(4j^2)}\sqrt{S}
       +O\big(k'(1+(b+c)/k')^{3/4}\big).
\]
Indeed each block differs from the proportional split by at most one
bit in each coordinate, and for nonzero integer widths the error after
taking the square root is $O((1+b+c)^{3/4})$ at that block's scale.
If $k'>1$, the last term is $O((b+c)/L^2)$ and is absorbed in the
slack of~\eqref{eq:twocuts}. If $k'=1$, use
$(1+b+c)^{7/4}\le\eta S+O(\eta^{-7})$ for $\eta$ a sufficiently
small constant times $1/j^2$ in the preceding squared bound.
There are $k+2$ choices per block. The block factors, signs and
intermediate indices can be handled one block at a time using
Lemma~\ref{lem:shift}. This proves all the claims.
\end{proof}

\subsection{Initial grouping}\label{sec:firstgroup}

We now prove Proposition~\ref{prop:grid}. The proof groups the vertices
once at random (this subsection), then repeatedly halves the logarithm of
the number of groups by arranging them in a square
(Section~\ref{sec:gridsquare}), and finally adds up the storage along one
branch (Section~\ref{sec:gridspace}).
Remove loops by local summation.
The space for this step is $O(D_0)$ plus one original call. When $W=0$,
multiply the scalar entries. Otherwise write $K_d=2^{2^d}$ in this
appendix and take the largest $r$ with $K=K_r\le H^{1/64}$. Thus
$K>H^{1/128}$ and $2^r=\Theta(L)$.

\begin{lemma}[Random grouping]\label{lem:firstgroup}
Assign every vertex an independent uniform label in $[K]$. Let $I_a$
be the sum of the incident widths of vertices having label $a$, and
$w_{ab}$ the total width between distinct labels $a,b$. Then
\begin{equation}\label{eq:firstgroup}
 \E\sum_a I_a^2\le 4W^2/K+2WD_0,\qquad
 \E\sum_{a<b}w_{ab}^2\le 2W^2/K^2+2WD_0 .
\end{equation}
\end{lemma}

\begin{proof}
For the first estimate, distinct vertices receive the same label with
probability $1/K$, and the sum of the squared incident widths is at most
$2WD_0$. For the second, the probability that two disjoint edges have
the same unordered, distinct label pair is at most $2/K^2$.
For each edge the total width of edges meeting it, including the edge
itself, is at most $2D_0$. This bounds the contribution of all remaining
ordered pairs.
\end{proof}

By Markov's inequality and a union bound, one assignment satisfies both
estimates with a factor of three. Find the first by enumeration and
retain the labels using $H^{1/2+o(1)}$ bits. These labels give a way
to group one network, so the procedure contributes no multiplicity.
Sum the wires inside each group and concatenate the remaining wires
between each pair. Add empty groups and width-zero edges so that the
result is a complete network. Its table calls cost $O(\max_a I_a+L)$
bits in addition to an original table call and the stored descriptions.
Put
\[
                  Z=W+H^{17/20}.
\]
Equation~\eqref{eq:firstgroup} gives
\[
 K^2\sum_{a<b} w_{ab}^2=O(Z^2),\qquad
 \max_a I_a=O(W/\sqrt K+\sqrt{WD_0}).
\]
For the first bound use $K^2D_0\le H^{1/32+4/5}\le H^{17/20}$.
The second bound is $O(W/\sqrt L+H^{9/10})$.

\subsection{Recursing on a square}\label{sec:gridsquare}

At size $K_d=g^2$, where $g=K_{d-1}$, put
\[
                 Z_d^2=K_d^2\sum_{a<b} w_{ab}^2 .
\]
In particular $Z_r=O(Z)$. Place the $K_d$ vertices on a $g$ by $g$
grid. A pair in the same row or column is called straight. Every
other pair is one diagonal of exactly one rectangle. In each rectangle
apply Lemma~\ref{lem:twocuts} with $j=d+j_0$ for a fixed large integer
$j_0$. Expand the product over all lists of terms, computing one list at
a time. For each list we have two equivalent ways to proceed.

\begin{enumerate}
\item Group by rows. Sum the horizontal straight wires inside their
rows and use the row factorization of each rectangle. The vertical
straight wires remain.
\item Group by columns. Sum the vertical straight wires and use the
column factorizations. The horizontal straight wires remain.
\end{enumerate}

Charge a surviving straight wire of width $w$ a cost $w^2$ and a
rectangle index of width $w$ a cost $w^2/2$. Choose the
orientation of smaller total cost, with a fixed rule in case of a tie.

\begin{lemma}[One level of the recursion]\label{lem:gridlevel}
After the chosen orientation, the new network on $K_{d-1}$ groups satisfies
\begin{equation}\label{eq:gridrec}
       Z_{d-1}^2\le\tfrac12(1+(d+j_0)^{-2})Z_d^2+
                                 K_d^4\,\poly(d+j_0).
\end{equation}
\end{lemma}

\begin{proof}
Across the two choices each straight wire contributes exactly once. For
each rectangle the sum of the two costs is bounded by~\eqref{eq:twocuts}.
Hence the cheaper orientation costs at most half the sum.
Between each pair of new groups there are $g$ straight wires and
$\binom g2$ rectangle indices, including zero widths. By weighted
Cauchy--Schwarz, the squared width after concatenation is at most the
sum of the costs for the pair times $g+2\binom g2=g^2$.
Since $K_{d-1}^2g^2=K_d^2$, this gives~\eqref{eq:gridrec}, where the
error includes all $\binom g2^2$ rectangles.
\end{proof}

We iterate Lemma~\ref{lem:gridlevel} from $d=r$ down to $d=1$. The
product of the factors $1+(d+j_0)^{-2}$ is bounded. As $K^4\le H^{1/16}$ and
$r=O(\log L)$, even summing the additive errors over all levels yields
\[
           Z_d=O\big(Z\,2^{-(r-d)/2}+H^{1/16}\big).
\]
There is no circular dependence on the width bound in
Lemma~\ref{lem:twocuts}. For $j_0\ge2$ the multiplicative factor in
\eqref{eq:gridrec} is at most $5/8$. Starting with $Z_r=O(H)$, the
single-step bound therefore maintains $Z_d\le C H$ inductively for a
fixed large $C$. In particular every input width to the lemma is $O(H)$.

\subsection{Storage along a branch}\label{sec:gridspace}

\pstep{Choice lists}
The total width at level $d$ is at most $Z_d$ by Cauchy--Schwarz.
Thus the list of block choices at this level requires
\[
                  O\big((K_d^2+Z_d/L^8)\log(2+d+j_0)\big)
\]
bits. All choices for a rectangle are stored consecutively. The row
and column widths and their offsets can be obtained by scanning that
list, with $O(L)$ bits per rectangle for totals and starting positions.
In particular there is no need to store a large array of block factors.
The choice lists and these auxiliary descriptions over all levels cost
$O(H^{9/10}+W/\sqrt L)$ in total, by~\eqref{eq:gridrec} and $K^2\le H^{1/32}$.

\pstep{Table entries}
Only $O(g^3)$ old edges and rectangles meet a given row or column.
The sum of the applicable old widths, including both diagonals of each
of those rectangles, is
\[
       O\left(g^{3/2}\left(\sum_{a<b}w_{ab}^2\right)^{1/2}\right)
                         = O(Z_d/\sqrt g).
\]
The same estimate holds for the new indices up to an additive
$K_d^2\poly(j)$, by~\eqref{eq:twocuts}. To evaluate a new table entry
retain its arguments, enumerate the internal variables and old arguments
in this group, and multiply the required entries with one call active
at a time. A block factor needs only $\poly(L)$ temporary bits.
\pstep{Adding up along a branch}
Adding the costs along a path, the contributions of the additive
errors and of the short counters are $O(H^{1/4})$. The remaining sum
is bounded by
\[
 O(Z\,2^{-r/2})\sum_{d\ge1}2^{d/2}\,2^{-2^{d-1}/2}
                       = O(Z/\sqrt L).
\]
At $K_0=2$ enumerate the shared index in $O(Z_0+L)$ bits.
The initial labels, the first grouping and the calls to the original
tables were accounted for in Section~\ref{sec:firstgroup}. At most one
original table call is active. This proves Proposition~\ref{prop:grid}.
\hfill$\square$


\Needspace{13\baselineskip}
\section{A sharp local tradeoff}\label{sec:sharp}

We record the limit of the two layouts considered in
Section~\ref{sec:layouts}. This calculation is independent of the bit
theorem. In the upper bound we restore the two auxiliary edges
$CM,CU$ of~\cite[Section~12.1, Figure~6]{EG}. They improve a constant in
the local comparison. The simulation uses the six-edge version because
it already gives summable losses in the schedule.

Fix positive rational $p,t$ with $p+t=1$ and a rational $h>pt$.
In each layout give the three surviving pairs $xy,xz',yz'$ respective
masses $h-pt,t,p$ without the scaling $N/D$. Keep $A$ at $x$, $B$ at
$y$, and $\mathsf D$ at $z'$. Place $C$ at $x$ in layout zero and at
$y$ in layout one. In both layouts each of the three locations may
use any local linear map. Parallel indices on the same pair count as a
single concatenated index.

\begin{proposition}[Sharp tradeoff]\label{prop:sharp}
Fix nonnegative integer widths $b_1,b_2$. For each integer $k\ge1$ write
the equality product of widths $kb_1,kb_2$ on $AB,C\mathsf D$ as a sum
of $2^{o(k)}$ tensors. Each tensor must have an implementation in both
layouts, possibly with different maps and widths. Let $E_i$ for one term
be the sum of squared widths divided by their masses in layout $i$.
The infimum over such families of the limit superior of
$k^{-2}\max_{\rm terms}(tE_0+pE_1)$ is
\[
                  F=\frac{b_1^2}{h}+\left(1+\frac{pt}{h}\right)b_2^2 .
\]
The lower bound holds over every field. For the upper bound it suffices to
use the fixed comparison theorem of~\cite{EG} over the given field.
\end{proposition}

\begin{proof}
\pstep{Lower bound}
If $F=0$ the claim is trivial. Use the jointly convex Euclidean prices of
\cite[Theorem 1.1 and Lemma 5.1]{EG}. Place $x,y,z'$ on the real line
at $0,Y_i,Z_i$ in layout $i$, where
\[
          Y_0=(b_1+p b_2)/h,\qquad Y_1=(b_1-t b_2)/h,\qquad
          Z_i=pY_i+b_2.
\]
At the weighted average placement of the four open indices the two
demand distances are $b_1/h$ and $(1+pt/h)b_2$. Thus the price of the
target is $kF$. A sum costs at most the maximum price of its terms plus
$o(k)$, by taking their direct sum at the finitely many sites of this
fixed average placement and forgetting the summand label locally.
Zero tensors may be discarded. The price of each term at the average
placement is at most the weighted average of its two implementation
prices by joint convexity. Each implementation price is bounded above by
the sum of widths times distances. The sum of masses times squared
distances in layout $i$ is
\[
   (h-pt) Y_i^2+t Z_i^2+p(Z_i-Y_i)^2=hY_i^2+b_2^2.
\]
The weighted average is $F$. Cauchy--Schwarz gives
$kF\le\sqrt{F\max(tE_0+pE_1)}+o(k)$, proving the lower bound.

\pstep{Upper bound}
For the reverse inequality set $s_*=h/(h+pt)$, $a=1-s_*$. In the
comparison~\eqref{eq:cat}, keep the coefficients on $AC,BC,AM,BU$.
Give $\mathsf D M,\mathsf D U$ coefficient $s_*$ instead of one and
add $CM,CU$ with coefficient $a$ each. In a CAT$(0)$ extension put
$V=[A,B]_p$ and $W=[C,\mathsf D]_{s_*}$. The four edges at $C,\mathsf D$
going to $M,U$ contribute at least
\[
       WM^2+WU^2+2as_* C\mathsf D^2.
\]
Combine $WM,WU$ with $AM,BU$ of coefficients $t/p,p/t$ to get at least
$t AW^2+p BW^2\ge VW^2+pt\,AB^2$. Including $AC,BC$ gives at least
\[
 h\,AB^2+(h/(pt)-1)CV^2+VW^2+2as_* C\mathsf D^2
       \ \ge\ h\,AB^2+s_* C\mathsf D^2,
\]
since $CW=s_* C\mathsf D$ and
$(1-pt/h)s_*^2+2as_*=s_*$. This is the desired comparison for
\cite[Theorem 12.1]{EG}. The internal edges cost nothing in their
respective layouts. In layout zero the masses on the two parallel links
$\mathsf D M,CU$ are $t s_*,ta$, obtained by multiplying their
coefficients by $t$. In layout one the two on $\mathsf D U,CM$ are
$p s_*,pa$. Concatenation cannot increase energy. All other retained
masses agree with the proposition. Hence for any fixed $\epsilon>0$
the maximum weighted energy is at most $(1+\epsilon)k^2 F+O_\epsilon(1)$
with only polynomially many terms. Taking the infimum proves the assertion.
\end{proof}

\paragraph{Optimizing the layout weights.}
Even allowing the averaging probability to vary cannot give a better
strict saving in this model. To see the precise scope, fix the retained
masses $(R,1-q,q)$ with $R>0$ and $0<q<1$ and let $h'=R+q(1-q)$.
Use weights $1-p,p$ with $0\le p\le1$. Put $d=|q-p|$ and choose
$\sigma\in\{-1,1\}$ with $\sigma(q-p)=d$. In the lower bound above take
\[
 Y_i=\frac{b_1+\sigma(q-i)b_2}{h'},\qquad Z_i=qY_i+\sigma b_2.
\]
Write bars for weighted averages. Then $\bar Y=(b_1+d b_2)/h'$,
and the averaged displacement from $C$ to $\mathsf D$ is
$\sigma(d\bar Y+(1+p(1-p)/h')b_2)$. The target price divided by $k$ and
the averaged sum of masses times squared distances again agree, both
equal to
\[
             F_p=\frac{(b_1+d b_2)^2}{h'}+
                    \left(1+\frac{p(1-p)}{h'}\right)b_2^2 .
\]
Thus any uniform leading bound $b_1^2/H_0+b_2^2/S_0$ valid for all
width ratios with the same $p$ must dominate $F_p$. Testing
$(b_1,b_2)=(H_0,S_0)$ by homogeneity and continuity, and applying
Cauchy--Schwarz to $H_0+S_0=(H_0+d S_0)+(1-d)S_0$, gives
\[
 H_0+S_0\le h'+\frac{h'(1-|q-p|)^2}{h'+p(1-p)} .
\]
The right side is convex on each of $[0,q]$ and $[q,1]$ by convexity
of the quadratic-over-linear function and its monotonic decrease in
the denominator. Hence the largest input mass $H_0+S_0$ that any $p$ allows is the
largest of the values at $p=0$, $p=q$ and $p=1$. The values at zero and
one are $R+1-q$ and $R+q$, both below the total retained mass $R+1$, so
they give no saving. Consequently, whenever some $p$ allows an input mass
above $R+1$, the largest such mass is attained at $p=q$ and equals
$h'+h'/(h'+q(1-q))$. For rational parameters the eight-edge comparison
above approaches this value. This optimization assumes a common choice
of $p$ for all ratios and a uniform quadratic bound.

\paragraph{Length growth.}
There is also a bound independent of the choice of masses. Give the input
wires lengths $u,v>0$ and the three surviving links lengths $u,v,u+v$.
Write $P_i$ for the sum of retained masses times these lengths in layout
$i$. For each implementation the masses are arbitrary positive numbers,
and $E_i$ uses those masses. In both layouts put $x=0$, $y=\sqrt u\,e_1$,
$z'=\sqrt v\,e_2$ for orthogonal unit vectors. The same argument yields
\[
 \max_{\rm terms}
       \sqrt{(t E_0+p E_1)(t P_0+p P_1)}
 \ \ge\ k\left(b_1\sqrt u+b_2\sqrt{v+p^2 u}\right)-o(k).
\]
In particular let $u=v=1$, take positive integer $b_1,b_2$ as the input
masses, and suppose a uniform estimate bounds the weighted energy by
$\beta' k^2(b_1+b_2)+o(k^2)$ and the weighted first moment by
$\gamma'(b_1+b_2)+o(1)$ for every term. Then
\[
               \beta'\gamma'\ge
            \left(\frac{b_1+b_2\sqrt{1+p^2}}{b_1+b_2}\right)^2>1.
\]
The obstruction concerns simultaneous local estimates with these
two placements. It leaves open algorithms that use the particular
tables of a computation, cancellation after contraction, or the
bounded-error promise.


\Needspace{13\baselineskip}
\section{The integral crossing identity}\label{sec:crossing-app}

Lemma~\ref{lem:shift} rests on one algebraic identity, which we take
from the proof of~\cite[Theorem~4.1]{EG}. To keep the main argument
self-contained we reproduce that proof here. We follow the version of
December~10, 2026, fixed in Section~\ref{sec:price}, where the proof
occupies pages~18--20. The construction originates in~\cite{Ant}, and
the integral form with fermionic operators is due to
Khoruzhii~\cite{Kho26}. We change the notation to that of
Section~\ref{sec:price} and add the details needed for the space bound.

Recall that $E(I)=\sum_{i\in I}(i+1/2)$ for a finite set $I$ of
nonnegative integers, and that $D_*(R)$ counts such sets with
$E(I)\le R$. For integers $R,S\ge1$ let $\mathcal J_R$ be the family of
nonempty sets with $E(I)\le R$ and $\mathcal S_S$ the family of all sets
with $E(\alpha)\le S$. Thus $|\mathcal J_R|=D_*(R)-1$ and
$|\mathcal S_S|=D_*(S)$.

\begin{proposition}[Integral crossing]\label{prop:crossing}
Let $R,S\ge1$ and $v$ be integers. For $I,J\in\mathcal J_R$ and
$\alpha,\beta\in\mathcal S_S$,
\[
  \mathbf 1_{I=J}\mathbf 1_{\alpha=\beta}
  =\sum_{k\in K_+}F_+(I,\alpha;k)\,G_+(J,\beta;k)
   +\sum_{k\in K_-}F_-(I,\beta;k)\,G_-(J,\alpha;k)
\]
with integer coefficients, where
$|K_\pm|\le 8(R+1)^4D_*(R+S\pm v)$. Given $R,S,v$, the indices and an
$l$-bit prime, every coefficient can be computed modulo the prime in
space polynomial in $R+S+|v|+l$.
\end{proposition}

The first sum factors across $(I,\alpha)\mid(J,\beta)$ and the second
across $(I,\beta)\mid(J,\alpha)$. With $(I,J,\alpha,\beta)$ in the roles
of $(i,j',\alpha,\beta')$ these are the two cuts of
Lemma~\ref{lem:shift}. When $R+S\pm v<0$ the corresponding sum is empty.

\subsection{Fermionic operators and fields}\label{sec:fermions}

Let $\Lambda$ be the exterior algebra over $\mathbb Z$ on generators
$e_0,e_1,\dots$. Its basis consists of the products
$e_\alpha=e_{a_1}\wedge\dots\wedge e_{a_k}$ for finite sets
$\alpha=\{a_1<\dots<a_k\}$, and $\langle\alpha|X|\beta\rangle$ denotes
the coefficient of $e_\alpha$ in $Xe_\beta$. Let $c_r$ be left
multiplication by $e_r$ and let $a_r$ delete $e_r$ with the sign
$(-1)^{|\{b\in\beta:b<r\}|}$ when $r\in\beta$, and vanish otherwise.
Creation operators anticommute with one another, as do deletion
operators, and $a_rc_t+c_ta_r=\mathbf 1_{r=t}$. The operator $c_r$
raises the energy $E$ of a basis state by $r+1/2$ and $a_r$ lowers it by
the same amount.

For an integer $b$ and $i\ge0$ write $\binom bi$ for the coefficient of
$y^i$ in $(1+y)^b$, so that $\binom{-r-1}{i}=(-1)^i\binom{r+i}{i}$. Put
\[
 \psi_i(z)=\sum_{r\ge0}\Big(\tbinom ri c_rz^{r-i}
               +\tbinom{-r-1}{i}a_rz^{-r-1-i}\Big),
\]
the $i$th divided derivative of $\psi(z)=\sum_r(c_rz^r+a_rz^{-r-1})$.
A creation term has $r\ge i$ when its coefficient is nonzero. Every
term of $\psi_i$ changes the energy by its exponent plus $i+1/2$.
For $I=\{i_1<\dots<i_m\}$ let $Y_I(z)={:}\psi_{i_1}(z)\cdots\psi_{i_m}(z){:}$.
To form it, expand each factor into its modes and, in each product of
modes, move all creation operators to the left of all deletions,
keeping the order within each kind and multiplying by the sign of the
permutation. No scalar terms are produced. Write $Y_I[b]$ for the
coefficient of $z^b$. It changes the energy by $b+E(I)$, so
$\langle\alpha|Y_I[b]|\beta\rangle=0$ unless
$E(\alpha)=E(\beta)+b+E(I)$. In a nonzero term the creation modes
belong to $\alpha$ and the deletion modes belong to $\beta$, so each
matrix entry is a finite sum of integers.

The product $Y_I(z)Y_J(w)$ is the formal series in $z,w$ whose
$z^bw^{b'}$ coefficient has entries
\[
 \sum_\gamma\langle\alpha|Y_I[b]|\gamma\rangle
            \langle\gamma|Y_J[b']|\beta\rangle,
\]
a finite sum over the states $\gamma$ with $E(\gamma)=E(\beta)+b'+E(J)$.
The reversed product $Y_J(w)Y_I(z)$ is defined in the same way.

\subsection{The commutator identity}\label{sec:commutator}

For $|I|=|J|=m\ge1$ write $L_{IJ}=E(I)+E(J)-1$, a nonnegative integer.
(The notation of this appendix is local; in particular $L_{IJ}$ is not
related to $L=\lceil\log_2(2+H)\rceil$.) Put
\[
 C_{IJ}=(-1)^{\binom m2+\sum_{i\in I}i}
        \det\Big[\tbinom{i+j}{i}\Big]_{i\in I,\,j\in J},
\]
and $C_{IJ}=0$ when $|I|\ne|J|$.

\begin{lemma}\label{lem:commutator}
For $|I|=|J|=m\ge1$, coefficientwise in $z,w$ and entrywise,
\begin{equation}\label{eq:commutator}
 (z-w)^{L_{IJ}}\big(Y_I(z)Y_J(w)-(-1)^{m^2}Y_J(w)Y_I(z)\big)
 =C_{IJ}\sum_{s\in\mathbb Z}z^{-s-1}w^s\,\mathrm{Id}.
\end{equation}
\end{lemma}
\begin{proof}
\pstep{Contractions}
Bring the product of the two normal-ordered blocks
into normal order. A deletion of the first block meets a creation of
the second, and $a_rc_t=-c_ta_r+\mathbf 1_{r=t}$ allows either a
signed interchange or a scalar. Summing the scalars for the fields
$\psi_i(z)$ and $\psi_j(w)$ over all modes gives
\[
 K_{ij}(z,w)=\sum_{r\ge0}\tbinom{-r-1}{i}\tbinom rj z^{-r-1-i}w^{r-j},
\]
the expansion in powers of $w/z$ of
$\partial^{(i)}_z\partial^{(j)}_w(z-w)^{-1}
 =(-1)^i\binom{i+j}{i}(z-w)^{-i-j-1}$.
Hence $Y_I(z)Y_J(w)$ is the sum over all partial matchings $\mu$ between
$I$ and $J$ of $\epsilon_\mu\prod_{(i,j)\in\mu}K_{ij}(z,w)$ times the
normal product of the unmatched fields. The sign $\epsilon_\mu$ is
that of the permutation of the $2m$ fields that lists the matched pairs
first, the field of $I$ before its partner in each pair, and then the
unmatched fields in their original order. Indeed, a contraction
requires bringing its two operators together, and the pair then moves
as a block with no further sign.

The reversed product has the same expansion with contractions
$K'_{ji}(w,z)$, the expansion in powers of $z/w$ of
$(-1)^j\binom{i+j}{j}(w-z)^{-i-j-1}=-(-1)^i\binom{i+j}{i}(z-w)^{-i-j-1}$.
List its pairs and unmatched fields in the same final order as before.
Interchanging the two blocks contributes $(-1)^{m^2}$, and listing the
field of $J$ first in each pair contributes one more sign per pair,
which cancels against the sign of $K'$. Therefore, after multiplication
by $(-1)^{m^2}$, the reversed product is the same sum of the same
rational functions, now expanded in powers of $z/w$.

\pstep{Validity of the formal expansions}
Fix basis states and a
monomial $z^bw^{b'}$. In both products the intermediate states have
bounded energy, so only finitely many modes occur, and Wick's
expansion holds exactly once all modes above that bound are discarded.
It remains to see that the truncated contractions agree with $K_{ij}$
in the relevant coefficients. The unmatched normal product has finitely
many nonzero monomials between the given states. In the first product,
prescribing the total power of $w$ then bounds every contracted mode,
since a contraction in mode $r$ contributes $w^{r-j}$ with $r-j\ge0$
whenever its coefficient is nonzero. In the reversed product the power
of $z$ plays the same role. Multiplying by the polynomial $(z-w)^{L_{IJ}}$
preserves these finite identities.

\pstep{Comparison of the two expansions}
The product of the contractions
of $\mu$ has a pole of order $\sum_{(i,j)\in\mu}(i+j+1)$ at $z=w$. If
$\mu$ is not perfect, at least one field of each block is unmatched,
and since each field $i$ contributes $i+1/2\ge1/2$ to the energies, the
order is at most $E(I)+E(J)-1=L_{IJ}$. Then $(z-w)^{L_{IJ}}$ times the rational function
is a polynomial, which has the same expansion in both regions, and the
two terms of~\eqref{eq:commutator} cancel. If $\mu$ is perfect, the
unmatched product is the identity and the pole order is $E(I)+E(J)=L_{IJ}+1$.
Multiplication by $(z-w)^{L_{IJ}}$ leaves a constant times $(z-w)^{-1}$, and
the two expansions of $(z-w)^{-1}$ differ by
$\sum_{s\ge0}z^{-s-1}w^s+\sum_{s\ge0}z^sw^{-s-1}
 =\sum_{s\in\mathbb Z}z^{-s-1}w^s$.
For the perfect matching pairing the $t$th element of $I$ with the
$\pi(t)$th element of $J$, the sign $\epsilon_\mu$ is
$(-1)^{\binom m2}\operatorname{sgn}\pi$, the first factor coming from
interleaving two increasing lists. The kernels contribute
$\prod_{i\in I}(-1)^i$ and the binomial coefficients. Summing over $\pi$
gives $C_{IJ}$.
\end{proof}

\subsection{Two factorizations}\label{sec:twofactor}

Fix $v\in\mathbb Z$ and $I,J\in\mathcal J_R$ with $|I|=|J|=m$, and
take the coefficient of $z^{-v-1}w^v$ in~\eqref{eq:commutator}.
Write $L=L_{IJ}$ in this subsection. Expanding
$(z-w)^L=\sum_{a=0}^L\binom La(-1)^az^{L-a}w^a$ gives, for
$\alpha,\beta\in\mathcal S_S$,
\begin{align}
 C_{IJ}\mathbf 1_{\alpha=\beta}
 &=\sum_{a=0}^L\tbinom La(-1)^a\sum_\gamma
   \langle\alpha|Y_I[-v-1-L+a]|\gamma\rangle
   \langle\gamma|Y_J[v-a]|\beta\rangle\notag\\
 &\quad-(-1)^{m^2}\sum_{a=0}^L\tbinom La(-1)^a\sum_\gamma
   \langle\alpha|Y_J[v-a]|\gamma\rangle
   \langle\gamma|Y_I[-v-1-L+a]|\beta\rangle.\label{eq:twofactor}
\end{align}
In the first sum $E(\gamma)=E(\beta)+v-a+E(J)\le S+R+v$. In the second
$E(\gamma)=E(\beta)-v-1-L+a+E(I)\le S+R-v-1$, since $a\le L$. Index the
first sum by $k=(m,\epsilon,\epsilon',a,\gamma)$ with $E(\gamma)\le R+S+v$,
where $\epsilon,\epsilon'$ are the prescribed values of $E(I),E(J)$, and
put
\[
 F_+^\circ(I,\alpha;k)=\mathbf 1_{E(I)=\epsilon,\,|I|=m}\tbinom La(-1)^a
          \langle\alpha|Y_I[-v-1-L+a]|\gamma\rangle,\qquad
 G_+(J,\beta;k)=\mathbf 1_{E(J)=\epsilon',\,|J|=m}
          \langle\gamma|Y_J[v-a]|\beta\rangle ,
\]
with $L=\epsilon+\epsilon'-1$.
Define $F_-^\circ(I,\beta;k)$ and $G_-(J,\alpha;k)$ from the second sum
in the same way, with the factor $-(-1)^{m^2}$ placed on $F_-^\circ$ and
$E(\gamma)\le R+S-v$. Summing over $k$ gives
$C_{IJ}\mathbf 1_{\alpha=\beta}$ for all $I,J\in\mathcal J_R$, including
the pairs with $|I|\ne|J|$, for which both sides vanish. The energies
$\epsilon,\epsilon'$ are half-integers in $[1/2,R]$, $m\le R+1$ and $a\le L<2R$, so
there are at most $8(R+1)^4$ choices of $(m,\epsilon,\epsilon',a)$ for each $\gamma$.

\subsection{Inverting the coefficient matrix}\label{sec:pascal}

The matrix $C=(C_{IJ})_{I,J\in\mathcal J_R}$ is block diagonal in
$m=|I|=|J|$. Let $P_{i\ell}=\binom i\ell$ for nonnegative integers
$i,\ell$. Vandermonde's identity gives
$\sum_\ell\binom i\ell\binom j\ell=\binom{i+j}{i}$, so by Cauchy--Binet
\[
 \det\Big[\tbinom{i+j}{i}\Big]_{i\in I,\,j\in J}
   =\sum_{|K|=m}\det P_{I,K}\det P_{J,K}.
\]
Since $P$ is lower triangular, $\det P_{I,K}=0$ unless the increasing
list of $K$ is bounded coordinatewise by that of $I$. Such $K$ have
$E(K)\le E(I)\le R$, so the sum may be restricted to $\mathcal J_R$.
Let $P^{[m]}$ be the matrix $(\det P_{I,K})$ indexed by the sets of size
$m$ in $\mathcal J_R$. Order these sets by $\sum_{i\in I}i$ and then
lexicographically. Coordinatewise domination with $K\ne I$ forces a
smaller sum, so $P^{[m]}$ is lower triangular in this order, with
diagonal entries $\det P_{I,I}=1$. Hence the block of $C$ in degree $m$
is $\Sigma_mP^{[m]}(P^{[m]})^{\mathsf T}$, where $\Sigma_m$ is the
diagonal matrix of the signs in $C_{IJ}$, and it is invertible over
$\mathbb Z$. The same argument applied to
$(P^{-1})_{i\ell}=(-1)^{i-\ell}\binom i\ell$ shows that
$(P^{[m]})^{-1}$ is the restricted matrix of minors of $P^{-1}$.

Put $F_\pm(I,\cdot;k)=\sum_{I'}(C^{-1})_{II'}F^\circ_\pm(I',\cdot;k)$.
This acts on the $I$ index alone, which lies on the same side of both
cuts, so it changes neither factorization pattern nor $K_\pm$. Since
$C^{-1}C=\mathrm{Id}$, the two sums now add to
$\mathbf 1_{I=J}\mathbf 1_{\alpha=\beta}$. This proves the identity in
Proposition~\ref{prop:crossing}.

\subsection{Space for the entries}\label{sec:crossing-space}

All sets that occur have energy at most $R+S+|v|$, so they have
$O(R+S+|v|)$ elements, each of $O(\log(2+R+S+|v|))$ bits. A matrix entry
$\langle\alpha|Y_I[b]|\gamma\rangle$ is computed by enumerating, for
each field of $I$, a creation mode in $\alpha$ or a deletion mode in
$\gamma$, keeping the assignments whose exponents add to $b$, and adding
the signed products of binomial coefficients modulo the prime. The
permutation sign and the action on $e_\gamma$ are computed by scanning
the lists. An entry of $C^{-1}$ is a sum over $K$ of products of minors
of $P^{-1}$, which are evaluated by permutation enumeration with
$m\le R+1$. Only counters, lists and one modular accumulator per level
are stored. This proves the space bound.


\par\bigskip\Needspace{17\baselineskip}
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{HLMW86}

\bibitem[AL81]{AL81}
Leonard M. Adleman and Michael C. Loui.
\newblock Space-bounded simulation of multitape Turing machines.
\newblock \emph{Mathematical Systems Theory}, 14:215--222, 1981.
\newblock \href{https://doi.org/10.1007/BF01752397}{doi:10.1007/BF01752397}.

\bibitem[Ant26]{Ant}
Claude (Anthropic).
\newblock A $2^{o(n)}$ time algorithm for 3-SAT.
\newblock \href{https://hexagonmath.org/pdf/2610.00577v1}{Hexagon 2610.00577v1}, October 2026.

\bibitem[BD26]{BD}
Sebastian Ben Daniel.
\newblock Randomized, quantum and postselected multitape time in deterministic space $t/\sqrt{\log t}$.
\newblock \href{https://arxiv.org/abs/2611.01884v2}{arXiv:2611.01884v2}, November 2026.

\bibitem[CDL01]{CDL}
Andrew Chiu, George Davida, and Bruce Litow.
\newblock Division in logspace-uniform $\mathrm{NC}^1$.
\newblock \emph{RAIRO -- Theoretical Informatics and Applications}, 35(3):259--275, 2001.
\newblock \href{https://doi.org/10.1051/ita:2001119}{doi:10.1051/ita:2001119}.

\bibitem[CM24]{CM24}
James Cook and Ian Mertz.
\newblock Tree evaluation is in space $O(\log n\cdot\log\log n)$.
\newblock In \emph{Proceedings of the 56th Annual ACM Symposium on Theory of Computing (STOC)}, pages 1268--1278, 2024.
\newblock \href{https://doi.org/10.1145/3618260.3649664}{doi:10.1145/3618260.3649664}.

\bibitem[Cru26a]{CruzDraft}
Charlie Cruz.
\newblock Nondeterministic linear time is strictly contained in deterministic linear space.
\newblock Draft of November 1, 2026. \href{https://github.com/SeniorMars/ntime.dspace}{github.com/SeniorMars/ntime.dspace}.

\bibitem[Cru26b]{Cruz}
Charlie Cruz.
\newblock Separating nondeterministic time from deterministic space.
\newblock \href{https://hexagonmath.org/pdf/2612.00221v1}{Hexagon 2612.00221v1}, December 2026.

\bibitem[CVZ23]{CVZ}
Matthias Christandl, P\'eter Vrana, and Jeroen Zuiddam.
\newblock Universal points in the asymptotic spectrum of tensors.
\newblock \emph{Journal of the American Mathematical Society}, 36(1):31--79, 2023.
\newblock \href{https://doi.org/10.1090/jams/996}{doi:10.1090/jams/996}.

\bibitem[HLMW86]{HLMW86}
Joseph Y. Halpern, Michael C. Loui, Albert R. Meyer, and Daniel Weise.
\newblock On time versus space {III}.
\newblock \emph{Mathematical Systems Theory}, 19(1):13--28, 1986.
\newblock \href{https://doi.org/10.1007/BF01704903}{doi:10.1007/BF01704903}.

\bibitem[HPV77]{HPV}
John Hopcroft, Wolfgang Paul, and Leslie Valiant.
\newblock On time versus space.
\newblock \emph{Journal of the ACM}, 24(2):332--337, 1977.
\newblock \href{https://doi.org/10.1145/322003.322015}{doi:10.1145/322003.322015}.

\bibitem[IW01]{IW01}
Russell Impagliazzo and Avi Wigderson.
\newblock Randomness vs time: derandomization under a uniform assumption.
\newblock \emph{Journal of Computer and System Sciences}, 63(4):672--688, 2001.
\newblock \href{https://doi.org/10.1006/jcss.2001.1780}{doi:10.1006/jcss.2001.1780}.

\bibitem[IW97]{IW97}
Russell Impagliazzo and Avi Wigderson.
\newblock $\mathrm{P}=\mathrm{BPP}$ if {E} requires exponential circuits: derandomizing the {XOR} lemma.
\newblock In \emph{Proceedings of the 29th Annual ACM Symposium on Theory of Computing (STOC)}, pages 220--229, 1997.
\newblock \href{https://doi.org/10.1145/258533.258590}{doi:10.1145/258533.258590}.

\bibitem[Kho26]{Kho26}
Kirill Khoruzhii.
\newblock Crossing decomposition for subquadratic noncommutative circuits.
\newblock \href{https://lemmata.iol.berlin/crossing-decomposition}{Lemmata}, November 2, 2026, revised November 27, 2026.

\bibitem[KLRS12]{KLRS}
Subrahmanyam Kalyanasundaram, Richard J. Lipton, Kenneth W. Regan, and Farbod Shokrieh.
\newblock Improved simulation of nondeterministic {T}uring machines.
\newblock \emph{Theoretical Computer Science}, 417:66--73, 2012.
\newblock \href{https://doi.org/10.1016/j.tcs.2011.05.018}{doi:10.1016/j.tcs.2011.05.018}.

\bibitem[McG26]{McG}
Sam McGuire.
\newblock Non-trivial simulation of {BPTIME}.
\newblock Note, October 30, 2026. \href{https://drive.google.com/file/d/1baDrwOwTmXhucsBidIVig4VnKNj0TSMl/view}{ETH Repository}. Described in~\cite[Section~1.2]{Cruz}.

\bibitem[NW94]{NW94}
Noam Nisan and Avi Wigderson.
\newblock Hardness vs randomness.
\newblock \emph{Journal of Computer and System Sciences}, 49(2):149--167, 1994.
\newblock \href{https://doi.org/10.1016/S0022-0000(05)80043-1}{doi:10.1016/S0022-0000(05)80043-1}.

\bibitem[OAI26a]{OAIETH}
OpenAI.
\newblock The Exponential Time Hypothesis is false.
\newblock \href{https://github.com/openai/math/tree/main/preprints/The-Exponential-Time-Hypothesis-is-False-October-25-2026}{Manuscript}, October 17, 2026, revised October 25, 2026.

\bibitem[OAI26b]{EG}
OpenAI, with community contributions.
\newblock Euclidean geometry in the asymptotic spectrum of tensors.
\newblock \href{https://mathcommunity.github.io/oai-math-revised/papers/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}{Revised manuscript}, December 10, 2026. Original version November 24, 2026.
\newblock Cited version: commit \texttt{7711c10} of \href{https://github.com/mathcommunity/oai-math-revised}{github.com/mathcommunity/oai-math-revised}, file \texttt{paper.pdf} in the folder of this manuscript under \texttt{preprints}.

\bibitem[Pat72]{Pat72}
Michael S. Paterson.
\newblock Tape bounds for time-bounded {T}uring machines.
\newblock \emph{Journal of Computer and System Sciences}, 6(2):116--124, 1972.
\newblock \href{https://doi.org/10.1016/S0022-0000(72)80017-5}{doi:10.1016/S0022-0000(72)80017-5}.

\bibitem[PPST83]{PPST83}
Wolfgang J. Paul, Nicholas Pippenger, Endre Szemer\'edi, and William T. Trotter.
\newblock On determinism versus non-determinism and related problems.
\newblock In \emph{24th Annual Symposium on Foundations of Computer Science (FOCS)}, pages 429--438, 1983.
\newblock \href{https://doi.org/10.1109/SFCS.1983.39}{doi:10.1109/SFCS.1983.39}.

\bibitem[PR81]{PR81}
Wolfgang J. Paul and R\"udiger Reischuk.
\newblock On time versus space {II}.
\newblock \emph{Journal of Computer and System Sciences}, 22(3):312--327, 1981.
\newblock \href{https://doi.org/10.1016/0022-0000(81)90035-0}{doi:10.1016/0022-0000(81)90035-0}.

\bibitem[San01]{San01}
Rahul Santhanam.
\newblock On separators, segregators and time versus space.
\newblock In \emph{Proceedings of the 16th Annual IEEE Conference on Computational Complexity (CCC)}, pages 286--294, 2001.
\newblock \href{https://doi.org/10.1109/CCC.2001.933895}{doi:10.1109/CCC.2001.933895}.

\bibitem[San02]{San}
Rahul Santhanam.
\newblock Resource tradeoffs and derandomization.
\newblock \href{https://eccc.weizmann.ac.il/report/2002/038/}{Electronic Colloquium on Computational Complexity, TR02-038}, revision~1, 2002.

\bibitem[Sch26]{Sch}
Samuel Schlesinger.
\newblock Deterministic simulations of nondeterministic and randomized time: the ETH counting algorithm and HPV blocking.
\newblock Note, October 30, 2026. Described in \href{https://github.com/cslib-community/complexitylib/issues/1833}{cslib-community/complexitylib, issue~\#1833}, and pinned in that repository as \path{sources/hpv_counting_simulation.pdf}.

\bibitem[SS26]{SS}
Carmen Strassle and Bernardo Subercaseaux.
\newblock Simulating nondeterministic Turing machines in subexponential deterministic time.
\newblock \href{https://arxiv.org/abs/2611.11832v1}{arXiv:2611.11832v1}, November 2026.

\bibitem[Str88]{Str}
Volker Strassen.
\newblock The asymptotic spectrum of tensors.
\newblock \emph{Journal f\"ur die reine und angewandte Mathematik}, 384:102--152, 1988.
\newblock \href{https://doi.org/10.1515/crll.1988.384.102}{doi:10.1515/crll.1988.384.102}.

\bibitem[Wil26]{Wil}
Ryan Williams.
\newblock Simulating time with square-root space.
\newblock \emph{Journal of the ACM}, 73(3):1--25, 2026.
\newblock \href{https://doi.org/10.1145/3798104}{doi:10.1145/3798104}.
\newblock Preliminary version in \emph{Proceedings of the 57th Annual ACM Symposium on Theory of Computing (STOC)}, pages 13--23, 2025.

\end{thebibliography}
\end{document}